\documentclass[11pt,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[margin=1.08in]{geometry}
\usepackage[shortlabels]{enumitem}
\usepackage{booktabs}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeink}{rgb}{1,0,1}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=citeink,urlcolor=blue]{hyperref}
\renewcommand{\eqref}[1]{\hyperref[#1]{\textup{(\ref*{#1})}}}
\hypersetup{pdftitle={On the Inverse Diffusion Problem},
 pdfauthor={Matthew Rosenzweig},pdfsubject={Inverse problems for one-dimensional martingale diffusions},
 pdfdisplaydoctitle=true,bookmarksopen=true,bookmarksopenlevel=1,bookmarksdepth=3}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dint}{\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\pa}{\partial}
\newcommand{\wh}{\widehat}
\newcommand{\1}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\cP}{\mathcal P}
\newcommand{\cE}{\mathcal E}

\newcommand{\Id}{\mathrm{Id}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\step}[1]{\par\medskip\noindent\emph{#1.}\enspace}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[1]
\title{On the Inverse Diffusion Problem}
\author{Matthew Rosenzweig}
\thanks{I am an ``author'' in the armchair sense: I directed the work, but OpenAI's Astra-6.3 wrote the paper.}
\thanks{M.R. was supported by NSF grants DMS-2441170, DMS-2345533, and DMS-2342349, and by OpenAI through their academic researcher initiative.}
\begin{document}

\begin{abstract}
We ask whether a single marginal law determines the volatility of a one-dimensional time-homogeneous martingale diffusion started from a point. This question arises in inverse option pricing and was posed for generalized diffusions by Ekstr\"om, Hobson, Janson and Tysk. For every $M$, we construct a law with at least $M$ distinct uniformly elliptic real analytic realizations with prescribed limiting volatilities at both infinities. Two marginal laws determine the diffusion if its speed has a density bounded above and away from zero on one tail. A single Gaussian marginal determines Brownian motion up to scale, and we prove uniqueness and Lipschitz stability in a neighborhood of each Gaussian law. Nevertheless, even among diffusions uniquely determined by any one of their positive-time marginals, the transition laws may converge in $W_1$ to those of Brownian motion, uniformly in time and in the starting point, while the volatilities fail to converge locally in $L^1$. Under common ellipticity and variation bounds we obtain sharp $L^p$ estimates for recovery from call prices and from marginal laws in $W_1$, for $1\le p<\infty$.
\end{abstract}
\maketitle

\section{Introduction and main results}\label{sec:intro}

Consider the stochastic differential equation
\begin{equation}\label{eq:sde}
 \dint X_t=\sigma(X_t)\dd W_t,\qquad X_0=f\in\R,
\end{equation}
where $W$ is a standard one-dimensional Brownian motion and $\sigma$ is a positive bounded measurable function bounded away from zero. Suppose that we know the law of $X_T$ for some $T>0$. How much does this tell us about $\sigma$?

One motivation for this question comes from mathematical finance. In a model in which the forward price evolves according to \eqref{eq:sde}, knowledge of the prices
\begin{equation}\label{eq:call}
 C(T,K)=\E[(X_T-K)_+],\qquad K\in\R,
\end{equation}
of all European calls of maturity $T$ is equivalent to knowledge of the law of $X_T$. Indeed, the second derivative of $C(T,\cdot)$ in the sense of distributions is precisely this law \cite{BL}. If we knew the prices also for maturities in a neighborhood of $T$, we could recover the volatility by the formula of Dupire \cite{Dupire}
\begin{equation}\label{eq:dupire}
 \sigma^2(K)=\frac{2\pa_T C(T,K)}{\pa_{KK} C(T,K)}\qquad\text{for a.e. }K.
\end{equation}
We recall the short proof in Section~\ref{sec:tools}. With a single maturity we do not know the numerator in \eqref{eq:dupire}. On the other hand, the same coefficient governs the evolution throughout $[0,T]$. Does this suffice to recover the missing time derivative?

Bouchouev and Isakov \cite{BI97,BI} studied the recovery of a time-independent volatility from prices at one maturity. Bouchouev, Isakov and Valdivia \cite[p.~263]{BIV} also discuss the probabilistic question posed above. For its formulation with zero drift and absolute volatility $\sigma$, see Bouchouev \cite[Appendix~F, pp.~327--328]{Bou}.

\subsection{Existence of a generalized martingale diffusion}\label{sec:existence}
We first recall the answer to the existence question for \emph{generalized} diffusions. These are obtained by changing the clock of Brownian motion using a nonnegative measure, called the speed measure. In \eqref{eq:sde} the speed measure is $\sigma^{-2}(x)\dd x$. Allowing for atoms and gaps in the support of the measure permits, among other things, martingales on finite sets.

Ekstr\"om, Hobson, Janson and Tysk \cite[Theorems~2.3 and~7.9]{EHJT} showed that every probability measure on $\R$ with finite first moment and mean $f$ is the law at time one of a time-homogeneous generalized martingale diffusion with $X_{0-}=f$. They first solve the finite state space problem using topological degree and then pass to the limit. Multiplying the speed measure by $T$ replaces $X_t$ by $X_{t/T}$ in~\eqref{eq:clock}, giving the prescribed law at time $T$. For compactly supported laws, see also the different construction of Noble \cite[\S1.1]{Noble}. For an extension of the finite state space construction to nontrivial initial distributions, see New \cite{New}.

The choice of a \emph{deterministic} time is important here. For an independent exponentially distributed observation time, Cox, Hobson and Ob\l\'oj \cite{CHO} give an explicit construction of the speed measure. In that case, a Laplace transform in time converts the forward equation into an ordinary differential equation in space. For instance, if the prescribed law has mean $f$ and support unbounded in at least one direction, the martingale diffusion started at $f$ in this construction is unique, cf.\ Klimmek \cite[Corollary~4.1 and Theorem~4.2]{Klimmek}.

For comparison, Example~5.3 of \cite{EHJT} gives two generalized diffusions started at the same point with the same law at time one. One of the two, however, is a strict local martingale. In \cite[\S8.2]{EHJT}, Ekstr\"om, Hobson, Janson and Tysk ask whether the speed measure is unique if one requires the process to be a martingale and disregards changes to the speed outside the interval visited by the process. They also ask whether the finite-dimensional map used in their existence proof is injective.

The answer to both questions is negative. Even among uniformly elliptic real analytic volatilities the number of realizations is unbounded. Yet in this class a second observation at \emph{any} other positive time suffices for uniqueness.

\subsection{The class of diffusions}\label{sec:results}
Let $B$ be a Brownian motion started at $f$ and $L_u^x$ its jointly continuous local time, normalized by
\begin{equation}
 \int_0^u v(B_s)\dd s=\int_\R v(x)L_u^x\dd x .
\end{equation}
Given a nonzero nonnegative Borel measure $m$ on $\R$, set
\begin{equation}\label{eq:clock}
 \Gamma_u=\int_\R L_u^x m(\dd x),\qquad
 A_t=\inf\{u\ge0:\Gamma_u>t\},\qquad X_t=B_{A_t}.
\end{equation}
Throughout, we consider only measures giving rise to true martingales, with the convention $X_{0-}=f$. In particular, $\E X_t=f$. If $f$ lies in a gap $(a,b)$ of the support, $X_0$ is the first point of the support hit by $B$. It equals $a$ or $b$ with probabilities $(b-f)/(b-a)$ and $(f-a)/(b-a)$, respectively. Otherwise $X_0=f$. We write $C(0+,K)$ for the call price under this possibly nontrivial initial law. For the facts concerning \eqref{eq:clock} we refer to \cite[\S\S2--3,7]{EHJT}.

We use the normalization of \cite[\S8.2]{EHJT}. The points at which every neighborhood has infinite speed mass are barriers. Let $I$ be the open interval bounded by the nearest such points on either side of $f$, with the corresponding infinite endpoint in the absence of a barrier. Retain only the restriction of $m$ to $I$ and at each finite endpoint add an infinite atom if the endpoint would otherwise cease to be a barrier. The process stops upon reaching a barrier. We exclude constant processes. For a realization of a nondegenerate law $\mu$ at a positive time, $I$ is the interior of the convex hull of $\supp\mu$ (Section~\ref{sec:tools}). A \emph{realization} will always mean a normalized one.

For absolutely continuous speed measures we also use $m$ for the density. If $0<l\le m\le L<\infty$ a.e. on $\R$, then \eqref{eq:clock} gives the solution in law of \eqref{eq:sde} with $\sigma=m^{-1/2}$. Indeed the inverse clock is absolutely continuous with derivative $1/m(X_t)$ a.e., and conversely the quadratic variation of a solution gives this time change. We refer to such a diffusion as uniformly elliptic. We identify measurable coefficients agreeing Lebesgue-a.e. We fix $f\in\R$ and $T>0$ unless otherwise specified. We write $W_1$ for the Wasserstein distance with cost $|x-y|$.

\subsection{Does one marginal suffice?}
Our first result concerns ordinary diffusions on the whole line.
\begin{theorem}\label{thm:many}
For every integer $M\ge2$ and $v_-,v_+>0$, there exist $M$ distinct uniformly elliptic real analytic volatilities on $\R$ satisfying
\begin{equation}
 \lim_{x\to-\infty}\sigma_i(x)=v_-,\qquad
 \lim_{x\to+\infty}\sigma_i(x)=v_+,\qquad 1\le i\le M,
\end{equation}
such that the corresponding solutions of \eqref{eq:sde} have the same law at time $T$. More precisely, there is a nonempty relatively $W_1$-open set of laws of mean $f$ each having at least $M$ generalized martingale realizations. For every prescribed pair $v_-,v_+$, the laws having $M$ such analytic realizations with these limits are dense in this set.
\end{theorem}
The common law of the analytic diffusions has a strictly positive real analytic density. Both the law and the ellipticity bounds can depend on $M$. Whether a \emph{fixed} law can have infinitely many such realizations is open.

The volatilities in Theorem~\ref{thm:many} have the same limits at both infinities, but any two agree at only finitely many points of any compact interval. This property holds much more generally. For two distinct realizations of a law $\mu$, the ratio of the speeds has a continuous representative on $\supp\mu\cap I$ whose level sets are locally finite in $I$ (Theorem~\ref{thm:rigid}).

Our proof in Section~\ref{sec:finite} starts with the finite grid problem, where nonuniqueness first occurs with four transient sites (Theorem~\ref{thm:grid}). To pass to the line we perturb the common law and use topological degree to retain several distinct realizations. Theorem~\ref{thm:range} in Section~\ref{sec:rigid} characterizes the laws admitting a uniformly elliptic realization and shows that for such laws \emph{every} realization is uniformly elliptic. We choose the perturbation so as to ensure also real analyticity and the prescribed limits at infinity.

\subsection{When do two marginals suffice?}
A second observation distinguishes the diffusions of Theorem~\ref{thm:many} even if we observe only the right tail of the second law. In fact, we need ellipticity only on a tail and only for one of the two diffusions.
\begin{theorem}\label{thm:two}
Let $X,Y$ be two generalized martingale diffusions started at $f$. Suppose that on some right half-line the normalized speed of $X$ has a density bounded above and away from zero. Let $t_1,t_2$ be distinct positive times and $b_1,b_2\in\R$. If
\begin{equation}
 \Prob(X_{t_j}\in E)=\Prob(Y_{t_j}\in E)
 \qquad\text{for all Borel } E\subset(b_j,\infty),\quad j=1,2,
\end{equation}
then the normalized speeds coincide on $(\min(b_1,b_2),\infty)$. If $\min(b_1,b_2)\le f$, they coincide everywhere. The corresponding assertions hold for left half-lines.
\end{theorem}
Thus it suffices to know calls at one maturity for all strikes above $f$ and calls at another maturity only above an arbitrary cutoff. There is no ordering assumption on the two maturities. The hypothesis on the speed can itself be read off from the right tail of either law, by Corollary~\ref{cor:tailrange}. We impose no condition on the speed on the other side, or even on the intervening bounded interval. If both cutoffs exceed $f$, global uniqueness may fail even given \emph{all} maturities, as we show in Section~\ref{sec:extension}.

In particular, for any fixed family as in Theorem~\ref{thm:many}, a \emph{single call price} at any other maturity $S>0$ distinguishes all $M$ volatilities outside a locally finite set of strikes. Indeed, by Lemma~\ref{lem:analytic} the laws at $S$ have real analytic densities. These are the second derivatives in the strike of the prices, which are therefore real analytic as well. Since the laws at $T$ agree, Theorem~\ref{thm:two} implies that none of the finitely many pairwise differences of the prices at $S$ vanishes identically. Each has only finitely many zeros on any compact interval.

Isakov \cite{Isakov} also considers option prices at two maturities. There the volatility has a prescribed form of time dependence and the uniqueness and stability estimates concern the linearization about a constant volatility.

The proof of Theorem~\ref{thm:two} in Section~\ref{sec:two} is independent of the construction in Section~\ref{sec:finite}. Far from the starting point, both densities are small and their leading asymptotics contain essentially the same information. The idea is to compare the two times at \emph{different} positions chosen to have the same saddle point in the Laplace transform in time of the call price. Relative estimates for the difference of the two transforms then imply that the logarithm of the ratio of the speeds decays faster than any power. Even for real analytic functions, such decay does not imply vanishing. We use holomorphy of the resolvent in the square root of the spectral parameter to show that the ratio is identically one on a half-line. The argument for extending this equality to the lower cutoff uses only the observation corresponding to that cutoff.

\subsection{When does one marginal suffice?}
For $v>0$, the constant volatility $\sqrt{v/T}$ realizes $\mathcal N(f,v)$ at time $T$. It is the only realization, and uniqueness persists under suitable perturbations of the law.

For a continuous strictly increasing distribution function $F$, write $R=\Phi^{-1}\circ F$, where $\Phi$ is the standard Gaussian distribution function. This is the increasing map taking the given law to the standard Gaussian. For $\mathcal N(f,v)$ we have $R(x)=(x-f)/\sqrt v$. We measure the perturbation by the uniform distance of $\log R'$ from $-\tfrac12\log v$.

\begin{theorem}\label{thm:gauss}
\begin{enumerate}
\item If $X_T$ has law $\mathcal N(f,v)$ with $v>0$, then $m(\dd x)=(T/v)\dd x$. In particular, $X$ has the law of $f+\sqrt{v/T}\,W$.
\item For every $\eps>0$ there is $\eta>0$ with the following property. Suppose that two laws of mean $f$ have bi-Lipschitz rearrangements $R_i$ satisfying
\begin{equation}
 \|\log(\sqrt v\,R_i')\|_\infty\le\eta,\qquad i=1,2,
\end{equation}
for some $v>0$. Then each law has a unique generalized martingale realization at time $T$. Their volatilities satisfy
\begin{equation}\label{eq:neargoal}
 \|\log\sigma_1-\log\sigma_2\|_\infty
 \le (1+\eps)\|\log R_1'-\log R_2'\|_\infty .
\end{equation}
The limiting constant one is optimal. In this neighborhood the map from $\log R'$ to $\log\sigma$ is real analytic between $L^\infty$ spaces.
\end{enumerate}
\end{theorem}
The main difficulty in proving \textup{(ii)} is to exclude a second realization far from the constant volatility. We use \textup{(i)} and a compactness argument for this purpose. The proof in Section~\ref{sec:gauss} gives a convergent iteration for recovering the coefficient. We also prove a Lipschitz estimate of the form~\eqref{eq:neargoal} under a smallness assumption on the total variation of each $\log\sigma_i$, without prescribing a reference Gaussian (Theorem~\ref{thm:bv}).

\subsection{How accurately can one recover the volatility?}
The estimate~\eqref{eq:neargoal} involves the derivative of the rearrangement. Suppose instead that we measure the error in $W_1$ or directly in the call prices. Can we compensate for the weaker control by observing the law at more times?

Write $\mu^m_{t,x}$ for the law at time $t$ from $x$ for the speed density $m$. If we can also vary $x$, it is tempting to recover $\sigma(x)$ by taking $t$ small. Indeed, for bounded continuous $\sigma$, It\^o's isometry and dominated convergence give
\begin{equation}
 \E_x\left|\frac{X_t-x}{\sqrt t}-\sigma(x)\frac{W_t}{\sqrt t}\right|^2
 =\frac1t\int_0^t\E_x|\sigma(X_s)-\sigma(x)|^2\dd s\longrightarrow0.
\end{equation}
Thus $\E_x|X_t-x|/\sqrt t\to\sqrt{2/\pi}\,\sigma(x)$. The division by $\sqrt t$ is crucial. Even uniformly in $x$ and $t$, small \emph{absolute} errors in $W_1$ need not give small errors in the volatility in $L^1$ on a fixed interval.

Let $J$ be a compact interval of positive length and $C_m(t,K)$ the call price from $f$.

\begin{theorem}\label{thm:inst}
\begin{enumerate}
\item For every $\delta>0$ there exist real analytic volatilities $\sigma_n$ with common ellipticity bounds and limits one at both infinities satisfying $\|\sigma_n-1\|_\infty\le\delta$, such that the speed densities $m_n=\sigma_n^{-2}$ satisfy
\begin{equation}\label{eq:allstarts}
 \sup_{t>0,\,x\in\R}W_1(\mu^{m_n}_{t,x},\mathcal N(x,t))\longrightarrow0,
 \qquad
 \inf_n\|\sigma_n-1\|_{L^1(J)}>0 .
\end{equation}
For each $n$, $t>0$ and $x\in\R$, the law $\mu^{m_n}_{t,x}$ has a unique generalized martingale realization at time $t$ from $x$. If we replace $L^1(J)$ by $L^\infty(J)$ in~\eqref{eq:allstarts}, we can in addition require $\TV_\R(\log\sigma_n)\le\delta$.
\item Suppose $0<l\le m_i\le L<\infty$ on $\R$, with $l<L$, and let $\sigma_i=m_i^{-1/2}$. For $0<t_0<t_1$ put
\begin{align}
 \eps_C&=\sup_{t_0\le t\le t_1,\,K\in J}|C_{m_1}(t,K)-C_{m_2}(t,K)|,\\
 \eps_W&=\sup_{t_0\le t\le t_1}W_1(\mu^{m_1}_{t,f},\mu^{m_2}_{t,f}).
\end{align}
Then
\begin{equation}\label{eq:primitive}
 \sup_{x,y\in J}\left|\int_x^y(m_1-m_2)(z)\dd z\right|\le C\sqrt{\eps_C}\le C\sqrt{\eps_W}.
\end{equation}
If $\TV_J(\log\sigma_i)\le V$ for $i=1,2$, then for $1\le p<\infty$,
\begin{equation}\label{eq:variationlp}
 \|\sigma_1-\sigma_2\|_{L^p(J)}+\|m_1-m_2\|_{L^p(J)}
 \le C_p\min\left\{\eps_C^{\min\{1/3,1/(2p)\}},\eps_W^{1/(2p)}\right\}.
\end{equation}
The constants depend only on $l,L,J,f,t_0,t_1$ and, in~\eqref{eq:variationlp}, on $p,V$. For either error the exponents are optimal even if one observes all strikes and all positive times from $f$ and restricts to real analytic volatilities with an arbitrarily small positive bound on $\TV_\R(\log\sigma_i)$.
\end{enumerate}
\end{theorem}

Since the call payoff is $1$-Lipschitz, the convergence in~\eqref{eq:allstarts} implies uniform convergence of the prices over all strikes and maturities. Thus the instability occurs even at Brownian motion, within a class where a single observation suffices for uniqueness. The examples also explain the change of exponent at $p=3/2$ in the price estimate. Oscillations give the restriction $1/3$, concentration on a small interval the restriction $1/(2p)$. In particular, for $p=1$ the exponent improves from $1/3$ to $1/2$ when we measure the error in $W_1$.

In Section~\ref{sec:instability} we first return to the two observations of Theorem~\ref{thm:two}. Common ellipticity bounds on the line give a modulus of continuity for the speed mass of bounded intervals (Remark~\ref{rem:twostability}). Bounds only on a tail do not suffice even for an interval in that tail (Proposition~\ref{prop:tailinstability}). To obtain the rates in Theorem~\ref{thm:inst}, we integrate the equation for the prices in time. Whether two observations suffice for the same rates is one of the questions we leave open in Section~\ref{sec:open}.

\subsection*{Notation}
We write $A\lesssim B$ if $A\le CB$ for some finite positive constant $C$, and $A\asymp B$ if both $A\lesssim B$ and $B\lesssim A$. Constants may change from line to line. In estimates for uniformly elliptic diffusions they may depend on the ellipticity bounds and on the fixed observation times unless otherwise indicated. All norms of measurable coefficients and inequalities between them are understood in the essential sense.

\subsection*{Acknowledgments}
I thank Ilia Bouchouev and Prasad Tetali for bringing this problem to my attention.

\subsection*{Use of artificial intelligence}
OpenAI's Astra-6.3 and Gemini 4 Carbon were used extensively for this project. I set the research agenda and directed the work through feedback on the questions to pursue, the proofs and the exposition. Both models developed and checked arguments. Astra drafted the manuscript and revised it several times following feedback from me. My contribution to the technical execution of this project was minimal.

\section{Heat kernels and compactness}\label{sec:tools}

For the Brownian local time, time changes and the change of measure used below we refer to \cite{RY}. We use the time change of Section~\ref{sec:results}. The distinction between density with respect to speed and density with respect to Lebesgue measure will be important even when both exist. The former has two spatial derivatives in the sense of measures, regardless of the regularity of the speed. The latter is what we observe.

For a reflecting left endpoint, K\"uchler \cite[Proposition~2]{Kuechler} gives the symmetry, strict positivity and time analyticity of the heat kernel, as well as the equation it satisfies. For the parabolic equation with a speed measure as coefficient and the regularity of solutions, see also Ekstr\"om, Janson and Tysk \cite[Theorems~3.2 and~8.1, Corollary~8.2]{EJT}.

\subsection{Killing on an interval}
Let $J=(a,b)$ be bounded, and let $m$ be a finite nonnegative measure there. Stop the Brownian motion at the first exit from $J$ in \emph{Brownian time}, and absorb the time-changed process at the exit point. This convention also specifies what happens if the boundary lies in a gap. Write
\begin{equation}\label{eq:gdir}
 g_J(x,y)=2\frac{(\min(x,y)-a)(b-\max(x,y))}{b-a},\qquad
 G_m u(x)=\int_J g_J(x,y)u(y)m(\dd y).
\end{equation}
We use the zero extension of the kernel at either endpoint.

\begin{lemma}\label{lem:kernel}
For a continuous payoff $u$ on $\overline J$, let $\ell$ be the affine interpolation of its two endpoint values. Its expected value at time $t>0$, starting at $x$, is
\begin{equation}\label{eq:green}
 \ell(x)+\int_J q^J_m(t,x,y)(u-\ell)(y)m(\dd y),\qquad
 q^J_m(t,x,y)=\langle g_J(x,\cdot),\psi_t(G_m)g_J(y,\cdot)\rangle_{L^2(m)},
\end{equation}
where $\psi_t(v)=v^{-2}\e^{-t/v}$ for $v>0$ and $\psi_t(0)=0$. If $m(J)>0$, the kernel is strictly positive on $J\times J$. For fixed $t>0$ the expectation and the kernel are continuous under weak convergence of finite measures on $\overline J$, disregarding any masses at $a,b$.
\end{lemma}
\begin{proof}
Let $H$ be the first exit time of $B$ from $J$. Since $B$ stopped at $H$ is a bounded martingale, the expectation of $\ell$ is $\ell(x)$, even if the process exits at time zero. This proves the formula if $m=0$. We may therefore suppose that $m(J)>0$ and that $u(a)=u(b)=0$.

Denote by $P_t$ the killed transition operators. We first compute their integral in time. Changing variables by~\eqref{eq:clock} and using that $\dd L_s^y$ is carried by $\{s:B_s=y\}$, we obtain
\begin{align}
 \int_0^\infty P_tu(x)\dd t
 &=\E_x\int_0^H u(B_s)\dd\Gamma_s
 =\int_J u(y)\E_x L_H^y\,m(\dd y)\notag\\
 &=\int_J u(y)g_J(x,y)m(\dd y)=G_m u(x).
\end{align}
Indeed, by Tanaka's formula,
\begin{equation}
 \E_x L_H^y=\E_x|B_H-y|-|x-y|
 =\frac{b-x}{b-a}(y-a)+\frac{x-a}{b-a}(b-y)-|x-y|=g_J(x,y).
\end{equation}
Applying this first to compute the integral for $|u|$ justifies the changes of order. For $\lambda>0$, put $R_\lambda u=\int_0^\infty\e^{-\lambda t}P_tu\dd t$. The Markov property gives
\begin{align}
 G_m R_\lambda u(x)
 &=\int_0^\infty\int_0^\infty \e^{-\lambda t}P_{s+t}u(x)\dd t\dd s\notag\\
 &=\int_0^\infty P_vu(x)\frac{1-\e^{-\lambda v}}{\lambda}\dd v
 =\frac{G_m u(x)-R_\lambda u(x)}{\lambda}.
\end{align}
Here the occupation calculation applies also to bounded Borel functions vanishing at the endpoints. In particular $R_\lambda u=G_m(u-\lambda R_\lambda u)$ holds at \emph{every} $x$, including a starting point in a gap of the support.

To invert the Laplace transform, consider the form
\begin{equation}\label{eq:energy}
 \cE(u,v)=\tfrac12\int_J u'(x)\overline{v'(x)}\dd x
\end{equation}
on traces of $H^1_0(J)$ in $L^2(m)$. We always take the extension affine in each gap, which minimizes the energy by Cauchy--Schwarz. These extensions form a closed subspace of $H^1_0(J)$, and the traces are dense in $L^2(m)$ since they include the restrictions of smooth compactly supported functions. By~\eqref{eq:gdir}, $-(G_m u)''=2u m$ with zero boundary values. Consequently
\begin{equation}
 \cE(G_m u,v)=\int_J u\overline v\dd m.
\end{equation}
Indeed, replacing a test function by its affine interpolation changes neither side, since $(G_m u)'$ is constant on each gap. Thus $G_m$ is positive and injective, and is compact by boundedness of its kernel. Its inverse is the operator of~\eqref{eq:energy}. By the preceding calculation,
\begin{equation}
 R_\lambda u=G_m(\Id+\lambda G_m)^{-1}u
 =(\lambda+G_m^{-1})^{-1}u.
\end{equation}

We need to evaluate the inverse transform at $x$, whereas the spectral theorem gives it in $L^2(m)$. For $v=\e^{-tG_m^{-1}}u$, we have
\begin{align}
 |v(x)|&\le |J|^{1/2}\|v'\|_2
 =(2|J|)^{1/2}\|G_m^{-1/2}\e^{-tG_m^{-1}}u\|_{L^2(m)}\notag\\
 &\le (2|J|)^{1/2}\sup_{\xi>0}\big(\sqrt{\xi}\,\e^{-t\xi}\big)\|u\|_{L^2(m)}
 =\left(\frac{|J|}{\e t}\right)^{1/2}\|u\|_{L^2(m)} .
\end{align}
The bound on the derivative norm is integrable at zero. We may therefore take the Laplace transform in the form norm and then evaluate at $x$. The pointwise identity for $R_\lambda u$ and uniqueness of the Laplace transform give $P_tu(x)=v(x)$ for every $t>0$, by right continuity on the probabilistic side and continuity in the form norm on the spectral side. Finally,
\begin{equation}
 \e^{-tG_m^{-1}}=G_m\psi_t(G_m)G_m.
\end{equation}
Writing out the two outer factors gives precisely the kernel in~\eqref{eq:green}.

The formula shows continuity in both space variables and analyticity in $t>0$. The kernel is nonnegative for $y\in\supp m\cap J$ by the representation of $P_t$, and elsewhere by affine interpolation. To prove strict positivity, let $\rho$ be the largest eigenvalue of $G_m$ and let $\phi$ be a real normalized eigenfunction. If $\phi$ changed sign on sets of positive mass, then
\begin{equation}
 \langle G_m|\phi|,|\phi|\rangle-\langle G_m\phi,\phi\rangle
 =4\int_{J^2}g_J(x,y)\phi_+(x)\phi_-(y)m(\dd x)m(\dd y)>0,
\end{equation}
contradicting maximality. Choosing $\phi\ge0$, we have $\phi=\rho^{-1}G_m\phi>0$ throughout $J$. This also proves simplicity by orthogonality. Since the rest of the spectrum lies in $[0,\rho']$ for some $0<\rho'<\rho$, the corresponding contribution to $\e^{t/\rho}q_m^J(t,x,y)$ tends to zero. Indeed $\sup_{0<v\le\rho'}v^{-2}\e^{-t/v}=(\rho')^{-2}\e^{-t/\rho'}$ for $t\ge2\rho'$. Hence
\begin{equation}
 \lim_{t\to\infty}\e^{t/\rho}q_m^J(t,x,y)=\phi(x)\phi(y)>0 .
\end{equation}
For fixed $x,y\in J$ and $t>0$, analyticity now gives some $s\in(0,t)$ with $q_m^J(s,x,y)>0$. The diagonal $q_m^J(t-s,y,y)$ is positive by the contribution of $\phi$ alone. Thus if $y\in\supp m$, the integrand in
\begin{equation}
 q_m^J(t,x,y)=\int_J q_m^J(s,x,z)q_m^J(t-s,z,y)m(\dd z)
\end{equation}
is positive in a neighborhood of $y$. Affine interpolation with zero boundary values gives strict positivity also for the remaining $y$.

To prove continuity as $m$ varies, we use the two outer Green factors once more. If the masses are bounded by $M$, then $\|G_m\|\le M\|g_J\|_\infty$. Replacing $\psi_t$ by a polynomial $P$ in~\eqref{eq:green} makes an error at most
\begin{equation}
 M\|g_J\|_\infty^2\sup_{0\le v\le M\|g_J\|_\infty}|\psi_t(v)-P(v)|.
\end{equation}
For $P(v)=v^k$ the resulting expression is the integral of $\prod_{i=0}^{k+1}g_J(z_i,z_{i+1})$ against $m^{\otimes(k+1)}$ in $z_1,\ldots,z_{k+1}$, with $z_0=x$ and $z_{k+2}=y$. The integrand is continuous and vanishes if any variable is an endpoint. Weak convergence therefore gives convergence even for varying $x,y$. Uniform polynomial approximation proves the claim for the kernel, hence also for the expectation by another integration.
\end{proof}

\subsection{The interior heat equation}
For a nondegenerate normalized diffusion, write $I$ for the open interval between its two barriers. Suppose first that the interior speed is nonzero. We kill at the accessible endpoints and account for any absorption separately. At each infinite end the support of the speed is unbounded in that direction. Indeed, by~\cite[Theorem~7.9]{EHJT}, both integrals of $|x-f|$ against the speed on the two sides of $f$ are infinite, and $m$ is locally finite in $I$.

Let us explain how to exhaust $I$ by bounded intervals in Lemma~\ref{lem:kernel}. Take the cuts in the support, increasing the intervals to $I$. At a finite end separated from the interior support by a last gap, use the end itself as the cut and disregard the absorbing atom. Thus the mass in each open interval is finite. The choice of the cuts ensures that extension by zero of a function with zero boundary values, affine on the gaps of the smaller interval, is still affine on the gaps of the larger one.

On $I$ we take the closure of the union of these form domains in the norm $(\|u\|_{L^2(m)}^2+\cE(u,u))^{1/2}$. This is equivalently the completion of the traces of compactly supported $H^1$ functions in $I$, with the energy of their affine extensions. Indeed, one can approximate in $H^1_0$ on each bounded interval before interpolating, which only decreases the energy of the difference. To see that the completion gives functions on $I$, fix a compact interval $J_0\Subset I$ of positive $m$-mass. We have
\begin{align}
 |u(x)|&\le m(J_0)^{-1/2}\|u\|_{L^2(m)}
     +\operatorname{diam}(J_0\cup\{x\})^{1/2}\|u'\|_2,\\
 |u(x)-u(y)|&\le |x-y|^{1/2}\|u'\|_2 .\label{eq:trace}
\end{align}
The second estimate follows from Cauchy--Schwarz, and the first by taking $y\in J_0$ where $|u|$ does not exceed its quadratic mean. Thus a Cauchy sequence converges locally uniformly, with derivatives converging in $L^2(\dd x)$. Its limit is affine on the gaps and vanishes at each finite end by the second estimate. In particular a zero trace gives the zero function.

Denote the nonnegative operator of this form by $A$. For $\lambda>0$, the resolvent on a smaller interval, extended by zero, is the orthogonal projection of $(A+\lambda)^{-1}u$ onto the smaller form domain for the scalar product $\cE(v,w)+\lambda\langle v,w\rangle_{L^2(m)}$. Indeed both resolvents give $\langle u,w\rangle_{L^2(m)}$ on pairing with any $w$ in the smaller domain. Consequently these resolvents converge in the form norm and hence pointwise by~\eqref{eq:trace}. On the probabilistic side, for $0\le u\in C_c(I)$ the corresponding integrals are
\begin{equation}
 \E_x\int_0^{H}\e^{-\lambda\Gamma_s}u(B_s)\dd\Gamma_s,
\end{equation}
where $H$ is the Brownian exit time from the smaller interval. They increase to the integral up to exit from $I$.

To pass back to the semigroups, note that, for each compact $K\subset I$,
\begin{align}
 \sup_{x\in K}|(\e^{-tA}u)(x)|
 &\le C_K\big(\|\e^{-tA}u\|_{L^2(m)}
                +\|A^{1/2}\e^{-tA}u\|_{L^2(m)}\big)\notag\\
 &\le C_K\big(1+(2\e t)^{-1/2}\big)\|u\|_{L^2(m)}
\end{align}
by~\eqref{eq:trace} and the spectral theorem. We may thus identify the killed semigroup with $\e^{-tA}$ pointwise on $C_c(I)$ by the Laplace transform argument of Lemma~\ref{lem:kernel}. Evaluation at $x$ is represented by a row $q_m(t,x,\cdot)$ in $L^2(m)$, continuous in $x$ in this norm by the second estimate in~\eqref{eq:trace}. Taking the scalar product of two rows at time $t/2$ gives a continuous symmetric kernel at time $t$. By stopping, it dominates each smaller killed kernel on the support, so it is strictly positive there by Lemma~\ref{lem:kernel}. Affine interpolation gives positivity throughout $I$.

Write $\mu_t$ for the law at time $t$ and $q(t,x)=q_m(t,f,x)$. We claim that
\begin{equation}\label{eq:heatcolumn}
 \mu_t|_I=q(t,\cdot)m,\qquad
 \pa_{xx}q(t,\cdot)=2\pa_t q(t,\cdot)m .
\end{equation}
The first identity is the kernel representation just obtained. For the second, $q(t,\cdot)=\e^{-(t-s)A}q(s,\cdot)$ in $L^2(m)$ for $0<s<t$. Testing against a real $\varphi\in C_c^\infty(I)$, we obtain
\begin{align}
 \int_I q(t,x)\varphi''(x)\dd x
 &=-2\cE(q(t,\cdot),\varphi)
 =-2\langle A q(t,\cdot),\varphi\rangle_{L^2(m)}\notag\\
 &=2\int_I \pa_t q(t,x)\varphi(x)m(\dd x).
\end{align}
As in the proof of Lemma~\ref{lem:kernel}, the affine interpolation of $\varphi$ does not affect the pairing. Analyticity in $t$, locally uniformly in $x$, follows by writing the column as $\e^{-sA}\e^{-(t-2s)A}q(s,\cdot)$ for $0<2s<t$ and using the evaluation bound on the first factor.

By~\eqref{eq:heatcolumn} the spatial derivative is locally of bounded variation, with jump $2m\{y\}\pa_t q(t,y)$ at $y$. Integrating twice from $y$ to $v>y$ in $I$ gives
\begin{equation}
 \pa_x^+ q(t,y)=
 \frac{q(t,v)-q(t,y)-2\int_{(y,v)}(v-z)\pa_t q(t,z)m(\dd z)}{v-y}.
\end{equation}
In particular both one-sided derivatives are analytic in time, and we can differentiate this formula in time to obtain the corresponding slopes of the time derivatives.

Since $q(t,\cdot)$ is strictly positive in $I$, it follows from~\eqref{eq:heatcolumn} that $\mu_t$ and $m$ have the same null sets in $I$. In particular, their restrictions to $I$ have atoms at the same points, and one is absolutely continuous if and only if the other is. New \cite[Propositions~4.2, 4.4 and~4.5]{New} used the same positivity argument to answer the questions of \cite[\S8.3]{EHJT} concerning atoms and absolute continuity in the interior.

At a finite endpoint of $I$, the mass of $\mu_t$ is the probability of absorption there by time $t$. New \cite[p.~26 and Proposition~4.3]{New} puts an infinite atom at each finite endpoint. In Section~\ref{sec:results} we omit this atom if the interior speed already has infinite mass in every neighborhood of the endpoint.

We also have $\supp\mu_t\cap I=\supp m\cap I$. A finite barrier which is a limit of interior support points therefore belongs to $\supp\mu_t$. If separated by a last gap, replace the absorbing atom by a finite positive atom and put a new absorber beyond it. Cutting also on the opposite side of $f$, Lemma~\ref{lem:kernel} gives positive probability of being at the atom at time $t$. In particular the atom has been hit by then. Since the clock up to the first hit is unchanged, the original process has positive probability of absorption there by $t$. Consequently $I$ is the open convex hull of $\supp\mu_t$. If there is no interior speed, both endpoints must be finite and the law is just the initial projection onto them. In this case we set $q=0$ on $I$.

\begin{lemma}\label{lem:tanaka}
For an interior point $x$ and a true martingale as above,
\begin{align}
 U(t,x)&:=\E|X_t-x|-|f-x|=\E L_{A_t}^x,\\
 \int_I U(t,x)m(\dd x)&\le t,\qquad
 2(C(t,x)-C(0+,x))=\int_0^t q(s,x)\dd s .\label{eq:occupation}
\end{align}
Here $C(t,x)=\E[(X_t-x)_+]$ and $C(0+,x)$ uses the projected initial law.
\end{lemma}
\begin{proof}
Exhaust $I$ by the intervals above containing $f$, with cuts in the support or at a finite barrier across a last gap. Write $H$ for the Brownian exit time from one such interval. We first explain why we may use the martingale property of $X$ to remove this stopping. Since $B_H$ belongs to the support, $\Gamma_{H+\eps}>\Gamma_H$ for every $\eps>0$ on $\{\Gamma_H<\infty\}$. Indeed, by the strong Markov property, the increment of local time is strictly positive in a neighborhood of $B_H$ (see~\cite[Lemma~3.2]{EHJT}). On the other hand, as $u\uparrow H$ we have $L_u^x\uparrow L_H^x$ for every $x$. By monotone convergence $\Gamma_u\uparrow\Gamma_H$, even when $\Gamma_H=\infty$. Thus $A_s<H$ for $s<\Gamma_H$, and $A_{\Gamma_H}=H$ on $\{\Gamma_H<\infty\}$. Thus $\Gamma_H$ is the first exit time in physical time, possibly zero. Since $\{\Gamma_H\le s\}=\{H\le A_s\}\in\mathcal F_{A_s}$, optional sampling gives
\begin{equation}
 B_{A_t\wedge H}=X_{t\wedge\Gamma_H}
 =\E[X_t\mid\mathcal G_{t\wedge\Gamma_H}],
\end{equation}
where $\mathcal G_s=\mathcal F_{A_s}$ for the Brownian filtration $(\mathcal F_u)$. Thus the variables on the left are uniformly integrable as the cuts vary.

Since $\E H<\infty$, the stochastic integral in Tanaka's formula stopped at $A_t\wedge H$ has mean zero. We obtain
\begin{equation}
 \E L^x_{A_t\wedge H}=\E|B_{A_t\wedge H}-x|-|f-x|.
\end{equation}
As the intervals increase, $A_t\wedge H\uparrow A_t$ since the process stops at a barrier. Monotone convergence on the left and $L^1$ convergence on the right give the first identity. Integrating in $x$ gives
\begin{equation}
 \int_I U(t,x)m(\dd x)
 =\E\int_I L^x_{A_t}m(\dd x)\le t,
\end{equation}
since the clock is continuous up to the first barrier and may have accumulated less than $t$ at absorption.

We record a consequence for a cut which need not be in the support. For fixed Brownian time $u$, the bounded stopped martingale gives
\begin{equation}
 B_{u\wedge A_t\wedge H}=\E[B_{A_t\wedge H}\mid\mathcal F_u].
\end{equation}
Passing to the limit on the right in $L^1$ gives $B_{u\wedge A_t}=\E[B_{A_t}\mid\mathcal F_u]$. Thus Brownian motion stopped at $A_t$ is uniformly integrable, and we may sample it at any Brownian stopping time.

Let $0<s<t$ and $0\le\varphi\in C_c(I)$, extended by zero at absorption. The time spent at a barrier therefore makes no contribution. By the first identity and the change of variables in~\eqref{eq:clock},
\begin{align}
 \int_I\varphi(x)(U(t,x)-U(s,x))m(\dd x)
 &=\E\int_{A_s}^{A_t}\varphi(B_u)\dd\Gamma_u\notag\\
 &=\int_s^t \E\varphi(X_v)\dd v
 =\int_I\varphi(x)\int_s^t q(v,x)\dd v\,m(\dd x).
\end{align}
Since $\E X_v=f$, we have $U(t,x)-U(s,x)=2(C(t,x)-C(s,x))$. The equality with $\int_s^t q(v,x)\dd v$, so far obtained $m$-a.e., holds on the support by continuity. Both sides are affine across each gap. At a finite right barrier both calls vanish, and at a finite left barrier both equal $f-x$, so the difference has the same zero boundary values as the integral. This proves equality on $I$. Letting $s\downarrow0$ gives~\eqref{eq:occupation} by right continuity and uniform integrability on $[0,t]$.

For an ordinary uniformly elliptic diffusion we therefore have $2\pa_t C(t,x)=q(t,x)$ and $\pa_{xx}C(t,x)=m(x)q(t,x)$ a.e. in $x$. Dividing and recalling $m=\sigma^{-2}$ gives~\eqref{eq:dupire}.
\end{proof}

\subsection{Compactness of the speed measures}
In their proof of existence, Ekstr\"om, Hobson, Janson and Tysk \cite[Lemmas~3.12, 3.13 and \S5]{EHJT} extract a locally vaguely convergent subsequence of speeds realizing finitely supported approximations of the given law. Here we allow arbitrary approximations in $W_1$. In particular, the endpoints of the supports need not converge. To identify the limit, we stop the processes at two points in the open hull of the limiting law and bound the error in $W_1$ by the tails of the terminal laws, see~\eqref{eq:truncate}.
\begin{lemma}\label{lem:localize}
Let $\mu_j$ of mean $f$ converge in $W_1$ to a nondegenerate law $\mu$, and let $m_j$ be any realizations at $T$. On the open convex hull $I$ of $\supp\mu$ every continuous compactly supported test function is eventually integrable against the speeds. There is a common subsequence converging against all these tests to a locally finite measure. Every such limit realizes $\mu$ after normalization at the endpoints of $I$.
\end{lemma}
\begin{proof}
Set $U_j(x)=\int|z-x|\mu_j(\dd z)-|f-x|$ and define $U$ with $\mu$ in place of $\mu_j$. Since $z\mapsto|z-x|$ is $1$-Lipschitz for every $x$, we have $\|U_j-U\|_\infty\le W_1(\mu_j,\mu)$. Moreover, using the mean constraint, we find
\begin{equation}
 U(x)=
 \begin{cases}
  2\int(x-z)_+\mu(\dd z),&x\le f,\\
  2\int(z-x)_+\mu(\dd z),&x\ge f.
 \end{cases}
\end{equation}
Thus $\{U>0\}=I$, and the analogous assertion holds for $U_j$. Given a compact interval $K\subset I$, for $j$ large enough $K$ is contained in the open hull of $\supp\mu_j$ and
\begin{equation}
 \tfrac12\min_K U\cdot m_j(K)\le\int_K U_j(x)m_j(\dd x)\le T
\end{equation}
by~\eqref{eq:occupation}. Exhausting $I$ by compact intervals and extracting diagonally gives the asserted subsequential convergence. Denote any such limit by $m$.

Choose $l<f<r$ in $I$ with $m\{l,r\}=0$. Then the restrictions of $m_j$ to $(l,r)$ converge weakly on $[l,r]$ to the restriction of $m$. By Lemma~\ref{lem:kernel} the laws at $T$ with absorption at the cuts converge weakly, hence in $W_1$ by boundedness of $[l,r]$, to the corresponding law $\nu_{l,r}$ for $m$.

To estimate the error due to absorption, write $Y=B_{A_T}$ for the $j$th terminal variable and $Y'=B_{A_T\wedge H}$ for the variable with absorption, where $H$ is the first Brownian exit time from $(l,r)$. The cuts need not be in the support of $m_j$. By the uniform integrability in Brownian time proved in Lemma~\ref{lem:tanaka}, $Y'=\E[Y\mid\mathcal F_{A_T\wedge H}]$. In particular $\E[\1_{\{Y'=l\}}(Y-l)]=0$. Since $Y=Y'$ unless $Y'\in\{l,r\}$, we obtain
\begin{align}
 \E|Y-Y'|
 &=\E\big[\1_{\{Y'=l\}}|Y-l|+\1_{\{Y'=r\}}|Y-r|\big]\notag\\
 &=2\E\big[\1_{\{Y'=l\}}(l-Y)_++\1_{\{Y'=r\}}(Y-r)_+\big]\notag\\
 &\le 2\int\big((l-z)_++(z-r)_+\big)\mu_j(\dd z).
\end{align}
Here we used $|Y-l|=2(l-Y)_++Y-l$ and $|Y-r|=2(Y-r)_++r-Y$. Bounding the Wasserstein distance by the cost of this coupling and letting $j\to\infty$ yields
\begin{equation}\label{eq:truncate}
 W_1(\mu,\nu_{l,r})\le
 2\int\big((l-z)_++(z-r)_+\big)\mu(\dd z).
\end{equation}
As $(l,r)$ increases to $I$ through such cuts, the integrand tends to zero $\mu$-a.e. and is bounded by $|z-f|$. In particular $\nu_{l,r}\to\mu$ in $W_1$.

Normalize $m$ at the finite ends of $I$. We verify that $A_T$ for this speed is finite a.s. If either end is finite, $A_T$ is bounded by the Brownian hitting time of that end. If $I=\R$, then $m$ cannot vanish identically, for otherwise $\nu_{l,r}$ would be supported on the two cuts, contradicting tightness on exhaustion. Choose a compact set of positive $m$-mass. By recurrence, $L_u^x\uparrow\infty$ a.s. for each fixed $x$. By Fubini this holds a.s. for $m$-a.e. $x$ in the compact set, whence $\Gamma_u\uparrow\infty$.

Finally, realize all the truncations of $m$ on the same Brownian path. As $H$ increases to the exit time from $I$, we have $B_{A_T\wedge H}\to B_{A_T}$ a.s. Since the laws converge in $W_1$, the limit has law $\mu$ and the convergence holds in $L^1$. For each $u\ge0$, passing to the limit in
\begin{equation}
 \E[B_{A_T\wedge H}\mid\mathcal F_u]=B_{u\wedge A_T\wedge H}
\end{equation}
shows that $B$ stopped at $A_T$ is a uniformly integrable martingale. Sampling at $A_s\le A_t\le A_T$ gives the martingale property through $T$, including $A_{0-}=0$. By~\cite[Theorem~7.9]{EHJT} this implies the martingale property on every finite horizon.
\end{proof}

\section{What a single marginal law determines}\label{sec:rigid}

Fix a law $\mu$ at time $T$ and let $I$ be the open convex hull of its support. When the interior speed is nonzero, the identity $\mu(\dd x)=q(T,x)m(\dd x)$ on $I$ expresses the observed law as the product of two unknowns. We first compare two such factorizations. We then ask which properties of $m$ can be read off from $\mu$ without knowing $q$.

\subsection{The ratio of two speed measures}
If two realizations of the same $\mu$ have speed measures $m_1,m_2$, the restrictions of these measures to $I$ are mutually absolutely continuous. On $\supp\mu\cap I$ there is a unique continuous representative $r$ of $\dint m_2/\dint m_1$. Indeed, if $q_i(T,x)$ denotes the heat kernel from $f$ relative to $m_i$, then $r=q_1(T,\cdot)/q_2(T,\cdot)$ there.
\begin{theorem}\label{thm:rigid}
Suppose the two realizations are distinct. Extend $r$ to $I$ by the quotient of the two heat kernels. On each compact subinterval of $I$ there is a finite partition such that on the interior of each piece either both one-sided derivatives of $r$ have the same strict sign throughout, or $r$ is constant and the piece has no interior support point. In particular, for every $c>0$ the set $\{x\in\supp\mu\cap I:r(x)=c\}$ is locally finite in $I$. If the support fills $I$, the points where either one-sided derivative vanishes are locally finite as well.
\end{theorem}
Thus, in the ordinary case, even proportionality of the speeds on a set of positive Lebesgue measure implies equality everywhere, up to null sets. In particular, a single law determines the coefficient within the class of uniformly elliptic volatilities constant on some right half-line. Neither the constant nor the cutoff need be known. This is to be compared with Theorem~\ref{thm:many}, where both limits can be prescribed. Local finiteness does allow accumulation at the endpoints of $I$, including infinity.

For comparison, in the Black--Scholes setting, suppose that the prices at a single maturity agree on an interval of strikes. A result of Bouchouev and Isakov \cite{BI} gives equality of the volatilities on this interval provided they agree on some open subinterval. See Isakov \cite[Theorem~9.3.1]{IPDE} and, for agreement near an endpoint, Liu and Dou \cite[Theorem~2.1]{LD}. In Theorem~\ref{thm:rigid} we use the whole marginal law.

In the remark following \cite[Theorem~9.3.1]{IPDE}, Isakov attributes to M.~Yamamoto the observation that the subinterval hypothesis can be dispensed with for smooth coefficients. We are unaware of a published proof. In comparing the two problems, one should keep in mind that the volatility in \cite[\S9.3]{IPDE} is relative to the stock price, which takes values in $(0,\infty)$, whereas \eqref{eq:sde} is posed on the line with absolute volatility $\sigma$. Theorem~9.3.2 of \cite{IPDE} treats the case in which the relative volatility is prescribed to be constant outside a sufficiently small interval about the current stock price.

The proof of Theorem~\ref{thm:rigid} uses the following observation. We can eliminate the speed from the spatial heat equation. Indeed, by \eqref{eq:heatcolumn},
\begin{equation}\label{eq:eliminate}
 \pa_{xx}q(t,\cdot)=2\frac{\pa_t q(t,\cdot)}{q(T,\cdot)}\mu
\end{equation}
in the common open hull $I$. There is no assumption that $\mu$ has a density. The denominator in \eqref{eq:eliminate} is an unknown function. One can nonetheless pose a Cauchy problem in $x$ for this equation, provided the data at a \emph{single} spatial point are given as functions of time.

\begin{lemma}\label{lem:propagate}
Let $Q,H$ satisfy \eqref{eq:eliminate} with the regularity and positivity above in a neighborhood of time $T$. If $Q,H$ and their right spatial derivatives agree at $y\in I$ throughout a time neighborhood of $T$, they agree at time $T$ on $I$.
\end{lemma}
\begin{proof}
Put $W=Q-H$. By~\eqref{eq:eliminate} the jump of $\pa_x Q$ at $y$ is $2\mu\{y\}\pa_t Q(t,y)/Q(T,y)$, and similarly for $H$. Since the values agree as functions of time, the jumps agree. Thus both the right and the left slope of $W$ vanish at $y$.

Fix $x>y$ in $I$. Subtracting the equations and integrating twice from $y$, we obtain, for $y\le v\le x$,
\begin{align}
 W(t,v)
 &=2\int_{(y,v)}(v-z)\left(\frac{\pa_t Q(t,z)}{Q(T,z)}
                              -\frac{\pa_t H(t,z)}{H(T,z)}\right)\mu(\dd z)\notag\\
 &=2\int_{(y,v)}(v-z)\left(\frac{\pa_t W(t,z)}{Q(T,z)}
   -\frac{\pa_t H(t,z)W(T,z)}{Q(T,z)H(T,z)}\right)\mu(\dd z).
\end{align}
Choose $R>0$ so that the columns are holomorphic on a neighborhood of $|t-T|\le R$, with $Q,H,\pa_t H$ bounded uniformly for $z\in[y,x]$. The identity extends to this disk by analyticity, and the two denominators at time $T$ are bounded away from zero. For $0<r<s\le R$ write $E_r(z)=\sup_{|t-T|\le r}|W(t,z)|$. Cauchy's estimate gives $\sup_{|t-T|\le r}|\pa_t W(t,z)|\le E_s(z)/(s-r)$, whence
\begin{equation}
 E_r(v)\le C\big(1+(s-r)^{-1}\big)\int_{(y,v)}(v-z)E_s(z)\mu(\dd z).
\end{equation}

In iterating this inequality we lose a factor of order $n$ at each differentiation if we divide the available radius into $n$ equal parts. We keep the factors $v-z$ to compensate for this loss. Indeed, using the radii $R/2+jR/(2n)$ for $0\le j\le n$ and putting $z_0=x$, we find
\begin{align}
 E_{R/2}(x)
 &\le \big(C(1+2n/R)\big)^n
 \int_{y<z_n<\cdots<z_1<x} E_R(z_n)
       \prod_{j=1}^n (z_{j-1}-z_j)\mu(\dd z_j)\notag\\
 &\le \sup_{[y,x]}E_R\,\big(C(1+2n/R)\big)^n
      \left(\frac{x-y}{n}\right)^n\frac{\mu([y,x])^n}{n!}.
\end{align}
For the last line we used that the lengths have sum $x-z_n\le x-y$ and the arithmetic-geometric mean inequality. Also the $n!$ strict orderings have the same product measure and are disjoint, even if $\mu$ has atoms. Since $(1+2n/R)/n$ is bounded, the last line tends to zero. Reflecting about $y$ and using equality of the left slopes gives the assertion for $x<y$.
\end{proof}

\subsubsection{Proof of Theorem~\ref{thm:rigid}}
If there is no interior speed, the initial projection onto the two barriers is the only realization. We may therefore suppose that the interior speeds are nonzero. Put $q_i=q_{m_i}(\cdot,f,\cdot)$ and $r=q_1(T,\cdot)/q_2(T,\cdot)$. We first prove the assertion just to the right of a fixed $y\in I$.

Set $c=r(y)$. We want to compare $q_1(T,\cdot)$ with $cq_2(T,\cdot)$, which agrees with it at $y$. Multiplication by $c$ alone leaves the right side of~\eqref{eq:eliminate} unchanged and multiplies the left side by $c$. This suggests changing also the time variable. For $t$ close to $T$, put
\begin{equation}
 Q(t,x)=q_1(t,x),\qquad H(t,x)=c q_2(T+c(t-T),x) .
\end{equation}
Indeed, writing $s=T+c(t-T)$, we have
\begin{equation}
 \pa_{xx}H(t,\cdot)
 =2c\frac{\pa_t q_2(s,\cdot)}{q_2(T,\cdot)}\mu
 =2\frac{\pa_t H(t,\cdot)}{H(T,\cdot)}\mu.
\end{equation}
For $j\ge0$ write $u_j=\pa_t^j(Q-H)(T,\cdot)$ and $b_j=\pa_t^{j+1}H(T,\cdot)/H(T,\cdot)$. Differentiating~\eqref{eq:eliminate} in time and using $\mu=Q(T,\cdot)m_1$ gives
\begin{align}
 u_j''&=2\left(\pa_t^{j+1} Q(T,\cdot)
            -\frac{Q(T,\cdot)}{H(T,\cdot)}\pa_t^{j+1}H(T,\cdot)\right)m_1\notag\\
 &=2\left(u_{j+1}
            -\frac{Q(T,\cdot)-H(T,\cdot)}{H(T,\cdot)}
               \pa_t^{j+1}H(T,\cdot)\right)m_1.
\end{align}
In particular,
\begin{equation}\label{eq:jets}
 u_j''=2(u_{j+1}-b_j u_0)m_1,\qquad
 u_0=(r-c)q_2(T,\cdot).
\end{equation}

Suppose that $u_j(y)=u_{j,+}'(y)=0$ for every $j$. By analyticity in time of the values and the right slopes, Lemma~\ref{lem:propagate} gives $q_1(T,\cdot)=cq_2(T,\cdot)$ on $I$. It follows that $m_2=cm_1$ with the same normalized barriers. By~\eqref{eq:clock} the second process at $T$ then has the law of the first at $T/c$. But for any $x\in I$ and $0<s<t$, we have
\begin{equation}
 2(C_1(t,x)-C_1(s,x))=\int_s^t q_1(v,x)\dd v>0
\end{equation}
by~\eqref{eq:occupation}. Equality of the first law at $T$ and $T/c$ therefore forces $c=1$, contrary to distinctness.

Let $N$ be the first index at which $(u_N(y),u_{N,+}'(y))\ne(0,0)$. Since $u_0(y)=0$, if $N=0$ we have $r'_+(y)=u'_{0,+}(y)/q_2(T,y)\ne0$. Both one-sided derivatives of $r$ tend to this limit from the right, since the slopes of the columns are locally of bounded variation. If $(y,y+\delta)$ is free of speed for some $\delta>0$, then $r$ is a quotient of affine functions there. Its derivative has constant numerator after putting it over the square of the denominator, so it vanishes identically or has a strict sign.

It remains to consider $N\ge1$ with support points accumulating from the right. Choose $\epsilon\in\{-1,1\}$ so that $\epsilon u_N>0$ just to the right of $y$. This is possible by the value at $y$ if it is nonzero, and otherwise by the right derivative there. Put
\begin{equation}
 Vg(x)=2\int_{(y,x)}(x-z)g(z)m_1(\dd z),\qquad W=V^N u_N.
\end{equation}
For $j<N$ the two zero initial data and~\eqref{eq:jets} give $u_j=Vu_{j+1}-V(b_j u_0)$. The atom at $y$ is excluded since we start with the right slope. Substituting successively gives
\begin{equation}\label{eq:volterraseed}
 u_0=W-\sum_{j<N} V^{j+1}(b_j u_0).
\end{equation}
We will show that, after taking either one-sided derivative, the sum is small compared with $|W'_-(x)|$. Indeed, as $m_1((y,x))>0$ for every $x>y$ near $y$, each application of $V$ preserves strict positivity on this punctured neighborhood. Thus $\epsilon W$ is strictly positive and convex there, with $\epsilon W(y)=0$. In particular
\begin{equation}
 0<|W(x)|\le (x-y)|W'_-(x)|,\qquad
 \epsilon W'_+(x)\ge\epsilon W'_-(x)=|W'_-(x)|>0 .
\end{equation}

For the moment fix $x>y$ and take all supremum norms on $[y,x]$. Put
\begin{equation}
 \tau=2(x-y)m_1((y,x]),\qquad
 \delta=\sum_{j<N}\|b_j\|_\infty\tau^{j+1}.
\end{equation}
Since $\|Vg\|_\infty\le\tau\|g\|_\infty$ and $\|W\|_\infty=|W(x)|$, it follows from~\eqref{eq:volterraseed} that
\begin{equation}
 \|u_0\|_\infty\le |W(x)|+\delta\|u_0\|_\infty,\qquad
 \|u_0\|_\infty\le\frac{|W(x)|}{1-\delta}
\end{equation}
for $x$ sufficiently close to $y$, since $\delta\to0$. The two derivatives can differ at an atom. Indeed,
\begin{equation}
 (Vg)'_-(x)=2\int_{(y,x)}g(z)m_1(\dd z),\qquad
 (Vg)'_+(x)=2\int_{(y,x]}g(z)m_1(\dd z).
\end{equation}
Bounding both by $2m_1((y,x])\|g\|_\infty$ in absolute value and using~\eqref{eq:volterraseed}, we obtain
\begin{align}
 |u'_{0,\pm}(x)-W'_\pm(x)|
 &\le 2m_1((y,x])\sum_{j<N}\tau^j\|b_j\|_\infty\|u_0\|_\infty\notag\\
 &\le \frac{\delta}{1-\delta}\frac{|W(x)|}{x-y}
 \le \frac{\delta}{1-\delta}|W'_-(x)|.
\end{align}
Finally we differentiate the quotient $r-c=u_0/q_2(T,\cdot)$. By the last two estimates,
\begin{align}
 \epsilon q_2(T,x)r'_\pm(x)
 &=\epsilon u'_{0,\pm}(x)
   -\epsilon u_0(x)\frac{\pa_x^\pm q_2(T,x)}{q_2(T,x)}\notag\\
 &\ge\left(1-\frac{\delta}{1-\delta}
              -\frac{C(x-y)}{1-\delta}\right)|W'_-(x)|>0
\end{align}
for $x$ close enough to $y$. Here the logarithmic derivatives of $q_2(T,\cdot)$ are locally bounded by positivity and local bounded variation of the slopes. This proves the assertion on the right, and reflection gives the assertion on the left.

Cover the given compact interval by finitely many of the resulting two-sided neighborhoods. Partition at their centers and endpoints lying in the interval. Each open piece is contained on one side of a center in a covering neighborhood. On a piece where the derivatives have strict sign, $r$ is strictly monotone by local absolute continuity. Such a piece meets a given level at most once, whereas a constant piece contains no interior support point. This proves local finiteness of each level on the support. If the support fills $I$, only partition points can have either one-sided derivative zero.

\subsection{Analyticity of the law and of the speed}
If $\mu$ has density $p$ on an interval, then the speed density there is $p/q(T,\cdot)$ whenever the interior speed is nonzero. As observed by New \cite[p.~42]{New}, this gives continuity of the volatility when $p$ is continuous and strictly positive. To pass from analyticity of $p$ to analyticity of the speed, we use the analyticity in time of the heat kernel to sum the spatial integral equations for its time derivatives.
\begin{lemma}\label{lem:analytic}
On an open interval $J$ inside the open hull the law has a real analytic density if and only if the speed does. On each component the zeros have the same orders unless the densities vanish identically.
\end{lemma}
\begin{proof}
If the interior speed vanishes, both densities vanish on $J$. Otherwise, since $q(T,\cdot)$ is continuous and strictly positive, analyticity of either density gives continuous representatives of both, with $p=mq(T,\cdot)$ by~\eqref{eq:heatcolumn}. We need to show that $q(T,\cdot)$ is analytic in either case.

Fix $y\in J$ and put $q_j=\pa_t^j q(T,\cdot)$. Differentiating~\eqref{eq:heatcolumn} shows that $q_j''=2m q_{j+1}$, now with continuous right side. On a compact neighborhood of $y$ in $J$, Cauchy's estimate in time gives $\|q_j\|_\infty\le CA^j j!$. For the slope at $y$, take $h>0$ fixed with $[y,y+h]$ in this neighborhood. Then
\begin{equation}
 |q_j'(y)|\le \frac{2}{h}\|q_j\|_\infty+\frac h2\|q_j''\|_\infty
 \le \frac{2}{h}\|q_j\|_\infty+h\|m\|_\infty\|q_{j+1}\|_\infty.
\end{equation}
Since $j+1\le2^j$, increasing $C,A$ gives $|q_j'(y)|\le CA^j j!$ as well.

Set $u_j(z)=q_j(y)+(z-y)q_j'(y)$. Integrating the differential equation twice gives $q_j=u_j+V_m q_{j+1}$ on the real interval, where
\begin{equation}
 V_a u(z)=2\int_y^z(z-w)a(w)u(w)\dd w .
\end{equation}
We also use this operator on the closed disk $|z-y|\le r$, integrating along the segment, for functions continuous on the disk and holomorphic in its interior. The usefulness of integrating twice is that we gain a factor $1/(2j)!$ after $j$ iterations, which more than compensates for the growth of the time derivatives.

Indeed, if $\|a\|_\infty\le M$, induction gives
\begin{equation}
 |V_a^j u(z)|\le\frac{(2M)^j|z-y|^{2j}}{(2j)!}\|u\|_\infty .
\end{equation}
To pass from $j$ to $j+1$, put $w=y+s(z-y)$ and use
\begin{align}
 |V_a^{j+1}u(z)|
 &\le\frac{(2M)^{j+1}|z-y|^{2j+2}}{(2j)!}\|u\|_\infty
       \int_0^1(1-s)s^{2j}\dd s\notag\\
 &=\frac{(2M)^{j+1}|z-y|^{2j+2}}{(2j+2)!}\|u\|_\infty .
\end{align}
The same estimate holds for a product of $j$ such operators, with $M^j$ replaced by the product of the coefficient norms. For $\|a\|_\infty,\|b\|_\infty\le M$ we therefore obtain
\begin{align}
 \|(V_a^j-V_b^j)u\|_\infty
 &\le\sum_{k=0}^{j-1}\|V_a^k V_{a-b}V_b^{j-1-k}u\|_\infty\notag\\
 &\le\frac{(2r^2)^j j M^{j-1}}{(2j)!}\|a-b\|_\infty\|u\|_\infty.
\end{align}
All these bounds also hold for continuous functions on the real diameter alone.

Consequently $H_a=\sum_{j=0}^\infty V_a^j u_j$ converges uniformly. More precisely, using $\|u_j\|_\infty\le 2CA^j j!$ for $r\le1$, we have
\begin{align}
 \|H_a-u_0\|_\infty
 &\le 2C\sum_{j\ge1}\frac{(2AMr^2)^j j!}{(2j)!}\le C_M r^2,\\
 \|H_a-H_b\|_\infty
 &\le 2C\sum_{j\ge1}\frac{(2Ar^2)^j j M^{j-1}j!}{(2j)!}\|a-b\|_\infty
 \le C_M r^2\|a-b\|_\infty.
\end{align}
In both lines the series after factoring out $r^2$ converges even at $r=1$. On the real diameter, iteration gives
\begin{equation}
 q_0=\sum_{j=0}^{n-1}V_m^j u_j+V_m^n q_n,\qquad
 \|V_m^n q_n\|_\infty\le C\frac{(2A\|m\|_\infty r^2)^n n!}{(2n)!}\longrightarrow0.
\end{equation}
Thus $q_0=H_m$ there. If $m$ is analytic, we may take its holomorphic extension for $a$ and obtain a holomorphic extension of $q_0$, hence also of $p$.

Conversely, suppose $p$ is analytic and extend it holomorphically to a neighborhood of the disk, decreasing $r$ if necessary. Fix $M>2m(y)$. Uniformly for $\|a\|_\infty\le M$, we have
\begin{equation}
 |H_a(z)-q_0(y)|\le r|q_0'(y)|+C_M r^2 .
\end{equation}
In particular $|H_a|\ge q_0(y)/2$ for $r$ sufficiently small. Since $p(y)/q_0(y)=m(y)$, we can further decrease $r$ so that
\begin{align}
 \left\|\frac p{H_a}\right\|_\infty
 &\le\frac{2\|p\|_\infty}{q_0(y)}<M,\\
 \left\|\frac p{H_a}-\frac p{H_b}\right\|_\infty
 &\le\frac{4\|p\|_\infty}{q_0(y)^2}C_M r^2\|a-b\|_\infty
 \le\tfrac12\|a-b\|_\infty .
\end{align}
Thus $a\mapsto p/H_a$ has a unique fixed point in the closed ball of radius $M$ on the disk, and likewise on the real diameter. On the latter, $\|m\|_\infty<M$ by continuity for $r$ small, and $m=p/H_m$. Uniqueness identifies $m$ with the restriction of the holomorphic fixed point. Finally, the factor $q_0$ is strictly positive, so $p$ and $m$ have the same orders of vanishing.
\end{proof}

\subsection{Which laws admit a uniformly elliptic realization?}\label{sec:range}
In the existence theorem recalled in Section~\ref{sec:existence} the speed measure need not have a density. New \cite[Proposition~4.1]{New} showed that the realizing diffusion is regular on the open hull if and only if the law charges every open subinterval of the hull. When can we take the speed to have a density bounded above and away from zero on $\R$? We give two criteria, one in terms of the increasing rearrangement and the other in terms of the density and the prices. The first will be useful near a Gaussian law. The second can be applied on just one tail.
\begin{theorem}\label{thm:range}
Let $\mu$ be a probability measure on $\R$ of mean $f$, $F$ its distribution function and $\Phi$ the standard Gaussian distribution function. The following are equivalent.
\begin{enumerate}
\item $\mu$ is the law of a uniformly elliptic diffusion at $T$.
\item The increasing rearrangement $g=F^{-1}\circ\Phi$ is bi-Lipschitz on $\R$.
\item $\mu$ has a density $p$ such that $p,1/p\in L^\infty_{\mathrm{loc}}(\R)$ and
\begin{equation}
 c|x-f|^2\le \frac{p(x)}{O(x)}\le C|x-f|^2
 \quad\text{for a.e. } x\text{ with } |x-f|\text{ sufficiently large},
\end{equation}
where $0<c\le C<\infty$ and $O(x)=\int(y-x)_+\mu(\dd y)-(f-x)_+$.
\end{enumerate}
Moreover, if $d\le g'\le D$ a.e. in \textup{(ii)}, with $0<d\le D<\infty$, then \emph{every} generalized martingale realization has a speed density bounded above and away from zero by constants depending only on $d,D,T$.
\end{theorem}

Here $F^{-1}(u)=\inf\{x:F(x)\ge u\}$. Thus, as soon as one realization is uniformly elliptic, so is every competitor. We will use this observation in Section~\ref{sec:gauss} to deduce uniqueness among all generalized realizations.

For the rest of this section we translate so that $f=0$ and denote the speed measure and, when it exists, its density by $m$. We take $x>0$, the case $x<0$ following by reflection. Write
\begin{equation}
 O(x)=\int_x^\infty(y-x)p(y)\dd y
\end{equation}
on the right and use the corresponding put on the left. If $m$ has a density locally bounded above and away from zero on $\R$, then $C(0+,x)=0$ for $x>0$. By \eqref{eq:heatcolumn} and Lemma~\ref{lem:tanaka}, we have for a.e. $x>0$,
\begin{equation}\label{eq:price-ratio}
 \frac{p(x)}{O(x)}
   =2m(x)\frac{q(T,x)}{\int_0^T q(t,x)\dd t}.
\end{equation}
The important point will be to estimate the quotient on the right \emph{before} knowing that $m$ is bounded at infinity.

\subsubsection{Two conditions on the law}
Let $Z$ be a standard Gaussian random variable with density $\phi$ and distribution function $\Phi$. Suppose first that $g=F^{-1}\circ\Phi$ satisfies \textup{(ii)}, with $d\le g'\le D$ a.e. Since $g(Z)$ has law $\mu$, we have
\begin{equation}
 |g(0)|=|\E(g(0)-g(Z))|\le D\E|Z|,
 \qquad p(g(z))g'(z)=\phi(z)\quad\text{for a.e. }z .
\end{equation}
Indeed, $g$ and its inverse are absolutely continuous on compact intervals, so the second identity follows by change of variables. In particular, for $|g(z)|\le R$ we have $|z|\le (R+D\E|Z|)/d$, giving upper and lower bounds for $p$ on $[-R,R]$ depending only on $R,d,D$.

For $z\ge1$ such that $g(z)>0$, we claim that
\begin{equation}\label{eq:gauss-call}
 O(g(z))=\int_0^\infty(g(z+u)-g(z))\phi(z+u)\dd u
 \asymp \frac{\phi(z)}{z^2}
\end{equation}
with constants depending only on $d,D$. Indeed, $du\le g(z+u)-g(z)\le Du$ and, changing variables $v=zu$, we find
\begin{equation}
 \int_0^\infty u\phi(z+u)\dd u
 =\frac{\phi(z)}{z^2}\int_0^\infty v\e^{-v-v^2/(2z^2)}\dd v
 \asymp\frac{\phi(z)}{z^2}.
\end{equation}
For the lower bound it suffices to integrate over $0\le v\le1$. Consequently,
\begin{equation}
 \frac{p(g(z))}{O(g(z))}\asymp z^2\asymp g(z)^2
\end{equation}
for a.e. sufficiently large $z$, where we used $dz\le g(z)-g(0)\le Dz$. As $g$ takes null sets to null sets, this proves the right tail estimate in \textup{(iii)}. Both the constants and the starting point of the estimate can be chosen in terms of $d,D$ alone. Applying the same argument to $-g(-z)$ gives the left tail estimate.

Conversely, suppose \textup{(iii)} holds. To bound the derivative of $\Phi^{-1}\circ F$, we need to compare $p$ with $1-F$. The hypothesis compares $p$ with a second integral of $p$. To pass from one integral to the other, set $Q=p/O$ and use $O'=-(1-F)$, $O''=p$ on the right. The function
\begin{equation}
 w=-\frac{O'}{O}=\frac{1-F}{O}
 \quad\text{satisfies}\quad w'=w^2-Q\quad\text{a.e.}
\end{equation}
It is positive and locally absolutely continuous since $\mu$ has full support.

Fix $x\ge1$ sufficiently large that $cx^2\le Q(y)\le4Cx^2$ for a.e. $y\in[x,x+1/x]$. Take $A>\max(2,\sqrt{8C})$. If $w(x)>Ax$, then as long as $w(y)>Ax$ on this interval, $w'\ge w^2/2$ a.e. Thus $w$ stays above $Ax$ throughout the interval and
\begin{equation}
 \frac1{w(x+1/x)}\le\frac1{w(x)}-\frac1{2x}<0,
\end{equation}
a contradiction. Take now $0<a<\min(c/2,\sqrt{c/2})$. If $w(x)<ax$, then $w'\le-cx^2/2$ a.e. as long as $w<ax$. Again this persists on the entire interval, giving $w(x+1/x)\le w(x)-cx/2<0$. We conclude that $ax\le w(x)\le Ax$. Hence
\begin{align}
 -\frac{\dint}{\dint x}\log(1-F(x))
 &=\frac{p(x)}{1-F(x)}=\frac{Q(x)}{w(x)}\asymp x,\\
 -\log(1-F(x))&\asymp x^2
\end{align}
by integration from a fixed sufficiently large point.

For $z\ge1$, the same change of variables as in the proof of \eqref{eq:gauss-call} gives
\begin{equation}
 1-\Phi(z)=\frac{\phi(z)}z\int_0^\infty\e^{-v-v^2/(2z^2)}\dd v\asymp\frac{\phi(z)}z.
\end{equation}
Thus $-\log(1-\Phi(z))\asymp z^2$. Setting $z=\Phi^{-1}(F(x))$ and using $1-F(x)=1-\Phi(z)$, we obtain $z\asymp x$ and
\begin{equation}
 (\Phi^{-1}\circ F)'(x)
 =\frac{p(x)}{1-F(x)}\frac{1-\Phi(z)}{\phi(z)}
 \asymp\frac{x}{z}\asymp1 .
\end{equation}
Reflection gives the same derivative bounds on the left. On compact intervals they follow from the local bounds on $p$ and the fact that $F$ takes values strictly between zero and one. Since $\Phi^{-1}\circ F$ is locally absolutely continuous, integration gives \textup{(ii)} by inversion.

\subsubsection{Uniform estimates on compact intervals}\label{sec:compact}
Fix $d,D$ in \textup{(ii)}. By~\cite[Theorem~2.3]{EHJT}, each such law has at least one generalized realization. Consider \emph{any} realization. Since the law has full support and $q(T,\cdot)$ is strictly positive, \eqref{eq:heatcolumn} gives a speed density $m=p/q(T,\cdot)$. This already gives bounds on compact sets which could depend on the realization. We claim that for every compact interval $K$,
\begin{equation}\label{eq:compactuniform}
 0<c_K\le m\le C_K\quad\text{a.e. on }K,
\end{equation}
with constants depending only on $K,d,D,T$.

It suffices to show that from every sequence of such realizations one can extract a subsequence on which $q(T,\cdot)$ is bounded above and away from zero on $K$. Indeed, the corresponding bounds for $p$ are already uniform. If \eqref{eq:compactuniform} failed, we could choose a sequence along which $\|m\|_{L^\infty(K)}+\|1/m\|_{L^\infty(K)}$ tends to infinity.

Let $g_j$ be the rearrangements and $m_j$ the speeds. By the bound on $g_j(0)$ and Arzel\`a--Ascoli, we may suppose that $g_j\to g$ locally uniformly, where $g$ satisfies the same two Lipschitz bounds. As $|g_j(Z)|\le D(\E|Z|+|Z|)$, dominated convergence gives $g_j(Z)\to g(Z)$ in $L^1$. Thus the laws converge in $W_1$ and the limit has full support. By Lemma~\ref{lem:localize}, after a further extraction $m_j$ converges locally vaguely to a realization $m$ of the limiting law, also of full support by \eqref{eq:heatcolumn}.

Choose a bounded interval $J$ containing $K\cup\{0\}$ in its interior such that $m(\pa J)=0$. Then $m_j(J)\to m(J)>0$. Writing $A_j$ for the operator associated to $m_j$, we obtain from \eqref{eq:trace}, for $y\in K\cup\{0\}$,
\begin{align}
 |(\e^{-TA_j/2}u)(y)|
 &\le m_j(J)^{-1/2}\|u\|_{L^2(m_j)}
    +\sqrt{2|J|}\,\|A_j^{1/2}\e^{-TA_j/2}u\|_{L^2(m_j)}\notag\\
 &\le \left(m_j(J)^{-1/2}+\sqrt{2|J|/(\e T)}\right)\|u\|_{L^2(m_j)} .
\end{align}
This bounds the $L^2(m_j)$ norms of the rows at time $T/2$. Taking the scalar product of the rows at $0$ and $x\in K$ gives the desired upper bound for $q_{m_j}(T,0,x)$. For the lower bound, Lemma~\ref{lem:kernel} gives
\begin{equation}
 \liminf_{j\to\infty}\inf_{x\in K}q_{m_j}(T,0,x)
 \ge\lim_{j\to\infty}\inf_{x\in K}q^J_{m_j}(T,0,x)
 =\min_{x\in K}q^J_m(T,0,x)>0 .
\end{equation}
Here we used domination of the killed kernels and their uniform convergence on $K$, since the restrictions of $m_j$ to $J$ converge weakly on $\overline J$. This proves \eqref{eq:compactuniform}.

\subsection{A factorization in the time variable}\label{sec:factor}
To estimate the quotient in \eqref{eq:price-ratio}, we will multiply $q(t,x)$ by $\e^{-\lambda t}$ and normalize its integral in $t$ to one. The factorization below allows us to estimate the resulting density using sums of independent random variables.

In view of Theorem~\ref{thm:two}, we assume only that on some right half-line the speed has a density locally bounded above and away from zero. Between $0$ and this half-line we allow an arbitrary locally finite speed. For $x>0$ in the interior of the half-line, write
\begin{equation}
 G(\lambda,x)=G(\lambda,0,x)=\int_0^\infty\e^{-\lambda t}q(t,x)\dd t
\end{equation}
and use $G^0$ for the Green function with a Dirichlet condition at $0$ before interpolation, equivalently absorption at the first Brownian hit of $0$. Denote the Dirichlet eigenvalues on $(0,x)$ in increasing order by $D_j=D_j(x)$, using the energy \eqref{eq:energy} in $L^2(m)$.

We specify one convention since $0$ need not belong to the support of $m$. For $\lambda>0$ we take the Green function of $\cE+\lambda\|\cdot\|_{L^2(m)}^2$ on the completion of the compactly supported $H^1$ functions \emph{before} affine interpolation. Thus in the first variable we always have
\begin{equation}
 G''(\lambda,\cdot,y)=2\lambda G(\lambda,\cdot,y)m-2\delta_y .
\end{equation}
Indeed, on each component of the complement of the support the functions vanishing at the endpoints are orthogonal in energy to the affine functions. The $L^2(m)$ term vanishes on the former subspace. Hence this convention adds to the Laplace transform of the heat kernel just the Brownian Dirichlet Green function \eqref{eq:gdir} of such a component when both arguments belong to it. In particular the value of $G(\lambda,x)$ is unchanged since $x$ belongs to the support.

Each diagonal, with or without the additional Dirichlet condition, is of the form
\begin{equation}
 H(\lambda)=h+\int_{[0,\infty)}\frac{\rho(\dd u)}{\lambda+u},
 \qquad h\ge0,\quad \rho\ge0 .
\end{equation}
Here $h$ is the correction just described. On the space of affine interpolants, evaluation is bounded in the form norm by \eqref{eq:trace}. Thus it is represented by $v\mapsto\langle(\Id+A)^{1/2}v,w\rangle_{L^2(m)}$ for some $w\in L^2(m)$, where $A$ is the corresponding nonnegative operator. Applying the spectral theorem gives $\rho(\dd u)=(1+u)\dd\langle E_A(u)w,w\rangle$, with $E_A$ the spectral resolution of $A$.

The product over Dirichlet eigenvalues in~\eqref{eq:product} is familiar from the study of diffusion hitting times, cf.\ Kent \cite[Theorems~4.1 and~5.1]{Kent}. For generalized diffusions, Yamazato \cite[Theorem~1]{Yam} showed that the law of the hitting time, conditional on hitting, is the convolution of two laws. The first is that of a sum of independent exponentials and the second is a mixture of exponentials. See Jedidi and Simon \cite[\S2.1, (1)]{JS} for the integral equation determining the exponential rates. We need the Laplace transform of the heat kernel itself. The speed outside $(0,x)$ enters through \emph{two} diagonal resolvents.

\begin{lemma}\label{lem:factor}
We have
\begin{equation}\label{eq:product}
 G(\lambda,x)=
 \frac{G(\lambda,0,0)G^0(\lambda,x,x)}{2x}
 \prod_{j\ge1}(1+\lambda/D_j)^{-1}.
\end{equation}
In particular, the probability density $\e^{-\lambda t}q(t,x)/G(\lambda,x)$ is that of a sum of independent exponentials of rates $\lambda+D_j$ and two further independent variables, each a mixture of exponentials of rates at least $\lambda$ and possibly a mass at zero.
\end{lemma}
\begin{proof}
To separate the dependence on the speed in $(0,x)$, let $s_\lambda$ solve
\begin{equation}
 s_\lambda''=2\lambda s_\lambda m,\qquad
 s_\lambda(0)=0,\qquad s_\lambda'(0+)=1 .
\end{equation}
For $0\le y\le x$, we have
\begin{equation}
 s_\lambda(y)=y+2\lambda\int_{(0,y)}(y-z)s_\lambda(z)m(\dd z).
\end{equation}
The $n$th term obtained by iteration is bounded by $x(2|\lambda|x m((0,x)))^n/n!$, by strict ordering of the integration variables as in Lemma~\ref{lem:propagate}. This gives existence, uniqueness and termwise differentiability in $\lambda$. In particular $s_\lambda(y)\ge y$ for $\lambda\ge0$.

Consider the difference
\begin{equation}
 U(z)=G(\lambda,z,x)-\frac{G(\lambda,0,x)}{G(\lambda,0,0)}G(\lambda,z,0) .
\end{equation}
It vanishes at $0$. Tested against functions vanishing there, it satisfies precisely the resolvent equation with the additional Dirichlet condition. Thus $U=G^0(\lambda,\cdot,x)$ to the right and $U=0$ to the left, by uniqueness on each side. Taking the jump in the derivative at $0$, we obtain
\begin{align}
 U'(0+)&=U'(0+)-U'(0-)\notag\\
 &=2\lambda U(0)m\{0\}+2\frac{G(\lambda,0,x)}{G(\lambda,0,0)}
 =2\frac{G(\lambda,x)}{G(\lambda,0,0)} .
\end{align}
In particular a possible atom at $0$ makes no contribution. On $[0,x]$ we have $U(z)=U'(0+)s_\lambda(z)$. Evaluating at $x$ and solving for $G(\lambda,x)$ gives
\begin{equation}
 G(\lambda,x)=\frac{G(\lambda,0,0)G^0(\lambda,x,x)}{2s_\lambda(x)} .
\end{equation}

To compute $s_\lambda(x)$, let $v_\lambda$ solve the same homogeneous equation with $v_\lambda(x)=0$ and $v_\lambda'(x-)=-1$. Write $\dot s_\lambda=\pa_\lambda s_\lambda$. Both initial data for $\dot s_\lambda$ vanish, so integration by parts gives
\begin{align}
 \dot s_\lambda(x)
 &=\big[\dot s_\lambda'v_\lambda-\dot s_\lambda v_\lambda'\big]_{0+}^{x-}\notag\\
 &=\int_{(0,x)}\big(v_\lambda\dd\dot s_\lambda'-\dot s_\lambda\dd v_\lambda'\big)\notag\\
 &=2\int_{(0,x)}\big(v_\lambda(s_\lambda+\lambda\dot s_\lambda)
                  -\lambda\dot s_\lambda v_\lambda\big)\dd m
 =2\int_{(0,x)}s_\lambda v_\lambda\dd m .
\end{align}
The functions are continuous with first derivatives of bounded variation, so these integrations hold with measure second derivatives. The same computation without differentiation shows that $s_\lambda'v_\lambda-s_\lambda v_\lambda'$ is constant, equal to $s_\lambda(x)$ by the terminal data. Thus the Dirichlet resolvent on $(0,x)$ has kernel
\begin{equation}
 \frac{2s_\lambda(\min(y,z))v_\lambda(\max(y,z))}{s_\lambda(x)} .
\end{equation}
Indeed, the kernel vanishes at both endpoints and solves the homogeneous equation away from $z$. At $z$ the jump in its first derivative is
\begin{equation}
 \frac{2}{s_\lambda(x)}
  \big(s_\lambda(z)v_\lambda'(z+)-s_\lambda'(z-)v_\lambda(z)\big)
 =-2+2\lambda m\{z\}\frac{2s_\lambda(z)v_\lambda(z)}{s_\lambda(x)},
\end{equation}
where we used the Wronskian at $z-$ and the jump in $v_\lambda'$ at $z$.

Dividing the identity for $\dot s_\lambda(x)$ by $s_\lambda(x)$ therefore gives the integral of this diagonal against $m$. To identify the trace, equip $H^1_0((0,x))$ with the inner product of $\cE+\lambda\|\cdot\|_{L^2(m)}^2$. The diagonal is the squared norm of evaluation. By Parseval, integrating the diagonal gives the squared Hilbert--Schmidt norm of the trace map into $L^2(m)$. This is finite even at $\lambda=0$, since then the diagonal is $2z(x-z)/x$. The trace map composed with its adjoint on $L^2(m)$ is the Dirichlet resolvent. Consequently,
\begin{align}
 \pa_\lambda\log s_\lambda(x)&=\sum_{j\ge1}\frac1{\lambda+D_j},\\
 \log\frac{s_\lambda(x)}x
 &=\sum_{j\ge1}\int_0^\lambda\frac{\dd u}{u+D_j}
 =\sum_{j\ge1}\log(1+\lambda/D_j),
\end{align}
where we used $s_0(x)=x$ and monotone convergence. This proves \eqref{eq:product}.

Finally, the Laplace transform at $w\ge0$ of the density in the statement is $G(\lambda+w,x)/G(\lambda,x)$. The product contributes the factors $(\lambda+D_j)/(\lambda+D_j+w)$, and the corresponding sum of independent exponentials is finite a.s. since its expectation is the finite trace above. Each of the two diagonals contributes
\begin{equation}
 \frac{H(\lambda+w)}{H(\lambda)}
 =\frac h{H(\lambda)}
 +\int_{[0,\infty)}\frac{\lambda+u}{\lambda+u+w}
             \frac{\rho(\dd u)}{(\lambda+u)H(\lambda)} .
\end{equation}
The weights have sum one, as seen by setting $w=0$. This gives the asserted representation by uniqueness of the Laplace transform.
\end{proof}

We need the following resolvent trace version of the one-dimensional Weyl asymptotic for a measure. For the counting function asymptotic of Birman and Solomyak \cite{BS}, see also \cite[\S1]{KN}. We give a short direct argument for the trace, including the estimate uniform in the measure.

\begin{lemma}\label{lem:compacttrace}
For a fixed bounded interval $J$ of length $b$ with finite speed $\nu$ and Dirichlet eigenvalues $D_j$, put $S_\nu(\lambda)=\sum_j(\lambda+D_j)^{-1}$. Then
\begin{equation}
 k S_\nu(k^2/2)\lesssim\sqrt{b\nu(J)},\qquad
 \lim_{k\to\infty} k S_\nu(k^2/2)=\int_J\sqrt{\dint\nu_{\rm ac}/\dint x}\dd x .
\end{equation}
\end{lemma}
\begin{proof}
We first estimate the effect of varying the measure and of cutting the interval. To compare different measures in a fixed space, let $T_\nu$ represent the form $\int |u|^2\dd\nu$ on $H^1_0(J)$ with the energy inner product. By the argument for the trace map above, $T_\nu$ is trace class with positive eigenvalues $D_j^{-1}$. Thus
\begin{equation}
 S_\nu(\lambda)=\tr\big[T_\nu(\Id+\lambda T_\nu)^{-1}\big].
\end{equation}
This is increasing in $\nu$ by the identity $\lambda T(\Id+\lambda T)^{-1}=\Id-(\Id+\lambda T)^{-1}$ and inverse order. It is also subadditive. Indeed, writing $B=(\Id+\lambda T_{\nu+\eta})^{-1}$ and using $T_{\nu+\eta}=T_\nu+T_\eta$, we have
\begin{align}
 S_{\nu+\eta}(\lambda)
 &=\tr(T_\nu^{1/2}BT_\nu^{1/2})+\tr(T_\eta^{1/2}BT_\eta^{1/2})\notag\\
 &\le S_\nu(\lambda)+S_\eta(\lambda),
\end{align}
since $B\le(\Id+\lambda T_\nu)^{-1}$ in the first trace and $B\le(\Id+\lambda T_\eta)^{-1}$ in the second. In particular $|S_\nu-S_\eta|\le S_{|\nu-\eta|}$.

Impose zeros at $n-1$ interior points. The resulting subspace has codimension $n-1$ and is the direct sum of the energy spaces on the $n$ subintervals $J_i$. A mass at a cut makes no contribution on this subspace. By the min-max principle the $j$th largest eigenvalue of the compression of $T_\nu$ to this subspace lies between the $j$th and $(j+n-1)$st eigenvalues of $T_\nu$, padding by zeros if necessary. Since $t/(1+\lambda t)$ is increasing and bounded by $1/\lambda$, summation gives
\begin{equation}
 0\le S_\nu(\lambda)-\sum_{i=1}^n S_{\nu|_{J_i}}(\lambda)
 \le\frac{n-1}{\lambda}.
\end{equation}
For equal subintervals, the diagonal in \eqref{eq:gdir} is at most $b/n$ on each. Hence
\begin{align}
 k S_\nu(k^2/2)
 &\le\frac{2(n-1)}k+k\sum_{i=1}^n\int_{J_i}g_{J_i}(y,y)\nu(\dd y)\notag\\
 &\le\frac{2(n-1)}k+\frac{kb\nu(J)}n\lesssim\sqrt{b\nu(J)}
\end{align}
upon taking $n=\max(1,\lceil k\sqrt{b\nu(J)}\rceil)$.

If $\nu$ is singular, fix $\delta>0$ and cover a compact null set carrying all but at most $\delta$ of its mass by finitely many open intervals of total length at most $\delta$. Cut at the endpoints of their union. Keeping these cuts fixed as $k\to\infty$, we obtain
\begin{equation}
 \limsup_{k\to\infty}k S_\nu(k^2/2)
 \lesssim\sum_i\sqrt{|J_i|\nu(J_i)}
 \le\sqrt{\delta\nu(J)}+\sqrt{b\delta},
\end{equation}
by Cauchy--Schwarz separately inside and outside the union. Letting $\delta\downarrow0$ gives zero. By subadditivity and monotonicity we may therefore discard the singular part.

For a constant density $m>0$ on an interval of length $b'$, the Dirichlet sines have eigenvalues $\pi^2 j^2/(2m b'^2)$ by \eqref{eq:energy}. Comparing the decreasing summand with its integral, we have
\begin{align}
 0&\le \int_0^\infty\frac{\dd u}{\lambda+\pi^2u^2/(2m b'^2)}
     -\sum_{j\ge1}\frac1{\lambda+\pi^2j^2/(2m b'^2)}
 \le \frac1\lambda,\\
 \int_0^\infty\frac{\dd u}{\lambda+\pi^2u^2/(2m b'^2)}
 &=\frac{b'\sqrt m}{\sqrt{2\lambda}} .
\end{align}
With $\lambda=k^2/2$, we obtain the limit $b'\sqrt m$, also valid for $m=0$. Cutting at the breakpoints now proves the assertion for step densities. Finally, for $\nu,\eta$ of densities $u,v$, respectively,
\begin{equation}
 k|S_\nu(k^2/2)-S_\eta(k^2/2)|\lesssim\sqrt{b\|u-v\|_1},
 \qquad \int_J|\sqrt u-\sqrt v|\le\sqrt{b\|u-v\|_1}.
\end{equation}
The first bound follows by applying the uniform estimate to $|\nu-\eta|$. For the second, use $|\sqrt u-\sqrt v|^2\le |u-v|$ and Cauchy--Schwarz. Approximation in $L^1$ concludes the proof.
\end{proof}

As in the saddle point method, cf.\ Daniels \cite[\S\S2--4]{Dan}, we estimate the density after an exponential change of measure. We need uniform estimates for both the density in Lemma~\ref{lem:factor} and its derivative near the mean of the sum of the exponentials. The two additional variables have means at most $1/\lambda$ each, so we expect their contribution to be small when $1/\lambda$ is small compared with the standard deviation of this sum. We take the continuous representative of the density, extended by zero to nonpositive times.
\begin{lemma}\label{lem:tilt}
Set
\begin{equation}
 S(\lambda,x)=\sum_j(\lambda+D_j)^{-1},\quad
 s^2=\sum_j(\lambda+D_j)^{-2},\quad N=\lambda s.
\end{equation}
Let $b_\lambda$ denote the probability density in Lemma~\ref{lem:factor}. For $N$ sufficiently large, uniformly in $u\in\R$,
\begin{equation}\label{eq:local}
 s b_\lambda(S+su)=\phi(u)+O(N^{-1}),\qquad
 s^2 b_\lambda'(S+su)=\phi'(u)+O(N^{-1}).
\end{equation}
\end{lemma}
\begin{proof}
First omit the two mixtures. The remaining sum has mean $S$ and variance $s^2$. After subtracting $S$ and dividing by $s$, its characteristic function is
\begin{equation}
 \chi(v)=\prod_j\frac{\e^{-\ii v a_j}}{1-\ii v a_j},\qquad
 a_j=\frac1{s(\lambda+D_j)},\qquad \sum_j a_j^2=1,\qquad a_j\le\frac1N .
\end{equation}
To estimate the density and its derivative simultaneously, we bound the difference from the Gaussian characteristic function in $L^1$ with weight $1+|v|$. For $|v|\le N/2$, Taylor expansion of the continuous logarithm vanishing at $v=0$ gives
\begin{align}
 \log\chi(v)
 &=\sum_j\big(-\ii v a_j-\log(1-\ii v a_j)\big)\notag\\
 &=-\frac{v^2}2\sum_j a_j^2+O\Big(|v|^3\sum_j a_j^3\Big)
 =-\frac{v^2}2+O(|v|^3/N).
\end{align}
Choose $c>0$ so small that the remainder is at most $v^2/4$ in absolute value for $|v|\le cN$. Using $|\e^z-1|\le |z|\e^{|z|}$, we obtain
\begin{equation}
 |\chi(v)-\e^{-v^2/2}|\lesssim N^{-1}|v|^3\e^{-v^2/4}
 \qquad (|v|\le cN).
\end{equation}

To estimate the complement, use concavity of $z\mapsto\log(1+v^2z)$ on $[0,N^{-2}]$. Comparing with the chord between the endpoints gives
\begin{equation}
 -2\log|\chi(v)|=\sum_j\log(1+v^2a_j^2)
 \ge\sum_j N^2 a_j^2\log(1+v^2/N^2)=N^2\log(1+v^2/N^2).
\end{equation}
For $cN\ge1$ and $N^2>2$, it follows that
\begin{equation}
 \int_{cN}^\infty(1+v)|\chi(v)|\dd v
 \le 2\int_{cN}^\infty v(1+v^2/N^2)^{-N^2/2}\dd v
 =\frac{2N^2}{N^2-2}(1+c^2)^{1-N^2/2}.
\end{equation}
This and the corresponding Gaussian tail are exponentially small in $N^2$. Together the two estimates give
\begin{equation}
 \int_\R(1+|v|)|\chi(v)-\e^{-v^2/2}|\dd v\lesssim N^{-1}.
\end{equation}
By Fourier inversion the rescaled sum has a continuously differentiable density $b$. In fact, for $r=0,1$,
\begin{equation}
 b^{(r)}(u)-\phi^{(r)}(u)=\frac1{2\pi}\int_\R(-\ii v)^r\e^{-\ii vu}
      (\chi(v)-\e^{-v^2/2})\dd v=O(N^{-1})
\end{equation}
uniformly in $u$.

Let $Y$ be the sum of the two omitted variables divided by $s$. Restoring them convolves this density with the law of $Y$, preserving the uniform bounds on the errors. For $r=0,1$ the change in the Gaussian term is bounded by
\begin{equation}
 \big|\E\phi^{(r)}(u-Y)-\phi^{(r)}(u)\big|
 \le\|\phi^{(r+1)}\|_\infty\E Y
 \le\frac{2\|\phi^{(r+1)}\|_\infty}{\lambda s}.
\end{equation}
Since $\lambda s=N$ and the resulting density is $s b_\lambda(S+su)$, this proves \eqref{eq:local}.
\end{proof}

\subsection{Bounds at infinity}
We return to the proof of Theorem~\ref{thm:range}. We would like to choose $\lambda$ so that $S(\lambda,x)=T$. In this case \eqref{eq:local} estimates the density at precisely the time at which we observe the law. We do not yet know that such a choice is possible for large $x$, much less that $N$ is then large. We first obtain a one-sided estimate which will suffice to prove both facts.

\step{Choice of the parameter}
Suppose \textup{(ii)} holds and fix $d,D$. For $x\ge1$, we test on $(0,1)$, where $m$ has a uniform positive lower bound by \eqref{eq:compactuniform}. Extending the first $j$ Dirichlet sines by zero and applying the min-max principle gives $D_j(x)\le Cj^2$. Hence, for $\lambda\ge1$,
\begin{equation}
 N^2=\sum_j\left(\frac{\lambda}{\lambda+D_j(x)}\right)^2
 \ge\sum_{j\le\sqrt\lambda}\left(\frac{\lambda}{\lambda+Cj^2}\right)^2
 \ge\frac{\lfloor\sqrt\lambda\rfloor}{(1+C)^2}.
\end{equation}
Fix $\lambda_0\ge1$ so large that for all $\lambda\ge\lambda_0$ we have $N\ge1$ and the error in the first estimate of \eqref{eq:local} is less than $\phi(1)/2$. Choose
\begin{equation}
 \theta(x)=\inf\{\lambda\ge\lambda_0:S(\lambda,x)\le T\}.
\end{equation}
For each $x$, $S(\lambda,x)$ is continuous and strictly decreasing to zero in $\lambda$, by summability of the reciprocals of the eigenvalues. Thus $S(\theta(x),x)\le T$, with equality if $\theta(x)>\lambda_0$. Also $D_j(x)$ is nonincreasing in $x$ by extension of test functions, so that $\theta$ is nondecreasing.

In what follows evaluate $S,s,N$ at $\lambda=\theta(x)$ and abbreviate $\theta=\theta(x)$. We claim that
\begin{equation}\label{eq:tiltbound}
 \frac{q(T,x)}{\int_0^T q(t,x)\dd t}
 =\frac{b_\theta(T)}{\int_0^T \e^{-\theta(T-t)} b_\theta(t)\dd t}
 \le C\theta(x).
\end{equation}
The equality follows by substituting $b_\theta(t)=\e^{-\theta t}q(t,x)/G(\theta,x)$. To bound the denominator from below, observe that
\begin{equation}
 \theta S=\sum_j\frac{\theta}{\theta+D_j(x)}
 \ge\sum_j\left(\frac{\theta}{\theta+D_j(x)}\right)^2=N^2\ge1 .
\end{equation}
Thus $[S-1/\theta,S]\subset[0,T]$. On this interval $|t-S|/s\le1/N$ and $\theta(T-t)\le1+\theta(T-S)\le1+\lambda_0T$, since either $S=T$ or $\theta=\lambda_0$. By \eqref{eq:local}, $s b_\theta\le C$ everywhere and $s b_\theta\ge\phi(1)/2$ on this interval. In particular
\begin{equation}
 \int_0^T\e^{-\theta(T-t)}s b_\theta(t)\dd t
 \ge\frac{\phi(1)}{2\theta}\e^{-1-\lambda_0T},
\end{equation}
which proves \eqref{eq:tiltbound}.

When $S=T$, we have more precisely
\begin{equation}\label{eq:tiltasym}
 \frac{q(T,x)}{\int_0^T q(t,x)\dd t}
  =\theta(x)(1+O(N^{-1})).
\end{equation}
Indeed $s b_\theta(T)=\phi(0)+O(N^{-1})$. For the denominator the substitution $v=\theta(T-t)$ gives
\begin{align}
 \theta s\int_0^T\e^{-\theta(T-t)} b_\theta(t)\dd t
 &=\int_0^{\theta T}\e^{-v}\big(\phi(-v/N)+O(N^{-1})\big)\dd v\notag\\
 &=\phi(0)+O\left(\e^{-\theta T}+\frac1N\int_0^\infty(1+v)\e^{-v}\dd v\right)\notag\\
 &=\phi(0)+O(N^{-1}),
\end{align}
using that $\phi$ is Lipschitz and $\theta T\ge N^2$. On $[T-1/\theta,T]$ we also have $s b_\theta\ge\phi(1)/2$, so the rescaled denominator is bounded below by $(1-\e^{-1})\phi(1)/2$. Division proves \eqref{eq:tiltasym}.

\step{Bounds for the speed}
By \textup{(iii)}, \eqref{eq:price-ratio} and \eqref{eq:tiltbound}, we have for a.e. sufficiently large $z$,
\begin{equation}
 cz^2\le\frac{p(z)}{O(z)}\le C m(z)\theta(z).
\end{equation}
To get a lower bound for $\theta(x)$, we use this inequality on an entire interval to the left of $x$. Indeed, by monotonicity of $\theta$,
\begin{equation}
 m(z)\ge\frac{cz^2}{\theta(z)}\ge\frac{cx^2}{4\theta(x)}
 \qquad\text{for a.e. } z\in[x/2,x] .
\end{equation}
Place the first Dirichlet sine on each of $\lfloor x^2/2\rfloor$ disjoint subintervals of length $1/x$ in $[x/2,x]$ and extend by zero. The squared frequency $\pi^2x^2$ cancels the factor $x^2$ in the lower bound for the speed. More precisely, on their span,
\begin{equation}
 \frac{\int_0^x|u'|^2\dd z}{2\int_0^x m|u|^2\dd z}
 =\frac{\pi^2 x^2\int_0^x|u|^2\dd z}{2\int_0^x m|u|^2\dd z}
 \le C\theta(x)\qquad (u\ne0).
\end{equation}
Hence $D_j(x)\le C\theta(x)$ for $j\le\lfloor x^2/2\rfloor$. In particular,
\begin{equation}
 T\theta(x)\ge\theta(x) S\ge N^2
 \ge\sum_{j\le\lfloor x^2/2\rfloor}\frac1{(1+C)^2}\gtrsim x^2.
\end{equation}
Thus $\theta(x)>\lambda_0$, $S=T$ and $N\gtrsim x$ for all sufficiently large $x$. We may now apply \eqref{eq:tiltasym} to \eqref{eq:price-ratio} to get
\begin{equation}
 m(x)\asymp\frac{p(x)}{\theta(x)O(x)}
 \asymp\frac{x^2}{\theta(x)}\lesssim1.
\end{equation}
All thresholds so far depend only on $d,D,T$. By \eqref{eq:compactuniform} we therefore have $m\le L$ on the entire positive half-line with $L$ depending only on $d,D,T$. Comparing with constant speed $L$ by the min-max principle gives
\begin{equation}
 T=\sum_{j\ge1}\frac1{\theta(x)+D_j(x)}
 \le\sum_{j\ge1}\frac1{\theta(x)+\pi^2 j^2/(2Lx^2)}
 \le\frac{x\sqrt L}{\sqrt{2\theta(x)}}
\end{equation}
by integral comparison. This gives $\theta(x)\lesssim x^2$ and hence $m(x)\gtrsim1$ for large $x$. Using \eqref{eq:compactuniform} once more and reflecting, we obtain \textup{(i)} with the asserted bounds for every realization.

\step{Necessity}
Given a realization with $0<l\le m\le L$, choose $\lambda_0$ as above using the lower bound on $(0,1)$. By the min-max principle,
\begin{equation}\label{eq:eigen}
 \frac{\pi^2 j^2}{2Lx^2}\le D_j(x)\le\frac{\pi^2 j^2}{2lx^2}.
\end{equation}
The integral comparisons in the proof of Lemma~\ref{lem:compacttrace} yield
\begin{equation}
 \frac{x\sqrt l}{\sqrt{2\theta}}-\frac1\theta
 \le S(\theta,x)\le\frac{x\sqrt L}{\sqrt{2\theta}}.
\end{equation}
As $S\le T$ and $\theta\ge\lambda_0$, we have $x\sqrt l/\sqrt{2\theta}\le T+1/\lambda_0$. Thus $\theta\gtrsim x^2$, so $S=T$ for large $x$ and the upper bound gives $\theta\lesssim x^2$. By \eqref{eq:eigen}, $D_j(x)\lesssim x^2$ for $j\le x^2$, so
\begin{equation}
 x^2\lesssim\sum_{j\le x^2}\left(\frac{\theta}{\theta+D_j(x)}\right)^2
 \le N^2\le\theta T\lesssim x^2 .
\end{equation}
In particular $s=N/\theta\asymp x^{-1}$. By \eqref{eq:price-ratio} and \eqref{eq:tiltasym} we obtain $p(x)/O(x)\asymp m(x)\theta(x)\asymp x^2$. Reflection gives the estimate on the left, and $p=m q(T,\cdot)$ gives both local bounds by positivity and continuity of the kernel. This proves \textup{(iii)} and finishes the proof of Theorem~\ref{thm:range}.

\begin{corollary}\label{cor:tailrange}
For any generalized martingale diffusion with unbounded support to the right, the speed has a density bounded above and away from zero on some right half-line if and only if the law at $T$ has a density there satisfying $p(x)/O(x)\asymp x^2$ for a.e. sufficiently large $x$.
\end{corollary}
\begin{proof}
Take $a>0$ sufficiently large that $C(0+,x)=0$ for $x\ge a$ and the given tail condition holds on a neighborhood of $[a,\infty)$. By unboundedness of the support, $O(x)>0$ there. If the condition is on the law, $x^2O(x)$ is continuous and strictly positive, so $p$ and $1/p$ are locally bounded on this ray. Since $q(T,\cdot)$ is continuous and strictly positive, \eqref{eq:heatcolumn} transfers absolute continuity and the two local bounds in either direction between the law and the speed. Also $2O(x)=\int_0^T q(t,x)\dd t$ by \eqref{eq:occupation}, so \eqref{eq:price-ratio} holds there.

We may choose $\lambda_0$ by testing on $[a,a+1]$ for $x\ge a+1$. Suppose first that $p/O\asymp x^2$ on the ray. Then \eqref{eq:tiltbound} gives $m(z)\theta(z)\gtrsim z^2$ there for large $z$. The test functions on $[x/2,x]$ used above are supported in the ray as soon as $x\ge2a$. Thus $T\theta(x)\ge N^2\gtrsim x^2$, and for large $x$ we again have $S=T$ and $m(x)\asymp x^2/\theta(x)\lesssim1$.

Enlarging $a$ if necessary, suppose now that $m\le L$ on $(a,\infty)$. We cannot compare with constant speed on all of $(0,x)$, since the initial portion of the speed may even be singular. Write $S_{(a,x)}$ for the trace on $(a,x)$ with Dirichlet conditions. By interlacing at $a$ and Lemma~\ref{lem:compacttrace}, for $\lambda\ge1$,
\begin{align}
 0\le S(\lambda,x)-S_{(a,x)}(\lambda)
 &\le S_{(0,a)}(\lambda)+1/\lambda\notag\\
 &\lesssim\frac{\sqrt{a m((0,a))}}{\sqrt\lambda}+\frac1\lambda
 \le\frac{C_a}{\sqrt\lambda}.
\end{align}
Consequently, when $S=T$,
\begin{equation}
 T\le\frac{(x-a)\sqrt L}{\sqrt{2\theta(x)}}+\frac{C_a}{\sqrt{\theta(x)}}.
\end{equation}
This proves $\theta(x)\lesssim x^2$ and hence $m(x)\gtrsim1$ in the direction under consideration.

Conversely, if $l\le m\le L$ on $(a,\infty)$ with $l>0$, then
\begin{equation}
 T\ge S(\theta,x)\ge S_{(a,x)}(\theta)
 \ge\frac{(x-a)\sqrt l}{\sqrt{2\theta}}-\frac1\theta .
\end{equation}
Thus $\theta\gtrsim x^2$, so $S=T$ for large $x$ and the preceding upper bound for $\theta$ applies. Testing on $(a,x)$ gives $D_j(x)\le\pi^2j^2/(2l(x-a)^2)$, whence $N\gtrsim x$ by keeping the terms with $j\le x^2$. Equations \eqref{eq:price-ratio} and \eqref{eq:tiltasym} give $p/O\asymp x^2$.
\end{proof}

\subsection{A limit at infinity}\label{sec:limit}
For the construction of examples we will need the following refinement.
\begin{proposition}\label{prop:limit}
Under the conditions of Theorem~\ref{thm:range}, if $p(x)/(x^2 O(x))$ has essential limit $\gamma\in(0,\infty)$ at $+\infty$, then $m$ has essential limit $T\sqrt{\gamma}$ there. The same holds at $-\infty$.
\end{proposition}
\begin{proof}
We give the argument for a sequence $m_j$ with common bounds $0<l\le m_j\le L$, as we will use this form of the result in Section~\ref{sec:gauss}. Suppose
\begin{equation}
 \lim_{R\to\infty}\sup_{j\ge R}\operatorname*{ess\,sup}_{x\ge R}
 \left|\frac{p_j(x)}{x^2 O_j(x)}-\gamma\right|=0 .
\end{equation}
We show that $m_j(x)\to T\sqrt\gamma$ in the same sense. Taking a constant sequence gives the proposition.

Write $W_j(x)=T\sqrt{2\theta_j(x)}/x$. The estimates $\theta_j(x)\asymp x^2$ and $N\asymp x$ in the proof of necessity are uniform in $j$. Combining \eqref{eq:price-ratio} and \eqref{eq:tiltasym}, we find
\begin{equation}
 m_j(x)W_j(x)^2
 =\frac{2T^2m_j(x)\theta_j(x)}{x^2}
 =T^2\frac{p_j(x)}{x^2O_j(x)}(1+O(x^{-1}))\longrightarrow T^2\gamma=:c
\end{equation}
in the indicated sense. The difficulty is that both factors can vary. We first bound $W_j$ in terms of the extreme values of the speed and then show that these extremes coincide.

Let $l_R,L_R$ be the essential infimum and supremum of $m_j(x)$ over $j,x\ge R$, with counting measure in $j$ and Lebesgue measure in $x$. Write $l_*=\lim_{R\to\infty}l_R$ and $L_*=\lim_{R\to\infty}L_R$. Fix $R$ and cut at $R$ in the trace equation at $\theta=\theta_j(x)$ for $j\ge R$ and $x>R$ sufficiently large. Bounding the speed on $(R,x)$ by $l_R,L_R$, and on $(0,R)$ by $L$ from above, we obtain
\begin{equation}
 \frac{(x-R)\sqrt{l_R}}{\sqrt{2\theta}}-\frac1\theta
 \le T\le
 \frac{R\sqrt L+(x-R)\sqrt{L_R}}{\sqrt{2\theta}}+\frac1\theta .
\end{equation}
The error on the left comes from the sine sum on $(R,x)$ and the one on the right from the cut. Multiply by $\sqrt{2\theta}/x$. The initial interval contributes at most $R\sqrt L/x$ and the errors are $O(x^{-2})$. Letting $j,x\to\infty$ first and then $R\to\infty$, we get
\begin{equation}
 \sqrt{l_*}\le\liminf_{j,x\to\infty} W_j(x)
 \le\limsup_{j,x\to\infty} W_j(x)\le\sqrt{L_*}.
\end{equation}

Choose a sequence along which $j,x\to\infty$, $m_j(x)\to L_*$ and $m_j(x)W_j(x)^2\to c$. Indeed, for each integer $R$ we may take $j,x\ge R$ with $L_R-1/R<m_j(x)\le L_R$, avoiding the null set in the essential bound for the product. Then $W_j(x)^2\to c/L_*$, so $c\ge L_*l_*$. Choosing points approaching $l_*$ instead gives $c\le l_*L_*$. In particular, along the first sequence,
\begin{equation}
 c=l_*L_*,\qquad m_j(x)\to L_*,\qquad W_j(x)\to\sqrt{l_*}.
\end{equation}

Suppose $l_*<L_*$. Fix $0<\alpha<1$ so close to one that $\alpha^2L_*>l_*$. Monotonicity of $\theta_j$ allows us to pass from the near maximum at $x$ to a lower bound on a fixed fraction of $(0,x)$. Indeed, for $\alpha x\le z\le x$,
\begin{equation}
 W_j(z)\le\frac{x}{z}W_j(x)\le\frac{W_j(x)}\alpha,
 \qquad m_j(z)\ge\frac{\alpha^2(c-o(1))}{W_j(x)^2}
              =\alpha^2L_*-o(1)\quad\text{a.e.}
\end{equation}
Here the error is uniform outside a null set on the indicated interval since the product converges essentially as $j,z\to\infty$ jointly and $\alpha x\to\infty$.

Cut now at both $R$ and $\alpha x$, retaining just the two intervals to the right of $R$. For fixed $R$ and all sufficiently large indices along this sequence we get
\begin{equation}
 W_j(x)=\frac{\sqrt{2\theta}}x T
 \ge\frac{\alpha x-R}{x}\sqrt{l_R}
     +(1-\alpha)\sqrt{\alpha^2L_*-o(1)}-\frac{2\sqrt2}{x\sqrt\theta}.
\end{equation}
Taking the limit along the sequence and then letting $R\to\infty$ gives
\begin{equation}
 \sqrt{l_*}\ge\alpha\sqrt{l_*}+(1-\alpha)\alpha\sqrt{L_*}>\sqrt{l_*},
\end{equation}
a contradiction. Thus $l_*=L_*=\sqrt c=T\sqrt\gamma$. Reflection gives the assertion at $-\infty$.
\end{proof}

\section{Nonuniqueness on finite grids and on the line}\label{sec:finite}

We prove Theorem~\ref{thm:many}. We begin with the finite-dimensional question of \cite[\S8.2]{EHJT}. Take $n+2$ points $y_0<\cdots<y_{n+1}$ with $y_0<f<y_{n+1}$, two absorbing endpoints and a positive finite speed mass at each of the $n$ interior points. We call the latter the transient sites. The parameter is the vector of their masses. A realization is regular if the derivative of the map from speed masses to transient probabilities is invertible there.
\begin{theorem}\label{thm:grid}
For $n\le3$, on every such grid the map from speed masses to the law at $T$ is injective. For every $n\ge4$, there is a grid with $f=y_1$ on which a relatively open set of laws of mean $f$ has at least $3^{\lfloor n/4\rfloor}$ distinct regular realizations.
\end{theorem}
Openness is relative to the set of probability vectors on the grid with mean $f$. The restriction in the second assertion to \emph{some} grids is important. We do not characterize the grids on which injectivity fails.

We give an indication of the proof. Use logarithms of the inverse speed masses as variables and retain the terminal probabilities at the transient sites. The map has degree $(-1)^n$. In dimensions at most three we show that its Jacobian determinant has this sign everywhere. In dimension four we find a point where the opposite sign occurs. The degree then forces two additional preimages of a nearby regular value. The example involves two successive enlargements of a tridiagonal matrix. The first produces a negative minor and the second makes this minor determine the sign of the Jacobian. A separate construction multiplies the number of solutions by joining finite chains.

\subsection{The terminal probability map}\label{sec:finite-map}
Write $m_i$ for the speed mass at $y_i$, $1\le i\le n$. The law at time $T$ for the masses $m_i$ is the law at time one for the masses $m_i/T$, by \eqref{eq:clock}. We therefore take $T=1$ throughout the finite-state construction. Put
\begin{equation}
 c_i=\frac{1}{2(y_{i+1}-y_i)},\quad 0\le i\le n,\qquad
 D=\diag(d_1,\ldots,d_n),\quad d_i=m_i^{-1}.
\end{equation}
The generator applied to a function $u$ on the grid has value
\begin{equation}\label{eq:gridgen}
 d_i\big(c_i(u_{i+1}-u_i)-c_{i-1}(u_i-u_{i-1})\big)
\end{equation}
at $y_i$. Indeed, let us extend $u$ by affine interpolation and stop the Brownian motion at its first visit to either endpoint. In the change-of-variables formula the coefficient of $L^{y_i}$ is half the jump of the slope, i.e.,
\begin{equation}
 \frac12\left(\frac{u_{i+1}-u_i}{y_{i+1}-y_i}
             -\frac{u_i-u_{i-1}}{y_i-y_{i-1}}\right)
 =c_i(u_{i+1}-u_i)-c_{i-1}(u_i-u_{i-1}).
\end{equation}
Under the time change \eqref{eq:clock}, $m_i L_{A_t}^{y_i}$ is the occupation time of $y_i$ up to $t$. This gives \eqref{eq:gridgen}. In particular, taking $u_i=y_i$ gives zero drift, including at the first and last transient sites.

Let $K$ be the tridiagonal matrix with diagonal $c_{i-1}+c_i$ and off-diagonal $-c_i$ between $i$ and $i+1$. Its quadratic form is $\sum_{i=0}^n c_i(u_{i+1}-u_i)^2$, with $u_0=u_{n+1}=0$. Denote by $r$ the restriction of the initial distribution to the transient sites, using the projection of Section~\ref{sec:results} if $f$ is between two sites. We may suppose $n\ge1$, since otherwise there are no masses to determine. Then $r\ge0$ is nonzero. On functions vanishing at the endpoints the generator is $-DK$. Thus the column of transient probabilities satisfies $p'=-KD p$, and we set
\begin{equation}\label{eq:gridmap}
 p(t)=\e^{-tKD}r,\qquad
 \mathcal P(z)=p(1),\qquad z_i=\log d_i .
\end{equation}
We lose no information by retaining only the transient probabilities. Indeed, if $\pi_p$ is the law with interior probabilities $p$ and mean $f$, then
\begin{align}
 (y_{n+1}-y_0)\pi_p\{y_0\}
 &=y_{n+1}-f-\sum_{i=1}^n(y_{n+1}-y_i)p_i,\\
 (y_{n+1}-y_0)\pi_p\{y_{n+1}\}
 &=f-y_0-\sum_{i=1}^n(y_i-y_0)p_i .
\end{align}
The target $\mathcal O$ of $\mathcal P$ is the open convex set of positive vectors for which these two numbers are positive. From any transient site there is a path to each site, including either endpoint, with positive probability of following it by time one and staying at the last site up to that time. Hence $\mathcal P$ takes values in $\mathcal O$.

For two absorbing endpoints, Ekstr\"om, Hobson, Janson and Tysk \cite[Lemmas~4.2 and~4.3]{EHJT} showed that the extension of the probability map to the compactified space of masses sends boundary to boundary and has degree $\pm1$. For the extension to finitely supported initial laws, see New \cite[Theorem~4.6 and Lemma~4.11]{New}. We use a straight-line homotopy to determine the sign in the coordinates $z_i=\log d_i$. For the properties of Brouwer degree we refer to \cite[Chapter~1]{Deimling}.

For part of the argument we also use a chain with $c_0=0$ and $r=e_1$, the first coordinate vector. It has only the right absorbing endpoint. Its target $\mathcal O$ is the open simplex $p_i>0$, $\sum_i p_i<1$. We will use this auxiliary chain to construct many preimages, restoring the left absorbing endpoint before drawing any conclusion about martingales.

\begin{lemma}\label{lem:proper}
In either case, $\mathcal P:\R^n\to\mathcal O$ is proper and has degree $(-1)^n$.
\end{lemma}
\begin{proof}
We first identify a quantity which, like $p_i$, must be positive for every $p\in\mathcal O$. Integrating the forward equation, we find
\begin{equation}
 K^{-1}(r-p(t))=D\int_0^t p(s)\dd s .
\end{equation}
The $i$th component is bounded above by $t/m_i$, so it vanishes in the limit as $m_i\to\infty$. We need to rule this out for a prescribed interior target, before knowing whether the target is attained.

In the case of two absorbing endpoints we claim that for $p\in\mathcal O$,
\begin{equation}
 (K^{-1}(r-p))_i=2\bigg(\int (x-y_i)_+\,\pi_p(\dd x)-(f-y_i)_+\bigg)>0 .
\end{equation}
Indeed, the call under the projected initial distribution equals $(f-y_i)_+$, since $x\mapsto(x-y_i)_+$ is affine between consecutive sites. Extend the right-hand side by affine interpolation in the strike. It vanishes at both endpoints. Its slope jumps at $y_i$ by $2(p_i-r_i)$, so applying $K$, which takes minus half the slope jump, gives $r-p$. For $y_i\ge f$ the mass at $y_{n+1}$ gives strict positivity. For $y_i<f$ the difference of calls equals $\int(y_i-x)_+\,\pi_p(\dd x)>0$ by the mean constraint and the mass at $y_0$.

With only the right absorber, solving $Kv=e_j$ gives
\begin{equation}
 c_i(v_i-v_{i+1})=\sum_{\ell=1}^i(Kv)_\ell=\1_{\{i\ge j\}},
 \qquad (K^{-1})_{ij}=\sum_{k=\max(i,j)}^n c_k^{-1},
\end{equation}
where $v_{n+1}=0$. Since $r=e_1$, it follows that
\begin{equation}
 (K^{-1}(r-p))_i\ge (K^{-1})_{i1}\bigg(1-\sum_{j=1}^n p_j\bigg)>0 .
\end{equation}

\step{The boundary of the parameter space}
Set $x_i=m_i/(1+m_i)$, $X=\diag x$. The matrix
\begin{equation}\label{eq:cube}
 A=(\Id+KD)^{-1}=X[X+K(\Id-X)]^{-1}
\end{equation}
extends continuously to the closed cube. In fact, expanding by multilinearity in the columns gives
\begin{equation}
 \det[X+K(\Id-X)]
 =\sum_{S\subset\{1,\ldots,n\}}
   \det K_{S,S}\prod_{i\in S}(1-x_i)\prod_{i\notin S}x_i .
\end{equation}
Here $K_{S,S}$ is the principal submatrix on $S$ and the empty determinant is one. The quadratic form of $K$ is positive definite even when $c_0=0$, since $u_{n+1}=0$. Thus the determinant is a convex combination of strictly positive numbers.

In the open cube, $K^{-1/2}AK^{1/2}=(\Id+K^{1/2}DK^{1/2})^{-1}$ is symmetric with spectrum in $[0,1]$. These properties persist on the closed cube. For $t>0$ set $F_t(v)=\exp(t-t/v)$ for $v>0$ and $F_t(0)=0$. The identity $p(t)=F_t(A)r$ in the open cube gives a continuous extension of $p(t)$ to the closed cube. Indeed, for any polynomial $P$,
\begin{equation}
 \|F_t(A)-P(A)\|
 \le\|K^{1/2}\|\,\|K^{-1/2}\|\sup_{[0,1]}|F_t-P|,
\end{equation}
by the spectral theorem, and the right-hand side can be made arbitrarily small. The same argument on compact time intervals in $(0,\infty)$ gives joint continuity in $x,t$.

Write $u(t)=K^{-1}(r-p(t))$. Multiplying the integrated forward equation by $X$ gives
\begin{equation}\label{eq:gridintegral}
 x_i u_i(t)=(1-x_i)\int_0^t p_i(s)\dd s .
\end{equation}
Since $0\le p_i(s)\le1$, dominated convergence extends this equality to the closed cube. In particular $u_i(t)\ge0$ by continuity from the interior. For every $t>0$ we have
\begin{equation}
 x_i=0\ \Longrightarrow\ p_i(t)=0,\qquad
 x_i=1\ \Longrightarrow\ u_i(t)=0 .
\end{equation}
For the first implication, the integral of a nonnegative function continuous on $(0,t]$ is zero. Neither possibility occurs if $p(t)\in\mathcal O$, by the strict inequalities proved above. Consequently the inverse image at $t=1$ of a compact subset of $\mathcal O$ is closed in the closed cube and contained in its interior. This proves properness since $x_i=(1+\e^{z_i})^{-1}$.

\step{Computation of the degree}
Fix $\pi\in\mathcal O$ and set $U=K^{-1}(r-\pi)$. At $t=1$ consider the residual
\begin{align}
 E_i(x)&=(1-x_i)(\pi_i-p_i)+x_i(u_i-U_i),\\
 E(x)&=(\Id-X+XK^{-1})(\pi-p).
\end{align}
The first expression gives $E_i=\pi_i>0$ on $x_i=0$ and $E_i=-U_i<0$ on $x_i=1$. These signs hold throughout the straight-line homotopy to $\tfrac12\1-x$. In the second expression replace $X$ in the multiplying matrix by $sX$, $0\le s\le1$. Expanding in rows, now with $K^{-1}$ in place of $K$, shows that its determinant stays positive. Hence this deformation preserves the zeros. Writing $Q=(0,1)^n$, we obtain
\begin{align}
 \deg(\pi-p,Q,0)&=\deg(E,Q,0)
   =\deg(\tfrac12\1-x,Q,0)=(-1)^n,\\
 \deg(p,Q,\pi)&=(-1)^n\deg(\pi-p,Q,0)=1 .
\end{align}
Finally, each $x_i$ decreases with $z_i$, giving the factor $(-1)^n$ for $\mathcal P$.
\end{proof}

\subsection{The sign in dimensions at most three}
For a real symmetric tridiagonal $J$ with positive neighboring entries and $a\ge0$, $a\ne0$, introduce
\begin{equation}\label{eq:response}
 H_a(J)h=\left.\frac{\dint}{\dint s}\right|_{s=0}\e^{J+s\diag h}a
 =\int_0^1\e^{(1-t)J}\diag(\e^{tJ}a)h\dd t .
\end{equation}
The integral formula follows by differentiating $\e^{t(J+s\diag h)}a$ in $s$ at zero and solving the resulting inhomogeneous equation up to time one. We explain why this additive diagonal variation occurs when differentiating in the \emph{logarithms} of the inverse speed masses.

Recall that $D=\diag(\e^{z_1},\ldots,\e^{z_n})$ and $\mathcal P(z)=\e^{-KD}r$. We first differentiate in the original variables. This lets us keep $D^{1/2}$ fixed when we conjugate. Since the variation of $D$ in the direction $h$ is $D\diag h$, the variation of $p(t)$ satisfies
\begin{equation}
 \frac{\dint}{\dint t}\dint p(t)[h]=-KD\,\dint p(t)[h]-KD\diag(h)p(t),
 \qquad \dint p(0)[h]=0.
\end{equation}
Recalling that $p(t)=\e^{-tKD}r$, we obtain
\begin{align}
 \dint\mathcal P(z)[h]
 &=\int_0^1\e^{-(1-t)KD}(-KD)\diag(h)\e^{-tKD}r\dd t\notag\\
 &=-KD\int_0^1\e^{-(1-t)KD}\diag(h)\e^{-tKD}r\dd t.
\end{align}
Here $-KD$ commutes with the exponential on its left. Setting $J=-D^{1/2}KD^{1/2}$, we have $D^{1/2}\e^{-tKD}=\e^{tJ}D^{1/2}$. Since the two diagonal matrices commute, we obtain
\begin{align}
 D^{1/2}\dint\mathcal P(z)[h]
 &=J\int_0^1 \e^{(1-t)J}\diag(h)\e^{tJ}D^{1/2}r\dd t\notag\\
 &=J\int_0^1 \e^{(1-t)J}\diag(\e^{tJ}D^{1/2}r)h\dd t
 =JH_{D^{1/2}r}(J)h,\label{eq:actual}
\end{align}
where we used \eqref{eq:response} in the last equality. As $J$ is negative definite, it remains to determine the sign of the determinant of $H_{D^{1/2}r}(J)$.

The total positivity theorem of Karlin and McGregor \cite{KM59a,KM59b} concerns minors of the transition matrix at a \emph{common} time. If we use~\eqref{eq:response} to expand $\det H_a(J)$ by multilinearity, the columns of $\e^{(1-t)J}$ are evaluated at \emph{different} times. Thus total positivity does not give the sign we need.

\begin{lemma}\label{lem:three}
If $1\le n\le3$, then $\det H_a(J)>0$.
\end{lemma}
\begin{proof}
Set $L=\e^{-J}H_a(J)$, so that
\begin{equation}
 L=\int_0^1\e^{-tJ}\diag(\e^{tJ}a)\dd t,\qquad L\1=a .
\end{equation}
Here $\e^{-tJ}\diag(\e^{tJ}a)\1=a$ for each $t$. Since $\det\e^J=\e^{\tr J}>0$, it suffices to prove $\det L>0$. For $t>0$ the entries of $\e^{tJ}$ are strictly positive, by adding a scalar diagonal to make $J$ nonnegative and using the exponential series. Applying this to $-SJS$ with $S=\diag((-1)^i)$ shows that $(\e^{-tJ})_{ij}$ has sign $(-1)^{i+j}$.

In dimension one $L=a>0$. In dimensions two and three replace the second column of $L$ by the sum $a$ of all its columns. In dimension two this gives $\det L=L_{11}a_2-L_{21}a_1>0$, since $L_{11}>0$ and $L_{21}<0$. In dimension three we have
\begin{equation}
 \det L=\int_0^1\!\!\int_0^1
 (\e^{sJ}a)_1(\e^{tJ}a)_3
 \det[\e^{-sJ}e_1,\ a,\ \e^{-tJ}e_3]\dd s\dd t .
\end{equation}
For $s\ge t>0$ multiply the three columns in the integrand by $\e^{tJ}$ on the left and expand along the last column. This gives
\begin{equation}
 \e^{t\tr J}\det[\e^{-sJ}e_1,\ a,\ \e^{-tJ}e_3]
 =(\e^{-(s-t)J})_{11}(\e^{tJ}a)_2
  -(\e^{-(s-t)J})_{21}(\e^{tJ}a)_1>0,
\end{equation}
since the first factor of the second term is nonpositive. For $t\ge s>0$, multiplication by $\e^{sJ}$ and expansion along the first column give
\begin{equation}
 (\e^{sJ}a)_2(\e^{-(t-s)J})_{33}
 -(\e^{sJ}a)_3(\e^{-(t-s)J})_{23}>0 .
\end{equation}
Both weights in the integral are strictly positive in the open square, which concludes the proof.
\end{proof}

By \eqref{eq:actual} every preimage in these dimensions is regular. By properness the preimages of a given target form a compact discrete set, hence are finite in number. Each contributes $(-1)^n$ to the degree, so Lemma~\ref{lem:proper} gives exactly one. This proves the uniqueness assertion of Theorem~\ref{thm:grid}.

\subsection{A change of orientation on four sites}\label{sec:four}
For the rest of the proof of Theorem~\ref{thm:grid} the launch is at the first transient site and $H=H_{e_1}$. We will adjoin one site at a time, with a large diagonal entry and a small coupling to its neighbor. By Lemma~\ref{lem:three} the first three sites can only give a positive determinant. The point of the first enlargement is to make a \emph{minor} negative.

To see which minor to consider, let $A$ be a two by two matrix as in Lemma~\ref{lem:three}. In the limit below, adjoining a third site adds $(a,2a)$ to the second row of the leading two by two block of $H$ and leaves the first row unchanged. Thus the limiting minor is
\begin{equation}
 \begin{vmatrix}
 H(A)_{11}&H(A)_{12}\\
 H(A)_{21}+a&H(A)_{22}+2a
 \end{vmatrix}
 =\det H(A)+a\big(2H(A)_{11}-H(A)_{12}\big).
\end{equation}
We will therefore look for $A$ with $2H(A)_{11}<H(A)_{12}$. Once this is achieved, we can make the minor negative by choosing $a$ large. The second limit in the following lemma explains why this suffices. When we adjoin a fourth site, the coefficient of the new $a$ in the limit of the normalized determinant is precisely this minor.

\begin{lemma}\label{lem:append}
Let $A$ be as in Lemma~\ref{lem:three} without the dimension restriction, $B$ the product of its neighboring entries, and $e=e_n$. For $a>0$ set
\begin{equation}
 \eps=\sqrt{a/B}\,N^{(n+2)/2}\e^{-N/2},\qquad
 J_N=\begin{pmatrix}A&\eps e\\\eps e^\top&N\end{pmatrix},
 \qquad b_N=\eps \e^N B N^{-n}.
\end{equation}
Writing $H(J_N)_{[n]}$ for the leading principal submatrix of order $n$, we have
\begin{align}
 H(J_N)_{[n]}&\longrightarrow H(A)+ae(\1+e)^\top,\\
 b_N^{-1}\det H(J_N)&\longrightarrow\det(H(A)+aee^\top)
 =\det H(A)+a\det H(A)_{[n-1]} .\label{eq:blocklimits}
\end{align}
\end{lemma}
\begin{proof}
Give the two diagonal blocks increments $\diag x$ and $y$, and put
\begin{equation}
 A_x=A+\diag x,\qquad \lambda=N+y,\qquad R=(\lambda\Id-A_x)^{-1},
 \qquad b=\eps\e^\lambda R_{n1}.
\end{equation}
Expanding in the joining entry $\eps$ gives, uniformly with one derivative for $|x|,|y|\le1$,
\begin{equation}\label{eq:crossings}
 \exp\begin{pmatrix} A_x&\eps e\\\eps e^\top&\lambda\end{pmatrix}e_1
 =\binom{\e^{A_x}e_1+\eps bRe}{b}
       +O(\eps+\e^N\eps^3).
\end{equation}
To prove this, apply Duhamel's formula with the block diagonal matrix as the unperturbed matrix. Each occurrence of the off-diagonal perturbation interchanges the two blocks. The term with no crossing is $\binom{\e^{A_x}e_1}{0}$. With one crossing only the last coordinate is nonzero, while with two crossings only the first $n$ coordinates can be nonzero. The corresponding expressions are
\begin{align}
 &\eps\int_0^1 \e^{\lambda(1-s)}(\e^{sA_x})_{n1}\dd s,\\
 &\eps^2\int_{\substack{s,t\ge0\\s+t\le1}}
 \e^{\lambda(1-s-t)}\e^{tA_x}e(\e^{sA_x})_{n1}\dd s\dd t.
\end{align}
Here $s$ is the time before the first crossing and $t$ in the second integral is the time after the second crossing. Since $\lambda>\|A_x\|$ for $N$ large,
\begin{equation}
 \int_0^\infty \e^{-\lambda s}\e^{sA_x}\dd s=R .
\end{equation}
Consequently, extending $s,t$ independently to $[0,\infty)$ gives $\eps\e^\lambda R_{n1}=b$ in the first integral and $\eps^2\e^\lambda Re R_{n1}=\eps bRe$ in the second.

Let us estimate the errors made in these extensions. With $u=s$ or $s+t$, the norm of either integrand, omitting the powers of $\eps$, is at most $\e^{Cu-\lambda(u-1)}$ for $u\ge1$, where $C$ bounds $\|A_x\|$. A $y$ derivative costs a factor $u-1$. By Duhamel's formula an $x$ derivative of $\e^{sA_x}$ costs at most $s\e^{Cs}$ in norm, and likewise for $t$. As the second integral has an additional factor $u$ upon integrating first over $0\le s\le u$, the errors including one derivative are bounded by
\begin{equation}
 C(\eps+\eps^2)\int_1^\infty(1+u)^2\e^{Cu-\lambda(u-1)}\dd u
 \lesssim \eps .
\end{equation}
For $j\ge3$ crossings, the $j+1$ elapsed times sum to one. The product of the bounds for the unperturbed exponentials is therefore at most $\e^{N+1}$. If one differentiates the product, the extra factors are the individual elapsed times, whose sum is one. The time simplex has volume $1/j!$, so the remaining terms and their first derivatives are bounded by
\begin{equation}
 C\e^N\sum_{j\ge3}\frac{\eps^j}{j!}\lesssim \e^N\eps^3 .
\end{equation}
This proves \eqref{eq:crossings}, with an error tending to zero since $\e^N\eps^3=(a/B)^{3/2}N^{3(n+2)/2}\e^{-N/2}$.

\step{The two contributions to the minor}
Deleting the first row and last column of $\lambda\Id-A_x$ gives an upper triangular matrix with determinant $(-1)^{n-1}B$. Thus by the cofactor formula,
\begin{equation}
 R_{n1}=\frac{B}{\det(\lambda\Id-A_x)},\qquad
 \log b=\log(\eps B)+\lambda-\log\det(\lambda\Id-A_x).
\end{equation}
In the direction $(h,k)$ of the variables $(x,y)$ this gives
\begin{align}
 \dint b[h,k]&=b\left(\sum_{i=1}^n R_{ii}h_i+(1-\tr R)k\right),\\
 \dint R[h,k]&=R(\diag h-k\Id)R.
\end{align}
From now on we evaluate at $x=0$, $y=0$. The choice of $\eps$ gives
\begin{equation}
 NR=(\Id-A/N)^{-1}\longrightarrow\Id,\quad
 \frac b{b_N}=\frac{1}{\det(\Id-A/N)}\longrightarrow1,\quad
 \frac{\eps b}{N^2}=\frac{\eps^2\e^N B}{N^{n+2}}\frac b{b_N}
 =a\frac b{b_N}\longrightarrow a .
\end{equation}
Differentiating the first block of \eqref{eq:crossings} with $k=0$, we find, for fixed $h$,
\begin{align}
 H(J_N)_{[n]}h-H(A)h
 &=\eps\,\dint b[h,0]Re+\eps b\,\dint R[h,0]e+o(1)\notag\\
 &=\frac{\eps b}{N^2}\bigg(\sum_{i=1}^n(NR)_{ii}h_i\,(NR)e
                   +(NR)\diag(h)(NR)e\bigg)+o(1)\notag\\
 &\longrightarrow a(\1^\top h)e+a(e^\top h)e .
\end{align}
This is the first limit in \eqref{eq:blocklimits}.

\step{Cancellation in the determinant}
For $k=1$ we get a term $\eps b(1-\tr R)Re$ of order $N$. To cancel it, subtract $\eps Re$ times the last row of $H(J_N)$ from the first $n$ rows. Indeed, on a fixed vector $(h,k)$ the new top block has value
\begin{align}
 &H(A)h+\eps\,\dint b[h,k]Re+\eps b\,\dint R[h,k]e
          -\eps Re\,\dint b[h,k]+o(1)\\
 &\qquad=H(A)h+\frac{\eps b}{N^2}(NR)(\diag h-k\Id)(NR)e+o(1)\\
 &\qquad\longrightarrow (H(A)+aee^\top)h-ake .
\end{align}
Here $\eps Re\to0$ so the last-row error is still $o(1)$. Since $b_N=aN^2/\eps\to\infty$, dividing the last row by $b_N$ gives in the limit
\begin{equation}
 \lim_{N\to\infty}\frac b{b_N}
 \left(\sum_{i=1}^n R_{ii}h_i+(1-\tr R)k\right)=k .
\end{equation}
It follows that
\begin{align}
 \lim_{N\to\infty}b_N^{-1}\det H(J_N)
 &=\det\begin{pmatrix}H(A)+aee^\top&-ae\\0&1\end{pmatrix}\notag\\
 &=\det H(A)+a\det H(A)_{[n-1]},
\end{align}
by expansion in the last diagonal entry of the upper block.
\end{proof}

\step{Choice of the two-site matrix}
Take $A=\left(\begin{smallmatrix}0&1\\1&L\end{smallmatrix}\right)$, $u=\e^A e_1$ and $k(t)=(\e^{tA})_{11}$. Since $\e^{A+s\Id}e_1=\e^s u$, we have $H(A)\1=u$. Thus to obtain the desired sign it suffices to show that $H(A)_{11}/u_1\to0$ as $L\to\infty$.

The eigenvalues are $\lambda_\pm=(L\pm\sqrt{L^2+4})/2$. As $k(0)=1$ and $k'(0)=0$, we have
\begin{align}
 k(t)&=\frac{-\lambda_-}{\lambda_+-\lambda_-}\e^{t\lambda_+}
       +\frac{\lambda_+}{\lambda_+-\lambda_-}\e^{t\lambda_-},\\
 \frac{-\lambda_-}{\lambda_+-\lambda_-}
 &=\frac{2}{\sqrt{L^2+4}(\sqrt{L^2+4}+L)}\sim L^{-2}.
\end{align}
Since $\lambda_+=L+O(L^{-1})$ and $\lambda_-<0$, we get $k(t)\sim L^{-2}\e^{Lt}$ for each fixed $t>0$. It follows that $k(t)k(1-t)/k(1)\sim L^{-2}$ for $0<t<1$. Moreover, by positivity and the semigroup identity,
\begin{equation}
 0\le k(t)k(1-t)\le
 \sum_{i=1}^2(\e^{tA})_{1i}(\e^{(1-t)A})_{i1}=k(1).
\end{equation}
Hence by \eqref{eq:response} and dominated convergence,
\begin{equation}
 \frac{H(A)_{11}}{u_1}=\int_0^1\frac{k(t)k(1-t)}{k(1)}\dd t\longrightarrow0 .
\end{equation}
Fix $L$ large enough that
\begin{equation}\label{eq:badminor}
 2H(A)_{11}-H(A)_{12}=3H(A)_{11}-u_1<0 .
\end{equation}

Choose $a>\det H(A)/(H(A)_{12}-2H(A)_{11})$. Applying Lemma~\ref{lem:append} with these $A,a$, we obtain
\begin{align}
 \det H(J_N)_{[2]}&\longrightarrow
    \det H(A)+a\big(2H(A)_{11}-H(A)_{12}\big)<0,\\
 b_N^{-1}\det H(J_N)&\longrightarrow\det H(A)+aH(A)_{11}>0 .
\end{align}
Here $\det H(A)>0$ by Lemma~\ref{lem:three} and $H(A)_{11}>0$ by the integral formula. Fix $N$ large enough for both signs to hold and set $C=J_N$. Now apply Lemma~\ref{lem:append} with $C$ in place of $A$ and a new $a>\det H(C)/(-\det H(C)_{[2]})$. The normalized determinant tends to $\det H(C)+a\det H(C)_{[2]}<0$. Taking the new $N$ sufficiently large gives a four by four matrix $J$ with $\det H(J)<0$.

\step{Realization on a fixed grid}
Choose $\lambda$ so large that $M=\lambda\Id-J$ is positive definite. Its inverse is strictly positive entrywise, as follows by integrating $\e^{-tM}$ in $t$. With $b=e_4$, set
\begin{equation}
 v=M^{-1}b,\qquad K=\diag(v)M\diag(v),\qquad D_0=\diag(v_i^{-2}).
\end{equation}
The neighboring entries of $K$ are $-v_iJ_{i,i+1}v_{i+1}<0$, and $K\1=\diag(v)Mv=v_4e_4$. Hence $K$ is the matrix of a chain with $c_0=0$, $c_i=v_iJ_{i,i+1}v_{i+1}$ for $1\le i\le3$ and $c_4=v_4$. These conductances fix the distances between the sites. At $D_0$ we have
\begin{align}
 -D_0^{1/2}KD_0^{1/2}&=J-\lambda\Id,\\
 H_{D_0^{1/2}e_1}(J-\lambda\Id)&=v_1^{-1}\e^{-\lambda}H(J),
\end{align}
where the second equality follows from \eqref{eq:response}. Since $\det(J-\lambda\Id)>0$ in dimension four, \eqref{eq:actual} gives a negative Jacobian determinant at this point.

In the next subsection we will need the total transient probability to be arbitrarily small. We can arrange this when choosing $\lambda$, before fixing the grid. Indeed, at $D_0$,
\begin{align}
 \e^{-KD_0}e_1
 &=D_0^{-1/2}\e^{J-\lambda\Id}D_0^{1/2}e_1
 =\e^{-\lambda}\diag(v)\e^Je_1/v_1,\\
 v_1&=\frac{J_{12}J_{23}J_{34}}{\det(\lambda\Id-J)}.
\end{align}
The last equality is the cofactor calculation in Lemma~\ref{lem:append}. Thus $v_i/v_1$ is a polynomial in $\lambda$ of degree at most three, divided by the fixed positive product $J_{12}J_{23}J_{34}$. The sum of the entries of $\e^{-KD_0}e_1$ tends to zero.

Given $\delta>0$, fix $\lambda$ so this sum is less than $\delta$. By the inverse function theorem we can take an open neighborhood of this vector such that every target in it has total transient probability less than $\delta$ and admits a preimage of negative orientation. Choose a regular value there by Sard's theorem, which applies since the map \eqref{eq:gridmap} is analytic. By properness the numbers $N_+$ and $N_-$ of its preimages of positive and negative orientation are finite. By Lemma~\ref{lem:proper},
\begin{equation}
 N_+-N_-=1,\qquad N_-\ge1,\qquad N_++N_-\ge3 .
\end{equation}

\subsection{Arbitrarily many realizations}\label{sec:many}
We will need arbitrarily many preimages of \emph{one and the same} target at which the Jacobian is invertible. The following argument allows us to multiply their number while adding the numbers of sites.

\begin{proposition}\label{prop:many}
For every $n\ge4$ there is a grid with $n$ transient sites, two absorbing endpoints and launch at the first transient site, on which some law has at least $3^{\lfloor n/4\rfloor}$ distinct regular realizations. The time and starting point may be prescribed.
\end{proposition}

\begin{proof}
For now keep only the right absorber. We are going to adjoin the four-site chain on the left of a given chain. Even if the process never returns to the four sites after leaving them, the time left to run the second chain is random. We first bound the error due to this delay in terms of the total transient probability of the first chain.

\step{The absorption time}
Consider a chain with $n$ transient sites, started at the first site, and write $\tau$ for its absorption time. For each $i$ the first visit to $i$ precedes absorption almost surely, since the chain moves between neighbors and absorption occurs almost surely. The latter follows from positive definiteness of $D^{1/2}KD^{1/2}$ and \eqref{eq:gridmap}. By the strong Markov property the time from this visit to absorption has the law of $\tau$ under $\Prob_i$. Thus $\Prob_i(\tau>1)\le\Prob_1(\tau>1)$. If $\xi$ is the least eigenvalue of $KD$ and the total transient probability at time one is at most $\delta<1$, then
\begin{equation}
 \e^{-\xi}\le\|\e^{-KD}\|_{1\to1}
 =\max_i\1^\top\e^{-KD}e_i
 =\Prob_1(\tau>1)\le\delta .
\end{equation}
Here we have used the nonnegativity of the matrix and the bound on its spectral radius by its norm. As $(K^{-1})_{i1}=(K^{-1})_{ii}$ by Lemma~\ref{lem:proper}, we obtain
\begin{align}
 \E_1\tau
 &=\int_0^\infty\1^\top\e^{-tKD}e_1\dd t
 =\1^\top(KD)^{-1}e_1\notag\\
 &=\sum_{i=1}^n d_i^{-1}(K^{-1})_{ii}
 =\tr((KD)^{-1})\le\frac n\xi\le\frac n{\log(1/\delta)}.\label{eq:rapid}
\end{align}
In particular the bound is independent of the conductances and of the choice of preimage. Compare Karlin and McGregor \cite[p.~1131]{KM59a}, who compute the same mean first passage time by differentiating the Laplace transform at zero.

\step{Joining two chains}
Let $B$ be a chain with $\ell$ selected regular preimages of a common target $p_B^*$. Write $z_B$ for its log inverse masses and
\begin{equation}
 p_B(t;z_B)=\e^{-tK_BD_B}e_1 .
\end{equation}
Take balls with disjoint closures about the selected preimages, small enough that each closed ball contains just its center as a preimage. Write $F$ for the union of their closures, so that $\partial F$ is the union of the boundary spheres. Set
\begin{equation}
 \eta=\min_{z_B\in\partial F}\|p_B(1;z_B)-p_B^*\|_1>0,\qquad
 C=1+\max_{[0,1]\times F}\|\pa_t p_B(t;z_B)\|_1<\infty .
\end{equation}
Choose $0<\delta<1$ so that $4C/\log(1/\delta)<\eta/3$. By Section~\ref{sec:four} we may now fix a four-site chain $A$ and three regular preimages $z_A^j$, $1\le j\le3$, of a common target $p_A^*$ with $\1^\top p_A^*<\delta$.

Identify the absorber of $A$ with the first site of $B$. Multiply all distances between consecutive sites of $B$, including the distance to its absorber, by $s>0$ and its inverse masses by $s$. All products of a conductance of $B$ and an inverse mass of $B$ are unchanged. On the joining edge of conductance $c_4^A$, the rates to the right and to the left are respectively
\begin{equation}
 c_4^A d_4^A,\qquad s c_4^A d_1^B .
\end{equation}
Thus in the original variables $z_A,z_B$ the forward matrix extends smoothly through $s=0$, where the rate back into $A$ vanishes. Its exponential also depends smoothly on these variables and $s$. At $s=0$ the terminal vector from the first site of $A$ is
\begin{equation}
 \left(p_A(1;z_A),\,
 \int_{[0,1]} p_B(1-t;z_B)\,\Prob_1(\tau_A\in\dd t)\right),
\end{equation}
by conditioning on the time $\tau_A$ of absorption in the original chain $A$.

\step{A common target for the joined chain}
For $z_A=z_A^j$ denote the second component by $G_j(z_B)$ and write $\Prob^j_1,\E^j_1$ for the corresponding probability and expectation in $A$. For $z_B\in F$,
\begin{align}
 G_j(z_B)-p_B(1;z_B)
 &=\int_{[0,1]}\big(p_B(1-t;z_B)-p_B(1;z_B)\big)\,\Prob^j_1(\tau_A\in\dd t)\notag\\
 &\quad-p_B(1;z_B)\Prob^j_1(\tau_A>1).
\end{align}
The first term accounts for the time spent in $A$ and the second for the paths which have yet to enter $B$. By the definition of $C$ and \eqref{eq:rapid},
\begin{align}
 \|G_j(z_B)-p_B(1;z_B)\|_1
 &\le (C-1)\E^j_1\tau_A+\Prob^j_1(\tau_A>1)\notag\\
 &\le C\E^j_1\tau_A\le \frac{4C}{\log(1/\delta)}<\frac\eta3 .
\end{align}
Hence, whenever $\|w-p_B^*\|_1<\eta/3$, the straight-line homotopy from $p_B(1;\cdot)-p_B^*$ to $G_j-w$ stays at distance at least $\eta/3$ from zero on every boundary sphere. The degree on each ball is therefore the sign of the old Jacobian at its center, for all three $j$.

Take $w$ in this neighborhood outside the union of the three sets of critical values of the smooth maps $G_j$. This is possible by Sard's theorem. For each $j$ and each ball select one solution of $G_j(z_B)=w$ there. We have obtained $3\ell$ distinct preimages of $(p_A^*,w)$ at $s=0$. At each of them the derivative in $(z_A,z_B)$ has the form
\begin{equation}
 \begin{pmatrix}
 \dint_{z_A}p_A(1;z_A^j)&0\\
 *&\dint G_j(z_B)
 \end{pmatrix}.
\end{equation}
Both diagonal blocks are invertible. Applying the implicit function theorem in disjoint neighborhoods and taking $s>0$ smaller than all the resulting upper bounds gives $3\ell$ distinct regular preimages of the \emph{same} target for one chain. The change to the actual log inverse masses in $B$ adds $(\log s)\1$ and preserves regularity.

\step{Number of sites and restoration of the left absorber}
Write $n=4m+r$ with $0\le r\le3$. If $r>0$, start with $r$ sites and one preimage, regular by Lemma~\ref{lem:three} and \eqref{eq:actual}, and adjoin $m$ four-site chains. If $r=0$, start with four sites and three preimages and adjoin $m-1$ four-site chains. In either case we have $n$ sites and $3^m$ selected regular preimages.

Finally, adding a left edge of conductance $g>0$ replaces $K$ by $K+ge_1e_1^\top$. The terminal map is smooth through $g=0$. Another application of the implicit function theorem gives a common $g>0$ for which all selected preimages persist with the same transient probabilities. The two endpoint probabilities are positive and are determined by the mean and total mass. Translate the grid so that $y_1=f$ and multiply every speed mass by $T$ to observe at time $T$.
\end{proof}

To complete the proof of Theorem~\ref{thm:grid}, take pairwise disjoint neighborhoods of the selected regular preimages on which the terminal probability map is a diffeomorphism onto its image. The intersection of these images contains an open neighborhood of the common target. Completing the two endpoint probabilities is an affine homeomorphism onto a relative neighborhood in the set of laws with the prescribed mass and mean. This proves the claimed openness, for the stated lower bound.

\subsection{Perturbing the common law}\label{sec:lift}
The passage from a finite string to a diffusion with analytic coefficient presents a difficulty. One can approximate each string by ordinary diffusions, but there is no reason for the resulting marginal laws to coincide. We will vary the target law instead. We show that each regular preimage of a suitable finite law persists under the \emph{same} perturbation of that law. The space in which we perturb the law includes measures with arbitrary support, so that a direct application of the inverse function theorem is out of the question.

As in \cite[\S\S4--5]{EHJT}, we use degree on finite grids and then pass to the limit. Here we must show that the degree stays nonzero near \emph{each} of the selected realizations as we add sites to the grid. We return to an arbitrary observation time $T>0$.
\begin{proposition}\label{prop:lift}
Suppose $\mu_0$ has mean $f\in(a,b)$ and its support is exactly a finite grid with endpoints $a,b$. If it has $k$ distinct isolated realizations of nonzero local degree, then every probability measure $\nu$ of mean $f$ sufficiently close to $\mu_0$ in $W_1$ has at least $k$ distinct generalized martingale realizations.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:lift}]
If the grid consists only of $a,b$, the sole realization is the initial projection onto the absorbing endpoints, so the assertion follows from the existence result recalled in Section~\ref{sec:existence}. We may thus suppose the old transient sites are $y_1,\ldots,y_n$, $n\ge1$.

\step{Separating the realizations}
Choose disjoint closed balls $\overline B_h$ about the $k$ selected vectors of speed masses, contained in the positive orthant and each containing no other preimage. Write $B_h$ for their interiors and $\tfrac12 B_h$ for the concentric balls of half the radii. The difficulty is that after adding sites, even the dimension of the parameter space changes. To distinguish the realizations on every enlargement, take nonnegative continuous $\chi_i$ with disjoint compact supports in $(a,b)$ and $\chi_i(y_i)=1$, and set
\begin{equation}
 \mathcal M(m)=\left(\int\chi_i\,\dint m\right)_{i=1}^n .
\end{equation}
For a realization of $\mu_0$, this is precisely the vector of interior speed masses by \eqref{eq:heatcolumn} and positivity of the kernel.

There is $\eta_0>0$ such that for any law $\nu$ of mean $f$ with $W_1(\nu,\mu_0)<\eta_0$, the test supports lie inside the open hull of $\nu$ and every realization $m$ of $\nu$ satisfies
\begin{equation}
 \mathcal M(m)\notin\bigcup_{h=1}^k\big(\overline B_h\setminus\tfrac12 B_h\big).
\end{equation}
Indeed, on the union of the test supports $\int|z-x|\mu_0(\dd z)-|f-x|$ has a positive minimum, and replacing $\mu_0$ by $\nu$ changes it by at most $W_1(\nu,\mu_0)$. If the second assertion failed, we could take a sequence of such laws converging to $\mu_0$ with test vectors in the indicated closed set. By Lemma~\ref{lem:localize} a subsequence of the vectors would converge to that of a realization of $\mu_0$ in the same set, contrary to our choice of balls.

\step{A fixed enlargement of the grid}
Take a finite grid containing the old grid and having outer endpoints $L<a<b<R$. Use the compact coordinates \eqref{eq:cube} on this grid, with $p=p(T)$, $u=K^{-1}(r-p)$. We first describe the chain on the faces of the cube. In particular we need to recover the original chain when $a,b$ become absorbing and all sites inserted in $(a,b)$ have zero mass.

For an arbitrary source $r$ in the resolvent equation, write
\begin{equation}
 Ar=Xv,\qquad Xv+Kw=r,\qquad w=(\Id-X)v,
\end{equation}
where $A$ is given by \eqref{eq:cube}. If $x_i=0$, the $i$th output is zero. With $c,d$ the conductances immediately to the left and right, the equation there reads
\begin{equation}
 (c+d)w_i=r_i+cw_{i-1}+dw_{i+1},
\end{equation}
using zero boundary values for $w$. Substitution in the neighboring rows gives, on the left for instance,
\begin{equation}
 c(w_{i-1}-w_i)=\frac{cd}{c+d}(w_{i-1}-w_{i+1})
               -\frac{c}{c+d}r_i .
\end{equation}
Thus deleting $i$ replaces the two conductances by $cd/(c+d)$, the conductance for the sum of the two lengths. Its source is distributed to the left and right neighbors in proportions $c/(c+d),d/(c+d)$, respectively. These are the barycentric weights, so successive deletions also give the correct projection from $f$. At $x_i=1$ one has $w_i=0$ and the output is the source at $i$ plus the incoming terms $cw_{i-1}+dw_{i+1}$. This is the resolvent equation at an absorbing site.

Consequently the first application of $A$ projects onto the retained sites and applies the resolvent of the reduced chain. Further applications act only on the retained sites. The same reduction holds for $F_T(A)$ by uniform approximation of $F_T$ on $[0,1]$ by polynomials with zero constant term, obtained by subtracting the value at zero. In particular, if $a,b$ absorb and the added masses in $(a,b)$ vanish, the probabilities at the old transient sites are exactly the old probabilities, independently of all exterior coordinates.

\step{The equations on the enlarged grid}
Let $\pi$ be the vector of interior probabilities of a law of mean $f$ with positive mass at every site, and put $U=K^{-1}(r-\pi)$. To calculate the degree near the old realization we will need different equations at the sites where the limiting masses are zero and at those where they are infinite. We use
\begin{equation}
 E_i(x)=
 \begin{cases}
 \pi_i-p_i &\text{at all sites in }(a,b),\\
 u_i-U_i &\text{at }a,b,\\
 (1-x_i)(\pi_i-p_i)+x_i(u_i-U_i) &\text{at the other interior sites}.
 \end{cases}
\end{equation}
We index these rows by the enlarged grid. The vector $E$ is $(\Id-Y+YK^{-1})(\pi-p)$ where $Y$ has diagonal entries $0,1,x_i$, respectively. The determinant is positive by the principal minor argument of Lemma~\ref{lem:proper}. Thus zeros give $p=\pi$ and $u=U$, and none are on the faces of the cube by \eqref{eq:gridintegral} and strict positivity of $\pi,U$.

Fix $h$ and let $\Omega_h$ be the open subset of the open cube where $\mathcal M(m)\in B_h$, with $m_i=x_i/(1-x_i)$ at each interior site. Write $p^{\rm old}(T)$ for the old probabilities computed using only the old transient coordinates, with $a,b$ absorbing. We deform $E$ by a straight-line homotopy to a map $E^0$ whose row at an old transient site $y_i$ is $\mu_0\{y_i\}-p_i^{\rm old}(T)$. All its other rows are $\alpha_i-x_i$ with
\begin{equation}
 \alpha_i=\begin{cases}
 \delta &\text{at inserted sites in }(a,b),\\
 1-\delta &\text{at }a,b,\\
 1/2 &\text{elsewhere}.
 \end{cases}
\end{equation}
At a solution of the last equations, the added interior masses contribute $O_{\rm grid}(\delta)$ to $\mathcal M$, while the masses at and beyond $a,b$ do not contribute at all.

\step{Exclusion of boundary zeros}
We claim that on this fixed grid, for $\pi$ sufficiently close to the interior vector of $\mu_0$ and $0<\delta$ sufficiently small, the homotopy has no zero on $\partial\Omega_h$. If not, take a sequence of such boundary zeros with targets tending to $\mu_0$ and $\delta\downarrow0$. By compactness we may suppose that the points in the cube converge and the homotopy parameters converge to $s\in[0,1]$, where $s=0$ corresponds to $E$. For each $i$, $m\{y_i\}\le\int\chi_i\,\dint m$ in $\Omega_h$. Thus all old transient masses stay bounded even on $\overline\Omega_h$.

For $s>0$ the limiting equations at the added sites in $(a,b)$ and at $a,b$ are, respectively,
\begin{equation}
 -(1-s)p_i-sx_i=0,\qquad (1-s)u_i+s(1-x_i)=0 .
\end{equation}
Indeed, $\mu_0$ has no mass at the added sites, while its call minus intrinsic value vanishes at $a,b$. Nonnegativity forces $x_i=0$ at all the added sites in $(a,b)$ and $x_i=1$ at $a,b$.

If $s=0$, invertibility of the multiplying matrix gives $p=\mu_0$ on the interior of the enlarged grid. At $a,b$ we have $u_i=0$ and $p_i(T)>0$. By continuity in time the integral in \eqref{eq:gridintegral} is strictly positive, so $x_i=1$. At \emph{every} site in $(a,b)$ we have $u_i>0$ by the call formula in the proof of Lemma~\ref{lem:proper}, using the two masses of $\mu_0$ at $a,b$. Thus none can absorb. If any inserted site in $(a,b)$ had positive finite mass, after deleting the zero masses Lemma~\ref{lem:kernel} on $(a,b)$ would give strictly positive terminal probability there. This contradicts $p_i=0$.

In both cases the reduction just proved gives the old probabilities at the old transient sites. Hence the two ends of the limiting homotopy agree in those rows, and $p_i^{\rm old}(T)=\mu_0\{y_i\}>0$. Each old transient coordinate is positive by \eqref{eq:gridintegral} and less than one by the mass bound. Since the inserted interior masses tend to zero, the test vectors tend to the limiting old mass vector. This vector belongs to $\overline B_h$ and so must be its center.

This excludes a sequence on the spherical boundary $\mathcal M(m)\in\partial B_h$. A sequence on the cube boundary would, after extraction, lie in a single face. The only possible faces and the corresponding rows there \emph{before} taking the limit are
\[
 \begin{array}{c|cc}
 &E_i&E^0_i\\ \hline
 x_i=0\text{ at an inserted site in }(a,b)\text{ or outside }[a,b]
   &\pi_i&\alpha_i\\
 x_i=1\text{ at }a,b\text{ or outside }[a,b]
   &-U_i&\alpha_i-1
 \end{array}
\]
by \eqref{eq:gridintegral}. The two entries in each row have the same strict sign, a contradiction.

\step{The degree in each ball}
For sufficiently small $\delta$ the only zero of $E^0$ in $\Omega_h$ is the selected old preimage together with $x_i=\alpha_i$ in the remaining coordinates. Indeed, the old mass vector of any such zero has distance $O_{\rm grid}(\delta)$ from $\overline B_h$. The center is the only old preimage even in some neighborhood of this closed ball, by compactness and isolation, and the added contributions to its test vector tend to zero. By excision we may compute the degree on a small product neighborhood of this zero. The map from old $x_i$ to masses is orientation preserving, the old residual is target minus probabilities, and each added row has derivative $-1$ in its own coordinate. Thus if the enlarged grid has $d$ interior sites and the old local degree in mass coordinates is $D_h$, then
\begin{equation}
 \deg(E,\Omega_h,0)=\deg(E^0,\Omega_h,0)
 =(-1)^n D_h(-1)^{d-n}\ne0 .
\end{equation}

The restriction on the closeness of $\pi$ in the homotopy may depend on the enlargement. To remove this dependence, first mix $\mu_0$ with a sufficiently small amount of a strictly positive law of mean $f$ on this grid. Such a law is obtained by putting small positive probabilities at all interior sites and completing at $L,R$, since $L<f<R$. Use this mixture as the initial target in the preceding computation, choosing it within $\eta_0$ of $\mu_0$ and close enough for all $h$. Join it by a segment to any other strictly positive law on the grid with mean $f$ within $\eta_0$ of $\mu_0$. By mixing couplings, the segment stays in this $W_1$ ball. Throughout the deformation of $E$ along the segment, positivity excludes zeros on the cube boundary. The uniform exclusion of the closed annuli rules out the remaining boundary zeros. Thus every such law has a realization with $\mathcal M(m)\in\tfrac12 B_h$ for each $h$.

\step{Passage to the limit}
Take $W_1(\nu,\mu_0)<\eta_0/2$ with $\nu$ of mean $f$, and mix $\nu$ with mass $1/N$ of a fixed nondegenerate Gaussian of mean $f$. Denote the mixture by $\nu_N$. It converges to $\nu$ in $W_1$ by convexity. On $[-N,N]$ take a grid containing the old sites and $\pm N$ with mesh at most $1/N$, for $N$ large. Project each point in this interval to its neighboring grid points with barycentric weights. On each exterior half-line replace the entire tail by its conditional mean, giving the two outer endpoints. The resulting law $\pi_N$ has mean $f$ and positive mass at every site by the Gaussian component. The construction gives a coupling for which
\begin{equation}
 W_1(\pi_N,\nu_N)
 \le N^{-1}+2\int_{|x|>N}|x|\nu_N(\dd x)\longrightarrow0 ,
\end{equation}
since on each tail the absolute conditional mean is at most the conditional mean of $|x|$ and both fixed laws have finite first moment.

For large $N$ the preceding argument applies to $\pi_N$. Choose one realization in each of the $k$ half-radius balls in the test coordinates. Apply Lemma~\ref{lem:localize} successively to the $k$ sequences, passing to a common subsequence. The test supports are compactly contained in the open hull of $\nu$. Thus the limiting realizations of $\nu$ have test vectors in the disjoint closed half-radius balls and are distinct.
\end{proof}

\subsection{Real analytic volatilities with prescribed limits}\label{sec:smooth}
We are now free to choose the common law in a $W_1$-open set at fixed mean. We choose an analytic density and prescribe its two tails so that Proposition~\ref{prop:limit} gives the desired limits for all the volatilities.
\begin{proof}[Proof of Theorem~\ref{thm:many}]
Choose $n$ so that $3^{\lfloor n/4\rfloor}\ge M$. Proposition~\ref{prop:many} gives a law with at least $M$ regular realizations, each isolated and of local degree $\pm1$ by the inverse function theorem. By Proposition~\ref{prop:lift} there is a nonempty relatively $W_1$-open set of laws of mean $f$ each having at least $M$ generalized realizations.

It suffices to approximate the finite laws in this set. Indeed, replacing a random variable $Y$ of any law in the set by its conditional means on intervals of length at most $1/N$ in $[-N,N]$ and on the two tails preserves the mean. The expected absolute error is at most $N^{-1}+2\E[|Y|\1_{\{|Y|>N\}}]$, which tends to zero. By openness the approximants eventually belong to the set.

Fix such a finite law $\mu_0$, translate to $f=0$ and put $s_\pm=v_\pm\sqrt T$. We want to vary the two Gaussian decay rates independently. For this we use the probability densities
\begin{equation}
 \rho_\pm(z)=c_\pm\exp\left(-\frac{z^2}{2s_\pm^2}-\exp(\mp z)\right),
\end{equation}
where $c_\pm>0$ are the normalizing constants. The factor $\exp(-\exp(\mp z))$ tends to one at the desired end and suppresses the density at the other end. With $\phi_\eps$ the centered Gaussian density of standard deviation $\eps$, set
\begin{align}
 b_\eps&=-\eps\int_\R z\big(\rho_+(z)+\rho_-(z)\big)\dd z,\\
 p_\eps(x)&=(1-2\eps)(\mu_0*\phi_\eps)(x-b_\eps)
  +\eps\rho_+(x-b_\eps)+\eps\rho_-(x-b_\eps)
\end{align}
for $0<\eps<\min(s_+,s_-,1/2)$. The translation by $b_\eps$ restores mean zero. The density is strictly positive and real analytic. If $Y$ has law $\mu_0$ and $Z$ is an independent standard Gaussian, coupling $Y$ to $Y+\eps Z$ in the first term gives
\begin{align}
 W_1(p_\eps\dd x,\mu_0)
 &\le |b_\eps|+(1-2\eps)\eps\E|Z|
    +\eps\sum_{\pm}W_1(\rho_\pm\dd x,\mu_0)
 \longrightarrow0 .
\end{align}
Both fixed densities have finite first moment. Hence for $\eps$ sufficiently small these laws are in the open set.

\step{The limits of the speed densities}
Fix one such $\eps$ and write $z=x-b_\eps$. For each atom $y$ of $\mu_0$,
\begin{equation}
 -\frac{(z-y)^2}{2\eps^2}+\frac{z^2}{2s_+^2}
 =-\frac12(\eps^{-2}-s_+^{-2})z^2+\frac{yz}{\eps^2}-\frac{y^2}{2\eps^2}
 \longrightarrow-\infty
\end{equation}
as $z\to+\infty$. Also $-\exp(z)+z^2/(2s_+^2)\to-\infty$. Since the convolution is a finite sum and $\exp(-\exp(-z))\to1$, we conclude that
\begin{equation}
 p_\eps(x)\sim\eps c_+\exp\big(-(x-b_\eps)^2/(2s_+^2)\big)
 \qquad (x\to+\infty).
\end{equation}
Recall $O(x)$ from Theorem~\ref{thm:range} for this law. With $y=x+u/x$ we have for $x>0$,
\begin{align}
 \frac{x^2 O(x)}{p_\eps(x)}
 &=x^2\int_x^\infty(y-x)\frac{p_\eps(y)}{p_\eps(x)}\dd y
 =\int_0^\infty u\,\frac{p_\eps(x+u/x)}{p_\eps(x)}\dd u .
\end{align}
The ratio in the last integral is
\begin{equation}
 (1+o(1))\exp\left(-\frac{(1-b_\eps/x)u}{s_+^2}
                    -\frac{u^2}{2x^2s_+^2}\right)
\end{equation}
uniformly for $u\ge0$, since both arguments of the density are at least $x$. For $x$ large it is bounded by $2\e^{-u/(2s_+^2)}$. Thus dominated convergence gives
\begin{equation}
 \lim_{x\to+\infty}\frac{x^2O(x)}{p_\eps(x)}
 =\int_0^\infty u\e^{-u/s_+^2}\dd u=s_+^4 .
\end{equation}
For the reflected density $p_\eps(-x)$ the same argument applies with $s_-$ in place of $s_+$ and translation $-b_\eps$. Since $O(-x)$ for $x>0$ is the call at $x$ for the reflected law, we obtain $x^2O(-x)/p_\eps(-x)\to s_-^4$ as $x\to+\infty$.

The density and its reciprocal are locally bounded, and $p_\eps(x)/(x^2O(x))\to s_\pm^{-4}$ at the respective ends. Hence every realization has uniformly elliptic speed density by Theorem~\ref{thm:range}, with essential limits $T/s_\pm^2=v_\pm^{-2}$ by Proposition~\ref{prop:limit}. By Lemma~\ref{lem:analytic} the speed densities have real analytic representatives. For continuous functions the essential limits are ordinary limits. Taking inverse square roots and translating back to the prescribed $f$ gives at least $M$ distinct real analytic volatilities with the desired limits.
\end{proof}

\section{Uniqueness from two observations}\label{sec:two}

We turn to the proof of Theorem~\ref{thm:two}. By translation and reflection we may take $f=0$ and consider a right half-line. Write $t_1<t_2$ for the two times. By Corollary~\ref{cor:tailrange} we can take $a\ge1$ so large that on a neighborhood of $[a,\infty)$ both speeds have densities in $[l,L]$, the two laws agree at each of the two times and both initial calls vanish. At $t=t_1,t_2$, writing $\mu_{i,t}$ for the law of the $i$th diffusion, we have
\begin{align}
 C_1(t,x)-C_2(t,x)&=\int_x^\infty (z-x)(\mu_{1,t}-\mu_{2,t})(\dd z)=0,\\
 m_1(x)q_1(t,x)&=m_2(x)q_2(t,x)\quad\text{a.e.}
\end{align}
In particular, by positivity,
\begin{equation}\label{eq:contrast}
 h=\log(m_2/m_1)=\log(q_1(t,\cdot)/q_2(t,\cdot)),\qquad t=t_1,t_2 .
\end{equation}
We take the locally $C^{1,1}$ representative on the right, given by \eqref{eq:heatcolumn}.

We first prove that $h$ vanishes on some right half-line. Both the call price and its time derivative are very small far out on the ray. We know that the prices agree, and we want to prove that their time derivatives agree, even if the relative difference is itself exceedingly small.

We use Laplace inversion in time. Differentiating the price in time inserts a factor of the spectral parameter in the inversion integral. Taking a logarithmic derivative in the strike will then express $h'$ in terms of two covariances. We estimate their \emph{difference} in Section~\ref{sec:asym}. In Section~\ref{sec:tail} we compare the two times at different strikes, chosen so that the spectral parameter is the same. This will imply decay of $h$ faster than any power. Section~\ref{sec:flat} uses the inversion formula a second time to deduce equality on a half-line. We explain in Section~\ref{sec:extension} how far the equality extends.

\subsection{Comparing the call prices}\label{sec:asym}
We first work at just one of the observation times. We now apply the saddle point method to the price. For each model we invert the Laplace transform on the vertical line through the corresponding saddle point. We need to estimate the difference of the errors in the two Gaussian approximations, uniformly as the strike tends to infinity.

\subsubsection{The saddle point for the price}
For the moment we suppress the index of the diffusion. Put $\lambda=k^2/2$, initially with $k>0$. Since $C(0+,x)=0$ for $x\ge a$, by \eqref{eq:occupation} and Tonelli's theorem,
\begin{equation}
 2\int_0^\infty \e^{-\lambda t}C(t,x)\dd t
 =\int_0^\infty q(s,x)\int_s^\infty\e^{-\lambda t}\dd t\dd s
 =\frac{G(\lambda,x)}{\lambda}.
\end{equation}
Write
\begin{equation}
 F=-\log(G/\lambda),\qquad M=\pa_\lambda F,\qquad V=-\pa_\lambda M.
\end{equation}
Let $r(\lambda,z)$ be the negative logarithmic derivative of the outgoing solution of $u''=k^2mu$ on the right ray, i.e., the solution decaying at infinity. Then
\begin{equation}\label{eq:slopeF}
 F(\lambda,x)=F(\lambda,a)+\int_a^x r(\lambda,z)\dd z,\qquad
 \pa_z r=r^2-k^2m .
\end{equation}

We continue the logarithms from the positive axis. First, $A(k)=F(k^2/2,a)$ is holomorphic for $\re k>0$ by \eqref{eq:product}. As $k\to+\infty$,
\begin{equation}\label{eq:anchor}
 A(k)=O(k),\qquad k\pa_k(A(k)/k)=o(1).
\end{equation}
Indeed, \eqref{eq:product} gives
\begin{align}
 A(k)&=\log(2a\lambda)-\log G(\lambda,0,0)-\log G^0(\lambda,a,a)
       +\sum_j\log(1+\lambda/D_j(a)),\\
 \frac{\dint}{\dint k}\sum_j\log(1+\lambda/D_j(a))
 &=k\sum_j\frac1{\lambda+D_j(a)} .
\end{align}
The last expression has a limit by Lemma~\ref{lem:compacttrace}. For either diagonal $D(\lambda)$, the Stieltjes representation gives $0\le-\lambda D'(\lambda)\le D(\lambda)$. Thus each of the first three terms contributes $O(1/k)$ to $A'(k)$. By averaging, $A(k)/k$ has the same limit as $A'(k)$, proving \eqref{eq:anchor}.

For later use we give a bound in the entire right half-plane. Let $\theta=\arg k$, $|k|\ge1$. Since
\begin{equation}
 |s+k^2/2|\ge\cos\theta\,(s+|k|^2/2),\qquad s\ge0,
\end{equation}
the derivative of the sum is bounded by $C/\cos\theta$. The same inequality and projection onto the line at angle $-\theta$ give
\begin{equation}
 \cos\theta\,D(|k|^2/2)\le |D(k^2/2)|\le
 \frac{D(|k|^2/2)}{\cos\theta}.
\end{equation}
In fact the summands in the Stieltjes integral lie in the sector between $0$ and $-2\theta$, and their moduli are at least their values at $|k|^2/2$. As $c/|k|^2\le D(|k|^2/2)\le C$, the logarithms of the diagonals are $O(1+\log|k|+|\log\cos\theta|)$. Integrating the derivative of the sum along the arc from $|k|$ to $k$ therefore gives $|A(k)|\lesssim |k|/\cos\theta$.

\begin{lemma}\label{lem:slopes}
For real $k>0$, uniformly on the ray,
\begin{equation}\label{eq:rsizes}
 r\asymp k,\qquad R:=\pa_\lambda r\asymp k^{-1},\qquad
 -\pa_\lambda R\asymp k^{-3}.
\end{equation}
The slope is holomorphic in $\re k>0$. In a sector $|\arg k|\le\pi/4+\delta$ for some $\delta>0$, $\re r\gtrsim |k|$ and $|r|\lesssim |k|$. For $\re k>0$,
\begin{equation}\label{eq:slopediff}
 r_2(\lambda,z)-r_1(\lambda,z)
 =k^2\int_z^\infty (m_2-m_1)(w)
 \exp\left(-\int_z^w(r_1+r_2)(\lambda,v)\dd v\right)\dd w .
\end{equation}
\end{lemma}
\begin{proof}
Fix $z\ge a$ and normalize $u(z)=1$. For $u,v\in H^1([z,\infty))$ put
\begin{equation}
 a_k(u,v)=\int_z^\infty (u'\bar v'+k^2mu\bar v)\dd w,\qquad E(u)=a_{|k|}(u,u).
\end{equation}
Since $\re(\e^{-\ii\theta}a_k(u,u))=\cos\theta\,E(u)$, the equation $a_k(u,\varphi)=0$ for all zero-trace $\varphi$ has a unique solution with this normalization, by subtracting a fixed lift of the boundary value and using coercivity. Local inversion by a Neumann series gives holomorphic dependence on $k$. The solution cannot vanish at any $w>z$, for uniqueness on $[w,\infty)$ would then give $u(w)=u'(w)=0$. Integration by parts gives $r(\lambda,z)=-u'(z)=a_k(u,v)$ for any $v$ with $v(z)=1$. Taking $v(w)=\e^{-|k|(w-z)}$, we obtain
\begin{align}
 \cos\theta\, E(u)&\le |a_k(u,u)|=|a_k(u,v)|
       \le E(u)^{1/2}E(v)^{1/2},\\
 E(v)&\le(1+L)|k|^2\int_0^\infty\e^{-2|k|s}\dd s
       =\tfrac12(1+L)|k|.
\end{align}
Thus $E(u)\lesssim |k|/\cos^2\theta$. If $|\theta|\le\pi/4$, then
\begin{equation}
 1\le 2\|u'\|_2\|u\|_2\lesssim |k|^{-1/2}\|u'\|_2,
 \qquad \re r=\|u'\|_2^2+\re(k^2)\int_z^\infty m|u|^2\gtrsim |k|.
\end{equation}
The upper bound $|r|\le E(u)$ on $|\theta|\le\pi/3$ gives $|\pa_k r|\lesssim1$ on a slightly smaller sector by Cauchy's estimate. Integrating along a short circular arc extends the lower bound to $|\theta|\le\pi/4+\delta$.

We will need the dependence of the decay estimate on $\arg k$ as we approach the imaginary axis. Put $J=\re(-u'\bar u/k)$. At every point $w$, renormalizing the solution there, we have $J(w)=|u(w)|^2\cos\theta\, E(u/u(w))/|k|$, with energy on $[w,\infty)$. Since $E(v)\ge |k|\sqrt l\,|v(w)|^2$ by the trace inequality,
\begin{equation}
 \sqrt l\cos\theta\,|u|^2\le J\lesssim(\cos\theta)^{-2}|u|^2,\qquad
 J'=-(\re k)(|u'|^2/|k|^2+m|u|^2)\le-2\sqrt l\,(\re k)J .
\end{equation}
Thus
\begin{equation}\label{eq:positivetrace}
 |u(w)/u(z)|\lesssim(\cos\theta)^{-3/2}\e^{-\sqrt l\,(\re k)(w-z)},\qquad w\ge z .
\end{equation}
We now subtract the equations in \eqref{eq:slopeF}. Multiplying by the integrating factor gives
\begin{equation}
 \pa_w\left((r_2-r_1)(\lambda,w)\e^{-\int_z^w(r_1+r_2)}\right)
 =-k^2(m_2-m_1)(w)\e^{-\int_z^w(r_1+r_2)} .
\end{equation}
The exponential is the product of the two solution ratios in \eqref{eq:positivetrace}. The term at infinity therefore vanishes, proving \eqref{eq:slopediff}.

For real $k>0$, differentiating the Riccati equation once and twice gives
\begin{equation}
 \pa_z R-2rR=-2m,\qquad
 \pa_z(\pa_\lambda R)-2r\pa_\lambda R=2R^2 .
\end{equation}
By the upper bound on $r$ and Cauchy's estimate on a disk of radius comparable to $\lambda$, $|R|\lesssim k^{-1}$ and $|\pa_\lambda R|\lesssim k^{-3}$ uniformly on the ray. Thus we can again integrate to infinity. Using $r\asymp k$ in the first line and the resulting bounds for $R$ in the second, we find
\begin{align}
 R(\lambda,z)&=2\int_z^\infty m(w)\e^{-2\int_z^w r}\dd w\asymp k^{-1},\\
 -\pa_\lambda R(\lambda,z)&=2\int_z^\infty R(\lambda,w)^2\e^{-2\int_z^w r}\dd w
 \asymp k^{-2}\int_0^\infty\e^{-ks}\dd s=k^{-3} .
\end{align}
\end{proof}

For $t_1\le t\le t_2$ and large $x$, let $\Lambda=\Lambda(t,x)$ solve $M(\Lambda,x)=t$. Indeed $M$ is $1/\lambda$ plus the mean in Lemma~\ref{lem:factor}, and $V$ is $1/\lambda^2$ plus the corresponding variance, by logarithmic differentiation. Thus $M$ decreases strictly from infinity to zero. To see the behavior for large $\lambda$, we use \eqref{eq:slopeF} and \eqref{eq:rsizes} to write
\begin{align}
 M(\lambda,x)&=M(\lambda,a)+\int_a^x R(\lambda,z)\dd z\asymp x/k,\\
 V(\lambda,x)&=V(\lambda,a)-\int_a^x\pa_\lambda R(\lambda,z)\dd z\asymp x/k^3 .
\end{align}
Here $M(\lambda,a)=O(k^{-1})$ and $V(\lambda,a)=O(k^{-3})$ by applying Cauchy's estimate to $A$ on a disk of radius $k/2$ for $k$ large. In particular $F(\lambda,x)-t\lambda$ attains its maximum at $\Lambda$. Setting $M=t$ and differentiating this identity in $x$, we obtain
\begin{equation}\label{eq:saddles}
 \Lambda\asymp x^2,\qquad V(\lambda,x)\asymp x^{-2}\quad(\lambda\asymp x^2),
 \qquad \pa_x\Lambda=R(\Lambda,x)/V(\Lambda,x)\asymp x .
\end{equation}
For the first model write $k_t(x)=\sqrt{2\Lambda_1(t,x)}$ and denote its inverse on a far ray by $x_t(k)$. Thus $k_t'\asymp1$ and, for some $\eta>0$,
\begin{equation}\label{eq:spacing}
 (1+\eta)x_{t_1}(k)\le x_{t_2}(k)\le C x_{t_1}(k).
\end{equation}
In fact $x_{t_i}(k)\asymp k$ by \eqref{eq:saddles} and
\begin{equation}
 t_2-t_1=\int_{x_{t_1}(k)}^{x_{t_2}(k)} R_1(k^2/2,z)\dd z
 \asymp \frac{x_{t_2}(k)-x_{t_1}(k)}k .
\end{equation}
For example, for Brownian motion $G/\lambda=2\e^{-kx}/k^3$, so $M=x/k+3/k^2$ and $x_t(k)=kt-3/k$.

\subsubsection{Laplace inversion}\label{sec:invert}
Set $x=Xy$ with $X$ large and $y$ in a fixed compact subinterval of $(0,\infty)$. In the remainder of this section $\Lambda_i$ denotes $\Lambda_i(t,x)$, unless indicated otherwise. Fix either observation time $t$ and put $c_1=0$, $c_2=h(x)$. We dilate the spectral parameter in the second model so that $\e^{-c_2}m_2(w)=\e^{h(w)-h(x)}m_1(w)$ for a.e. $w\ge a$. For $i=1,2$ put
\begin{equation}
 \zeta_i(t,y)=\e^{c_i}\Lambda_i/X^2,\quad
 A_i(\xi)=X^2\e^{-2c_i}V_i(X^2\e^{-c_i}\xi,x),\quad
 b_i(\xi)=X^{-1}r_i(X^2\e^{-c_i}\xi,x).
\end{equation}
Thus the two slopes are now computed with speeds whose ratio at $x$ is one at every common Lebesgue point. This is the reason for moving the spectral parameter in just one of the integrals. The functions $A_i$ and $b_i$ are bounded and holomorphic on a fixed complex neighborhood of any compact positive interval, uniformly as $X\to\infty$, with $A_i\asymp1$ on the interval. Indeed, for $\lambda=X^2\e^{-c_i}\xi$ in this neighborhood,
\begin{equation}
 |F_i(\lambda,x)|\lesssim X+X(x-a)\lesssim X^2
\end{equation}
by \eqref{eq:slopeF} and Lemma~\ref{lem:slopes}. Two applications of Cauchy's estimate on disks of radius comparable to $X^2$ give $|V_i|\lesssim X^{-2}$. The lower bound follows from \eqref{eq:saddles}.

On the line $\lambda_i=\Lambda_i+\ii X\e^{-c_i}v$ write
\begin{equation}
 W_i(v)=\exp\big(t(\lambda_i-\Lambda_i)-F_i(\lambda_i,x)+F_i(\Lambda_i,x)\big).
\end{equation}
The diagonal factors in \eqref{eq:product} decrease in modulus relative to their values at $\Lambda_i$, as does $1/\lambda_i$. Thus for any $n\ge1$,
\begin{align}
 -\log |W_i(v)|
 &\ge \tfrac12\sum_{j=1}^n\log\left(1+
          \frac{X^2\e^{-2c_i}v^2}{(\Lambda_i+D_j)^2}\right)\notag\\
 &\ge \tfrac n2\log\left(1+\frac{cX^2v^2}{(X^2+n^2/X^2)^2}\right).
\end{align}
In the second line we used $D_j\lesssim j^2/X^2$, obtained by testing on $(a,x)$ as in \eqref{eq:eigen}. For $|v|\le X$ we take $n=\lfloor X^2\rfloor$ and the logarithm is bounded below by $cv^2/X^2$. For $|v|>X$ we take $n=\lfloor X\sqrt{X|v|}\rfloor$, so that $X^2+n^2/X^2\lesssim X|v|$ and the logarithm is bounded below by a positive constant. In either case,
\begin{equation}\label{eq:fourier}
 |W_i(v)|\le\exp\big(-c\min\{v^2,X\sqrt{X|v|}\}\big).
\end{equation}
On the other hand, for $Z=\ii v$ and $|v|\le\delta X$, with $\delta$ small, the linear term in the exponent vanishes by $\pa_\lambda F_i(\Lambda_i,x)=t$. Taylor's formula with integral remainder gives
\begin{equation}\label{eq:shape}
 W_i(v)=\exp\left(-v^2\int_0^1(1-s)A_i(\zeta_i+sZ/X)\dd s\right).
\end{equation}
Since $A_i(\zeta_i)\gtrsim1$ and $A_i'$ is uniformly bounded, on this interval the real parts of the two exponents in the following difference are at most $-cv^2$. Integrating along the segment joining them gives
\begin{align}
 |W_i(v)-\e^{-A_i(\zeta_i)v^2/2}|
 &\le v^2\e^{-cv^2}\int_0^1(1-s)
 |A_i(\zeta_i+sZ/X)-A_i(\zeta_i)|\dd s\notag\\
 &\lesssim X^{-1}|v|^3\e^{-cv^2}.
\end{align}
By \eqref{eq:fourier}, including the complement costs an exponentially small error in $L^1((1+|v|^j)\dd v)$ for every fixed $j\ge0$. Thus the error in this norm is $O_j(1/X)$.

Put $I_i=\int_\R W_i$ and denote integration against $W_i/I_i$ by brackets with subscript $i$. Thus $\operatorname{Cov}_i(f,g)=\langle fg\rangle_i-\langle f\rangle_i\langle g\rangle_i$ and $\Var_i f=\operatorname{Cov}_i(f,f)$. Write $S_i=F_i(\Lambda_i,x)-t\Lambda_i$, $L_i=\e^{c_i}\lambda_i=X^2\zeta_i+XZ$ and $r_i=r_i(\lambda_i,x)$. Inversion gives
\begin{align}
 2C_i(t,x)&=\frac{X\e^{-c_i}}{2\pi}\e^{-S_i} I_i,\qquad I_i\asymp1,\label{eq:score}\\
 \langle L_i\rangle_i&=\frac{\e^{c_i}q_i(t,x)}{2C_i(t,x)}=:J,\qquad
 \langle r_i\rangle_i=-\frac{\pa_x C_i}{C_i}.\label{eq:meanprice}
\end{align}
To justify the differentiated formulas, fix the lines of integration, including the dilations, at the chosen $t,x$. Time differentiation multiplies the integrand by $\lambda_i$, and strike differentiation multiplies it by $-r_i$, by \eqref{eq:slopeF}. The bound \eqref{eq:fourier} holds up to a constant locally in the strike on the same lines, and $|r_i|\lesssim|\lambda_i|^{1/2}$ there. Thus these differentiations are legitimate. In particular, $\pa_t(2C_i)=q_i$ yields the first mean in \eqref{eq:meanprice}. Both means agree between the two models by \eqref{eq:contrast} and equality of the prices as functions of the strike.

Put $\ell_i=\pa_t\log q_i$ and $\rho_i=-\pa_x\log q_i$. Inserting a second factor and using $L_i-\langle L_i\rangle_i=X(Z-\langle Z\rangle_i)$, we find
\begin{align}
 \e^{c_i}\ell_i&=\frac{\langle L_i^2\rangle_i}{\langle L_i\rangle_i}
 =J+\frac{\langle(L_i-J)^2\rangle_i}J,\\
 \rho_i&=\frac{\langle r_i L_i\rangle_i}{\langle L_i\rangle_i}
 =\langle r_i\rangle_i+\frac{\langle r_i(L_i-J)\rangle_i}J.
\end{align}
Consequently, with the bilinear covariance defined above,
\begin{equation}\label{eq:covprice}
 \e^{c_i}\ell_i=J+\frac{X^2}J\Var_i Z,\qquad
 \rho_i=\langle r_i\rangle_i+\frac XJ\operatorname{Cov}_i(r_i,Z).
\end{equation}
The approximating Gaussian is even. Thus $\langle Z\rangle_i=O(1/X)$ by the weighted error bound. Expanding $r_i=Xb_i(\zeta_i+Z/X)$ at $\zeta_i$ on $|v|\le\delta X$ and using \eqref{eq:fourier} outside this interval gives
\begin{align}
 \langle r_i\rangle_i
 &=Xb_i(\zeta_i)+b_i'(\zeta_i)\langle Z\rangle_i+O(X^{-1})
   =r_i(\Lambda_i,x)+O(X^{-1}),\\
 \operatorname{Cov}_i(r_i,Z)
 &= b_i'(\zeta_i)\Var_i Z+O(X^{-1})=O(1).
\end{align}
In particular $J=X^2\zeta_i+X\langle Z\rangle_i\asymp X^2$. In subtracting the two formulas for $\rho_i$, the common mean cancels. Since $h'=\rho_2-\rho_1$, we have proved
\begin{equation}\label{eq:rough}
 J=X^2\zeta_i+O(1),\qquad \rho_i=r_i(\Lambda_i,x)+O(1/X),\qquad U(y):=Xh'(Xy)=O(1).
\end{equation}

\subsubsection{A relative estimate}\label{sec:freeze}
The error in \eqref{eq:rough} can be much larger than $h$. To compare the errors themselves introduce the function
\begin{equation}\label{eq:C}
 P(\xi,y)=A_2(\xi)-A_1(\xi).
\end{equation}
For fixed $X$ it is the same function for both dates. Near the respective saddle points we can use it to estimate the difference of the Gaussian errors in the two inversions. Choose a closed rectangle $\Omega$ about the positive interval of all the $\zeta_i$ for the two times, thin enough that $P$ is holomorphic and uniformly bounded on a neighborhood of $\Omega$. Put
\begin{equation}
 \rho=X^{-1/4},\quad E_t(y)=\sup_{|\xi-\zeta_1|\le4\rho}|P(\xi,y)|,\quad
 U_*(y)=\sup_{w\ge a/X}\e^{-X|w-y|}|U(w)|.
\end{equation}
All estimates in $y$ may be used on slightly larger fixed intervals by choosing $\Omega$ accordingly. By \eqref{eq:rough} applied at scale $Xw$, $|U(w)|\lesssim 1/w$, enlarging the constant on a fixed initial segment. Thus $U_*=O(1)$ locally uniformly for $y>0$.

We first compare the slopes at the same value of $\xi$. In \eqref{eq:slopediff} we replace $m_2$ by $\e^{-h(Xy)}m_2$, which is equivalent to the dilation above. Changing the variable of integration to $Xw$ and using $|h|\lesssim1$, we get
\begin{align}
 \|b_2-b_1\|_\Omega
 &\lesssim\int_y^\infty X^2\e^{-cX^2(w-y)}
        |h(Xw)-h(Xy)|\dd w\notag\\
 &\le C U_*(y)\int_0^\infty X^2 v\e^{-(cX^2-X)v}\dd v
 \lesssim X^{-2}U_*(y).
\end{align}
In the second line we integrated $U$ over $[y,w]$ and used $|U(s)|\le\e^{X|s-y|}U_*(y)$. The constants are uniform on a slightly larger rectangle, so the bound holds also for any fixed number of spectral derivatives.

We next let the strike vary. Since $\pa_x V_i=-\pa_\lambda^2 r_i$, we have
\begin{align}
 \pa_y A_i(\xi)&=-b_i''(\xi)-c_i'(y)(2A_i(\xi)+\xi A_i'(\xi)),\\
 \pa_y P&=b_1''-b_2''-U(y)(2A_2+\xi A_2').
\end{align}
Here the primes on $A_i,b_i$ refer to $\xi$, and the term involving $c_2'(y)=U(y)$ is due to the moving dilation. We have shown that
\begin{equation}\label{eq:movingP}
 \|\pa_y P(\cdot,y)\|_\Omega\lesssim |U(y)|+X^{-2}U_*(y).
\end{equation}

\begin{lemma}\label{lem:relative}
Let $\mathcal R$ denote an error bounded by $C\exp(-X^{1/10})$. For each of the two observation times set
\begin{equation}
 \gamma_t=\frac{P(\zeta_1,y)}{\zeta_1 A_1(\zeta_1)A_2(\zeta_1)}
 =\frac1{\zeta_1}\left(\frac1{A_1(\zeta_1)}-\frac1{A_2(\zeta_1)}\right).
\end{equation}
Then
\begin{align}
 X^2|\zeta_1-\zeta_2|+|S_2-S_1+h(x)|&\lesssim X^{1/4} E_t+\mathcal R,\label{eq:Dsmall}\\
 |U-XR_1(\Lambda_1,x)\gamma_t|+
 |\ell_1-\e^{h(x)}\ell_2+\gamma_t|
 &\lesssim X^{-1/2}(E_t+U_*)+\mathcal R .\label{eq:rel}
\end{align}
\end{lemma}
\begin{proof}
The separate Gaussian errors in \eqref{eq:rough} would give no information if $h$ were much smaller than $X^{-1}$. We show that these errors vary by a small multiple of the variation of the data in \eqref{eq:shape}.

\step{Variation of the Gaussian errors}
By \eqref{eq:fourier} we can restrict to $|v|\le X^{1/8}$ at cost $O(\exp(-cX^{1/4}))$, even after fixed polynomial losses. Regard the truncated integrals as functions of $A(w)=A_i(\zeta_i+w)$ on $|w|\le\rho$ and $b(w)=b_i(\zeta_i+w)$ on a fixed small disk, with the respective supremum norms. We claim that, writing $a_0=A(0)$, the quantities
\begin{equation}\label{eq:threeerrors}
 \langle Z\rangle,\qquad \Var Z+1/a_0,\qquad
 X\operatorname{Cov}(b(Z/X),Z)+b'(0)/a_0
\end{equation}
are $O(1/(X\rho))$ on a fixed small complex neighborhood of the segment joining the two pairs of data. Indeed $\re a_0$ is bounded below there, and $|Z|/X\le X^{-7/8}\ll\rho$. By Cauchy's estimate, $|A(sZ/X)-a_0|\lesssim |v|/(X\rho)$. The argument following \eqref{eq:shape} now gives
\begin{equation}
 |W(v)-\e^{-a_0 v^2/2}|\lesssim\frac{|v|^3}{X\rho}\e^{-cv^2}.
\end{equation}
Thus the normalizing integral is $(2\pi/a_0)^{1/2}+O(1/(X\rho))$, bounded away from zero, and the first two moments of $Z$ are $O(1/(X\rho))$ and $-1/a_0+O(1/(X\rho))$, respectively. Finally,
\begin{align}
 X\operatorname{Cov}(b(Z/X),Z)
 &=\operatorname{Cov}\big(b'(0)Z+O(|Z|^2/X),Z\big)\notag\\
 &=b'(0)\Var Z+O(1/X)=-b'(0)/a_0+O(1/(X\rho)).
\end{align}
The first line uses the fixed radius for $b$. Each error in \eqref{eq:threeerrors} is holomorphic along complex lines, since the integrations are over a finite interval and the denominators stay away from zero. Applying Cauchy's estimate on a fixed disk in each unit direction shows that the first variations satisfy the same bounds. The first variation of the normalizing integral is $O(1)$.

\step{Displacement of the two centers}
Put $d=|\zeta_1-\zeta_2|$. Since $J$ is common to the two models, \eqref{eq:rough} gives $d=O(X^{-2})$. Translating first to the same center and then comparing at that center gives
\begin{align}
 \sup_{|w|\le\rho}|A_2(\zeta_2+w)-A_1(\zeta_1+w)|&\le Cd+E_t,\\
 \sup_{|w|\le c}|b_2(\zeta_2+w)-b_1(\zeta_1+w)|&\lesssim d+X^{-2}U_* .
\end{align}
In the first moment and the normalizing integral only $A$ occurs. Integrating their first variations along the segment, we obtain
\begin{align}
 X^2d&=X|\langle Z\rangle_1-\langle Z\rangle_2|
       \lesssim \rho^{-1}(E_t+d)+\mathcal R,\\
 |S_2-S_1+h|&=|\log(I_2/I_1)|\lesssim E_t+d+\mathcal R ,
\end{align}
where the second equality follows from \eqref{eq:score}. As $\rho^{-1}=X^{1/4}$, the first line gives $d\lesssim X^{-7/4}E_t+\mathcal R$, proving \eqref{eq:Dsmall}.

\step{Subtraction of the leading terms}
For the remaining two errors in \eqref{eq:threeerrors}, the differences are bounded by
\begin{equation}
 C(X\rho)^{-1}(E_t+d+X^{-2}U_*)+\mathcal R.
\end{equation}
In the leading terms we can replace $\zeta_2$ by $\zeta_1$ at a cost $O(d)$ and $b_2'$ by $b_1'$ at a cost $O(X^{-2}U_*)$. We therefore have
\begin{align}
 \Var_1 Z-\Var_2 Z
 &=-\frac1{A_1(\zeta_1)}+\frac1{A_2(\zeta_1)}
    +O(X^{-3/4}E_t+d)+\mathcal R\notag\\
 &=-\zeta_1\gamma_t+O(X^{-3/4}E_t+d)+\mathcal R,\\
 \operatorname{Cov}_2(r_2,Z)-\operatorname{Cov}_1(r_1,Z)
 &=b_1'(\zeta_1)\zeta_1\gamma_t+
 O(X^{-3/4}E_t+d+X^{-2}U_*)+\mathcal R .
\end{align}
On the other hand, by \eqref{eq:covprice},
\begin{equation}
 U=\frac{X^2}J\big(\operatorname{Cov}_2(r_2,Z)-\operatorname{Cov}_1(r_1,Z)\big),
 \qquad \ell_1-\e^h\ell_2=\frac{X^2}J(\Var_1 Z-\Var_2 Z).
\end{equation}
Since $X^2\zeta_1/J=1+O(X^{-2})$, $|\gamma_t|\lesssim E_t$ and $b_1'(\zeta_1)=XR_1(\Lambda_1,x)$, the left-hand side of \eqref{eq:rel} is at most
\begin{equation}
 C(X^{-3/4}E_t+X^{-2}U_*+d)+\mathcal R
 \lesssim X^{-1/2}(E_t+U_*)+\mathcal R ,
\end{equation}
as desired.
\end{proof}

\subsection{Decay faster than any power}\label{sec:tail}
\begin{proposition}\label{prop:allpowers}
For every $p>0$, $h(x)=O_p(x^{-p})$ as $x\to+\infty$.
\end{proposition}

Neither speed need have any modulus of continuity. We will show that on a scale where $h$ is at least as large as some inverse power, the identities in \eqref{eq:rel} force $m_1$ to be nearly constant on most intervals of length $1/X$. The constant may vary from interval to interval. This will suffice to compare the two dates at a common spectral parameter.

\subsubsection{A polynomial approximation}
Work on a fixed compact interval $J\subset(0,\infty)$ of positive length in $y=x/X$. All constants may depend on $J$. Put $N(y)=\|P(\cdot,y)\|_\Omega$. At either date,
\begin{equation}\label{eq:localP}
 U_*(y)+\|\pa_yP(\cdot,y)\|_\Omega\lesssim E_t(y)+\mathcal R .
\end{equation}
We give the details because of the different neighborhoods entering $E_t$ and $U_*$. In the supremum defining $U_*$ we may discard $|w-y|>\rho^2$ with error $O(X\e^{-X\rho^2})$, by $|U(w)|\lesssim1/w$. For $|w-y|\le\rho^2$, \eqref{eq:saddles} gives
$|\zeta_1(t,w)-\zeta_1(t,y)|\lesssim\rho^2\le\rho$.
In applying \eqref{eq:rel} at $w$, we can use a disk of radius $2\rho$ in the definition of $E_t$, since the displaced disk of radius $\rho$ still lies inside it. For $\xi$ in that disk, using \eqref{eq:movingP}, we obtain
\begin{align}
 |P(\xi,w)|
 &\le E_t(y)+C\left|\int_y^w U_*(s)\dd s\right|\notag\\
 &\le E_t(y)+C|w-y|\e^{X|w-y|}U_*(y).
\end{align}
Here we used $U_*(s)\le\e^{X|s-y|}U_*(y)$, by the triangle inequality. Multiplying \eqref{eq:rel} at $w$ by $\e^{-X|w-y|}$ and taking the supremum, we obtain
\begin{equation}
 U_*(y)\le CE_t(y)+C(\rho^2+X^{-1/2})U_*(y)+\mathcal R .
\end{equation}
Absorbing the second term on the right and returning to \eqref{eq:movingP} proves \eqref{eq:localP}.

Consequently $\sup_J N\lesssim\inf_J N+\mathcal R$ by Gronwall's inequality. Also
\begin{equation}\label{eq:detect}
 \sup_J|h(X\cdot)|\lesssim\inf_J N+\mathcal R .
\end{equation}
This is our first use of the two different times. At fixed $y$ put
\begin{equation}
 D(\xi)=M_1(X^2\xi,x)-\e^{-h(x)}M_2(X^2\e^{-h(x)}\xi,x).
\end{equation}
By definition $D'=P(\cdot,y)$. At either time, the second $M$ equals $t$ when evaluated at the second center. Moving to the first center costs $O(|\zeta_1-\zeta_2|)$ since the rescaled derivative is bounded. Hence
\begin{align}
 D(\zeta_1(t,y))&=(1-\e^{-h(x)})t+O(X^{-7/4}N(y))+\mathcal R,\\
 (t_2-t_1)|1-\e^{-h(x)}|
 &\le\left|\int_{\zeta_1(t_1,y)}^{\zeta_1(t_2,y)}P(\xi,y)\dd\xi\right|
       +O(X^{-7/4}N(y))+\mathcal R
 \lesssim N(y)+\mathcal R ,
\end{align}
where we used \eqref{eq:Dsmall}. Since $h$ is bounded, taking the supremum and using the comparison of the extrema of $N$ proves \eqref{eq:detect}.

We next need a converse estimate. We know from \eqref{eq:rel} how to estimate $U$ if $P$ is small near the saddle. If $P$ is large somewhere in $\Omega$, it could still vanish at the saddle. We therefore vary $y$ over a short interval, keeping track of how much the function $P(\cdot,y)$ itself changes as the saddle moves.

\begin{lemma}\label{lem:poly}
Suppose $\sup_J N\ge X^{-p}$ for some fixed $p>0$. Let $I\subset J$ be an interval of length $X^{-1/8}\le d\le d_0$ for a sufficiently small fixed $d_0>0$ and set $S=\sup_I|U|$. For either time $t$ put $I_t=\zeta_1(t,I)$. Then
\begin{align}
 \sup_I(E_t+U_*)&\lesssim S\lesssim_p d^{-1}(\log X)^2\sup_I|h(X\cdot)|,\label{eq:polyvar}\\
 P(\zeta_1(t,y),y)&=\Pi_t(\zeta_1(t,y))+O(dS),\qquad y\in I,\label{eq:polycontrol}
\end{align}
where $\Pi_t$ is a real polynomial of degree at most $C_p\log X$ with $\|\Pi_t\|_{I_t}\asymp S$ and $S\ge d^{C_p\log X}$. The bound $E_t+U_*\lesssim S$ holds also within distance $X^{-1}$ of $I$.
\end{lemma}
\begin{proof}
Fix $y_0\in I$ mapping to the midpoint of $I_t$ and put $f=P(\cdot,y_0)$. We have $|I_t|\asymp d$. On the disk of radius $d$ about this midpoint,
\begin{equation}
 \sup|f|\ge d^{C_p\log X}.
\end{equation}
To see this, let $M(r)$ denote the supremum on the concentric disk of radius $r$. We have $\|f\|_\Omega\gtrsim X^{-p}$ by \eqref{eq:localP} and Gronwall's inequality. Join the midpoint to a point attaining this supremum by a bounded chain of disks of fixed radius $r$, so that successive centers have distance at most $r$ and the disks of radius $4r$ lie in the larger neighborhood of holomorphy. By Hadamard's three-circles inequality each supremum is at most a constant times the square root of the preceding one, using radii $r,2r,4r$. Hence $M(r)\ge X^{-C_p}$. For $d<r$ the same inequality gives
\begin{equation}
 -C_p\log X\le\log M(r)
 \le\frac{\log2}{\log(2r/d)}\log M(d)+O(1).
\end{equation}
This proves the lower bound, after enlarging $C_p$.

Let $\Pi_t$ be the Taylor polynomial of $f$ of degree $n=\lceil C_p'\log X\rceil$ at this midpoint. On a disk of radius $C d$ containing also the $8\rho$-neighborhood of $I_t$ the error is at most $(C'd)^{n+1}$. Recall that for any polynomial $Q$ of degree $n$,
\begin{equation}
 |Q((w+w^{-1})/2)|\le |w|^n\|Q\|_{[-1,1]},\qquad |w|\ge1,
\end{equation}
by the maximum principle after division by $w^n$. Applying this after an affine change of variable from $I_t$ to $[-1,1]$ gives $\sup|\Pi_t|\le C_0^n\|\Pi_t\|_{I_t}$ on the disk of radius $Cd$. Choose $d_0$ small enough that $C_0 C'd\le\sqrt d$. Then for $C_p'$ sufficiently large,
\begin{equation}
 C_0^n(C'd)^{n+1}\le d^{n/2}\le \tfrac12 X^{-4}d^{C_p\log X}.
\end{equation}
In particular, $d^{C_p\log X}\le C_0^n\|\Pi_t\|_{I_t}+(C'd)^{n+1}$ implies
\begin{equation}
 T:=\|\Pi_t\|_{I_t}\ge \tfrac12 C_0^{-n}d^{C_p\log X},\qquad
 \sup|f-\Pi_t|\le X^{-4}T .
\end{equation}
At distance $\eta\le1$ from $[-1,1]$ the quadratic formula gives $|w|\le1+C\sqrt\eta$. Since $n^2\rho/d=o(1)$, $|f|\lesssim T$ within $8\rho$ of $I_t$. Taking disks of radius $d/n^2$ gives $\|\Pi_t'\|_{I_t}\lesssim n^2 T/d$ by Cauchy's estimate.

It remains to compare $T$ with $S$. Let $E$ be the supremum of $E_t$ on the enlargement of $I$ by $X^{-1}$. As the centers move by $O(X^{-1})$ over the added intervals, the disks of radius $4\rho$ remain in the $8\rho$-neighborhood of $I_t$. By \eqref{eq:localP},
\begin{align}
 E&\le CT+\sup_{y}\|P(\cdot,y)-P(\cdot,y_0)\|_\Omega\notag\\
 &\le CT+Cd(E+\mathcal R),
\end{align}
where $y$ ranges over the enlargement. Since $d\ge X^{-1/8}$, the lower bound for $T$ implies $\mathcal R=o(T)$. Decreasing $d_0$, we obtain $E\lesssim T$, and hence $S\lesssim T$ and
\begin{equation}
 |P(\zeta_1(t,y),y)-\Pi_t(\zeta_1(t,y))|
 \lesssim dT+X^{-4}T\lesssim dT,\qquad y\in I.
\end{equation}
On a subinterval of $I_t$ of length at least $cd/n^2$ adjoining a maximum of $|\Pi_t|$, the derivative bound gives $|\Pi_t|\ge T/2$. Take $d_0$ so small that the error just estimated is at most $T/4$. By \eqref{eq:rel} and $XR_1\asymp1$, $U$ has the sign of $\Pi_t$ and $|U|\gtrsim T$ throughout the inverse image $[y_1,y_2]$ of this subinterval. Thus $S\asymp T$, and
\begin{equation}
 \frac d{n^2}S\lesssim\int_{y_1}^{y_2}|U(y)|\dd y
 =|h(Xy_2)-h(Xy_1)|\le 2\sup_I|h(X\cdot)|.
\end{equation}
This gives both estimates. The lower bound on $S$ follows from the one on $T$ after increasing $C_p$.
\end{proof}

\subsubsection{What the two dates imply about the speed}
For constant speed $m$, the outgoing solution is proportional to $\e^{-k\sqrt m\,x}$, so $r=k\sqrt m$. The following estimate permits us to use this formula with the speed frozen at a point.
\begin{lemma}\label{lem:good}
Under the hypothesis $\sup_J N\ge X^{-p}$, except on a set in $J$ of measure $O_p((\log X)^{-4})$, we have for $x=Xy$,
\begin{equation}\label{eq:diaggood}
 \left|(k\pa_k)^j\left(\frac{r_1(k^2/2,x)}k-\sqrt{m_1(x)}\right)\right|
 \lesssim X^{-\epsilon},\qquad j=0,1,2,\quad k\ge \kappa X ,
\end{equation}
for some $\epsilon>0$ and any fixed $\kappa>0$, with constants allowed to depend on $\kappa$.
\end{lemma}
\begin{proof}
\step{A lower bound on the leading term}
On each $I$ of Lemma~\ref{lem:poly} with $d\le X^{-1/16}$ a fraction at least $\eta_p>0$ satisfies
\begin{equation}\label{eq:good}
 |\Pi_{t_1}(\zeta_1(t_1,y))|\ge X^{-1/32} S .
\end{equation}
Let $\delta$ be the fraction of $I_{t_1}$ where $|\Pi_{t_1}|\ge X^{-1/32}S$. We may assume $\delta\le1/2$, since otherwise the desired lower bound in this variable already holds. Rescaling $I_{t_1}$ to $[-1,1]$, the complementary set has length $2(1-\delta)$. Remez's inequality \cite[Theorem~1.1]{BY} therefore gives, with $T_n$ the Chebyshev polynomial of degree $n=\deg\Pi_{t_1}$,
\begin{equation}
 S\lesssim\|\Pi_{t_1}\|_{I_{t_1}}
 \le X^{-1/32}S\, T_n((1+\delta)/(1-\delta)).
\end{equation}
Since $\delta\le1/2$,
\begin{equation}
 T_n\left(\frac{1+\delta}{1-\delta}\right)
 =\cosh\left(n\log\frac{1+\sqrt\delta}{1-\sqrt\delta}\right)
 \le\exp(Cn\sqrt\delta).
\end{equation}
Consequently $(\log X)/32\le C+C_p\sqrt\delta\log X$, so $\delta$ is bounded below. The same is true in the $y$ variable, since $\pa_y\zeta_1\asymp1$ by \eqref{eq:saddles}.

A fixed positive fraction is insufficient for \eqref{eq:diaggood}. We improve the fraction by repeating the estimate on the part left over, using a new polynomial on each interval. Partition $J$ into equal intervals of length between $X^{-1/16}/2$ and $X^{-1/16}$. Divide each into $b=\lceil(\log X)^3\rceil$ equal parts and retain those contained in \eqref{eq:good}. The boundary of the good set in each parent has $O_p(\log X)$ points, by the degree bound and strict monotonicity of $\zeta_1$. Thus the fraction retained is at least $\eta_p-O_p((\log X)/b)\ge\eta_p/2$. Subdivide the remaining parts and continue as long as the parent length is at least $X^{-1/8}$. The number $N$ of rounds satisfies
\begin{equation}
 N\ge\frac{\log(X^{1/16}/2)}{\log b},\qquad
 (1-\eta_p/2)^N\le\exp(-c_p\log X/\log\log X)
 \lesssim_p(\log X)^{-4}.
\end{equation}
The second quantity bounds the proportion omitted.

\step{Comparison on the scale $1/X$}
Fix a retained $y$ and its parent $I$. Put $\alpha=\zeta_1(t_2,y)$ and $\beta=\zeta_1(t_1,y)$. Since $\pa_t\Lambda_1=-1/V_1$, \eqref{eq:saddles} gives
\begin{equation}
 \beta-\alpha=X^{-2}\int_{t_1}^{t_2}\frac{\dd t}{V_1(\Lambda_1(t,x),x)}\asymp1.
\end{equation}
Write $\gamma_\alpha,\gamma_\beta$ for the corresponding values of $\gamma_t$ at $y$. The point of retaining $y$ is that we may now divide by $\gamma_\beta$. Indeed, by \eqref{eq:good} and \eqref{eq:polycontrol},
\begin{equation}
 |\gamma_\beta|\gtrsim X^{-1/32}S-O(X^{-1/16}S).
\end{equation}
By \eqref{eq:polyvar}, the error in \eqref{eq:rel} at either time is $O(X^{-1/2}S)$, where we used $S\ge d^{C_p\log X}$ to absorb $\mathcal R$. The same $U(y)$ occurs at both times and $XR_1\asymp1$. Hence
\begin{equation}
 |\gamma_\alpha|\asymp|\gamma_\beta|\asymp |U(y)|\gtrsim X^{-1/32}S .
\end{equation}
On the $X^{-1}$ enlargement of $I$, $|\pa_y\gamma_t|\lesssim X^{1/4} S$. Indeed the spatial derivative of $P$ is controlled by \eqref{eq:localP}, the spectral derivative by $E_t/\rho$ and the denominator and its reciprocal have bounded derivatives along $\zeta_1$, by \eqref{eq:saddles} and the estimates preceding \eqref{eq:movingP}.

Take $\delta=1/32$, $|s|\le X^\delta$, $z=x+s/X$, and set
\begin{equation}
 m(s)=m_1(z),\qquad r_\alpha(s)=r_1(X^2\alpha,z)/X,\qquad
 R_\alpha(s)=\pa_\alpha r_\alpha(s),
\end{equation}
and similarly for $\beta$. By \eqref{eq:rel} and \eqref{eq:rough}, at the later time
\begin{align}
 Xh'(z)&=\gamma_\alpha R_\alpha(s)+O(|\gamma_\beta|X^{-4\delta}),\\
 \ell_1-\e^{h(z)}\ell_2&=-\gamma_\alpha+O(|\gamma_\beta|X^{-4\delta}),\qquad
 \rho_1/X=r_\alpha(s)+O(X^{-2+\delta}).
\end{align}
The earlier time gives the same estimates with $\beta$ in place of $\alpha$. To check the errors, $|z/X-y|\le X^{-2+\delta}$, so both arguments lie in the $X^{-1}$ enlargement of $I$. Holding the spectral argument of the scaled slopes fixed costs at most $CX^{-2+\delta}$ by \eqref{eq:saddles} and Cauchy's estimate. Thus the combined error in the first two formulas, divided by $|\gamma_\beta|$, is at most
\begin{equation}
 C\frac{X^{-1/2}S+X^{-2+\delta+1/4}S}{X^{-1/32}S}
 +CX^{-2+\delta}\lesssim X^{-4\delta}.
\end{equation}

By integrating \eqref{eq:rsizes} over the scaled spectral interval $[\alpha,\beta]$ we have $D=r_\beta-r_\alpha\asymp1$ and $R_\alpha-R_\beta\gtrsim1$. Equating the two expressions for $Xh'(z)$ now gives
\begin{equation}
 c:=\gamma_\alpha/\gamma_\beta=R_\beta/R_\alpha+O(X^{-4\delta}).
\end{equation}
In particular $c$ stays in a compact subinterval of $(0,1)$. To recover $m$ we use the heat equation. At each time, by \eqref{eq:heatcolumn},
\begin{align}
 h''&=\frac{q_1''}{q_1}-\frac{q_2''}{q_2}+\rho_2^2-\rho_1^2\notag\\
    &=2m_1(\ell_1-\e^h\ell_2)+2\rho_1 h'+(h')^2 .
\end{align}
Both $h''$ and $(h')^2$ cancel upon subtraction. Thus
\begin{align}
 0&=-2m(\gamma_\beta-\gamma_\alpha)
   +2\big(D+O(X^{-2+\delta})\big)Xh'(z)+O(|\gamma_\beta|X^{-4\delta})\notag\\
  &=-2m(\gamma_\beta-\gamma_\alpha)+2D\gamma_\alpha R_\alpha
      +O(|\gamma_\beta|X^{-4\delta}).
\end{align}
Dividing by $2\gamma_\beta(1-c)$, we conclude that a.e.
\begin{equation}\label{eq:speedr}
 m=\mu D R_\alpha+O(X^{-4\delta}),\qquad \mu=c/(1-c).
\end{equation}

\step{Near constancy}
The right side of \eqref{eq:speedr} involves two locally absolutely continuous functions, whereas $m$ itself is merely measurable. We work with their quotient to avoid differentiating an error. Use a dot for differentiation in $\tau=\int_0^sD$ and put $j=D/((\beta-\alpha)R_\alpha)$. The Riccati equations give, with primes denoting $s$ derivatives,
\begin{equation}
 D'=(2r_\alpha+D)D-2(\beta-\alpha)m,\qquad R_\alpha'=2r_\alpha R_\alpha-2m .
\end{equation}
In the logarithmic derivative of $j$ the two occurrences of $2r_\alpha$ cancel. By \eqref{eq:speedr},
\begin{align}
 \frac{\dot j}j
 &=\frac1D\left(\frac{D'}D-\frac{R_\alpha'}{R_\alpha}\right)
 =1+\frac{2m}{DR_\alpha}-\frac{2(\beta-\alpha)m}{D^2}\notag\\
 &=1+2\mu-\frac{2\mu}j+O(X^{-4\delta}).
\end{align}
Since $j\asymp1$, this is a linear equation up to an additive error $O(X^{-4\delta})$. The coefficient of $j$ is positive, so we integrate from the \emph{right} endpoint $\tau_+$ backwards. Writing $j_*=2\mu/(1+2\mu)$ we get
\begin{align}
 |j(\tau)-j_*|
 &\le \e^{-(1+2\mu)(\tau_+-\tau)}|j(\tau_+)-j_*|
 +CX^{-4\delta}\int_\tau^{\tau_+}\e^{-(1+2\mu)(v-\tau)}\dd v\notag\\
 &\lesssim \e^{-(\tau_+-\tau)}+X^{-4\delta}.
\end{align}
On the middle half of the $s$-interval, $\tau_+-\tau\gtrsim X^\delta$ since $D\asymp1$. Substituting $R_\alpha=D/((\beta-\alpha)j)$ into \eqref{eq:speedr}, we obtain
\begin{equation}
 j=\frac{2\mu}{1+2\mu}+O(X^{-4\delta}),\qquad
 m=\frac{\mu+1/2}{\beta-\alpha}D^2+O(X^{-4\delta}).
\end{equation}
We still have to show that $D$ varies little. Put $Z=r_\alpha/D-\mu$. Using $r_\alpha'=r_\alpha^2-2\alpha m$ and the preceding formula for $m$, we find
\begin{align}
 \frac{\dot D}D
 &=2\frac{r_\alpha}D+1-2(\beta-\alpha)\frac{m}{D^2}
 =2Z+O(X^{-4\delta}),\\
 \dot Z&=\frac{r_\alpha'}{D^2}-\frac{r_\alpha}D\frac{\dot D}D\notag\\
 &=(Z+\mu)^2-\frac{2\alpha(\mu+1/2)}{\beta-\alpha}
   -2(Z+\mu)Z+O(X^{-4\delta})\notag\\
 &=-Z^2+C_*+O(X^{-4\delta}),\qquad
 C_*=\mu^2-\frac{2\alpha(\mu+1/2)}{\beta-\alpha}.
\end{align}
In particular, $C_*$ is independent of $\tau$. For $Y=\exp(\int_0^\tau Z)$ the first equation gives
\begin{equation}
 2\log Y(\tau)=\log(D(\tau)/D(0))+O(X^{-3\delta}),
\end{equation}
since the interval has length $O(X^\delta)$. By $D\asymp1$ and the second equation, we have $Y\asymp1$ and $\ddot Y=(C_*+O(X^{-4\delta}))Y$ on $|\tau|\le R$, where $R=c_0 X^\delta$ for some fixed $c_0>0$. Fix a nonnegative $\chi\in C_c^\infty((-1,1))$ of integral one. Multiplying by $\chi(\tau/R)$ and integrating twice by parts, we obtain
\begin{align}
 |C_*|\int Y(\tau)\chi(\tau/R)\dd\tau
 &\le R^{-2}\int Y(\tau)|\chi''(\tau/R)|\dd\tau
       +O(X^{-4\delta})\int Y(\tau)\chi(\tau/R)\dd\tau\notag\\
 &\lesssim R^{-1}+RX^{-4\delta}.
\end{align}
The integral on the left is bounded below by a positive constant times $R$. Hence $|C_*|\lesssim R^{-2}$ and therefore $\|\ddot Y\|_\infty\lesssim R^{-2}$. For $|\tau|\le R/2$, Taylor's formula now gives
\begin{equation}
 |\dot Y(\tau)|\le
 \frac{|Y(\tau+R/2)-Y(\tau)|}{R/2}
 +\frac R4\|\ddot Y\|_\infty\lesssim R^{-1}.
\end{equation}
As $Z=\dot Y/Y$, the equation $\dot D/D=2Z+O(X^{-4\delta})$ yields $|\dot D|\lesssim X^{-\delta}$ on this smaller interval. As $\dint\tau/\dint s=D\asymp1$, it follows that
\begin{equation}
 \underset{|s|\le X^{\delta/2}}{\operatorname{ess\,osc}} m
 \lesssim X^{\delta/2} X^{-\delta}+X^{-4\delta}\lesssim X^{-\delta/2}.
\end{equation}

For a Lebesgue point $x$ of $m_1$ we can now compare the outgoing slope to that of the constant speed $m_1(x)$. Put $b=X^{-1+\delta/2}$. By \eqref{eq:slopediff}, for $k\ge\kappa X$ and $|w-k|\le ck$ with $c$ small,
\begin{align}
 \left|\frac{r_1(w^2/2,x)}w-\sqrt{m_1(x)}\right|
 &\lesssim k\int_0^\infty\e^{-ckv}|m_1(x+v)-m_1(x)|\dd v\notag\\
 &\lesssim X^{-\delta/2}k\int_0^b\e^{-ckv}\dd v
       +k\int_b^\infty\e^{-ckv}\dd v
 \lesssim X^{-\delta/2}+\e^{-c\kappa X^{\delta/2}} .
\end{align}
Cauchy's estimate on the same disk proves \eqref{eq:diaggood}.
\end{proof}

\subsubsection{A first decay estimate}\label{sec:critical}
Let $\Delta$ denote the second model minus the first and put
\begin{equation}
 g_i(k,z)=r_i(k^2/2,z)/k,\quad
 \mathcal D=k\pa_k\Delta g,\qquad
 W(k,x)=k\pa_k\left(\frac{\Delta F(k^2/2,x)}k\right).
\end{equation}
This derivative removes the leading term for constant speeds. In fact
\begin{equation}\label{eq:actionder}
 W(k,x)=k\Delta M-\Delta F/k=W(k,a)+\int_a^x\mathcal D(k,z)\dd z .
\end{equation}
For fixed $x$ it tends to zero by \eqref{eq:anchor}, with $x$ in place of $a$.

We record two integral estimates to be used also in matching the dates. Let $I=[X,Y]$ with $1+\eta\le Y/X\le C$ (we choose $\eta,C$ in \eqref{eq:spacing} to allow also $Y/X=2$) and $H=\sup_I|h|\ge X^{-p}$. Then uniformly for $k\ge \kappa X$,
\begin{align}
 \int_I|\mathcal D(k,z)|\dd z&\lesssim_p XH(\log X)^{-4},\label{eq:action}\\
 \int_I|(\pa_k-k\pa_k^2)r_1(k^2/2,z)-\sqrt{m_1(z)}|\dd z
 &\lesssim_p X(\log X)^{-4}.\label{eq:integrated}
\end{align}
Take $J=[1,C]$ in \eqref{eq:detect}. Since $H\ge X^{-p}$, Lemmas~\ref{lem:poly} and~\ref{lem:good} apply with $p+1$. Denote by $E\subset I$ the exceptional set in the $z$ variable, of length $\lesssim_p X(\log X)^{-4}$. The identity
\begin{equation}
 (\pa_k-k\pa_k^2)(kg)=g-(k\pa_k)^2g
\end{equation}
shows that the integral in \eqref{eq:integrated} is bounded by $C(X^{1-\epsilon}+|E|)$, by \eqref{eq:diaggood} off $E$ and Cauchy's estimate on $E$.

In \eqref{eq:action} we need an additional factor of $H$, which may be much smaller than $X^{-\epsilon}$. We first remove the variation in $h$ on the scale $1/k$, then estimate the effect of a constant change of speed. Covering $I/X$ by intervals of fixed sufficiently small length contained in $I/X$ and using \eqref{eq:polyvar} gives
\begin{equation}\label{eq:annulus}
 \sup_{I/X}(E_t+U_*)\lesssim_p (\log X)^2 H .
\end{equation}
As in the proof of \eqref{eq:movingP}, for $s=h(z)$ we have
\begin{equation}
 |g_2(k,z)-\e^{s/2}g_1(k\e^{s/2},z)|
 \lesssim k\int_z^\infty \e^{-ck(v-z)}|h(v)-s|\dd v
 \lesssim X^{-2}U_*(z/X).
\end{equation}
Here $|h(v)-s|\le X^{-1}(v-z)\e^{v-z}U_*(z/X)$ by the definition of $U_*$. The bound holds on disks of radius a small multiple of $k$, hence also after $k\pa_k$. To estimate the remaining difference, write $D_k=k\pa_k$. Then
\begin{align}
 \mathcal D(k,z)
 &=\e^{s/2}(D_k g_1)(k\e^{s/2},z)-(D_k g_1)(k,z)
     +O(X^{-2}U_*(z/X))\notag\\
 &=\frac12\int_0^s\e^{u/2}
    \big(D_k g_1+D_k^2g_1\big)(k\e^{u/2},z)\dd u+O(X^{-2}U_*(z/X)).
\end{align}
We may decrease $\kappa$ in \eqref{eq:diaggood} by a fixed factor since $h$ is bounded. The integrand is bounded everywhere and $O(X^{-\epsilon})$ off $E$. Thus by \eqref{eq:annulus},
\begin{align}
 \int_I|\mathcal D(k,z)|\dd z
 &\lesssim H(X^{1-\epsilon}+|E|)+X^{-1}\sup_{I/X} U_*\notag\\
 &\lesssim_p XH\big(X^{-\epsilon}+(\log X)^{-4}+X^{-2}(\log X)^2\big),
\end{align}
which proves \eqref{eq:action}. Without any lower bound on $H$, the uniform bounds on the integrand and $U_*$ still give $\int_I|\mathcal D|\lesssim XH+X^{-1}$.

We claim
\begin{equation}\label{eq:critical}
 xh(x)\longrightarrow0 .
\end{equation}
Fix either date. We need a single parameter at which the difference of the two values of $F$ is bounded while the difference of the derivatives controls $h$. By \eqref{eq:score}, $|S_2-S_1|\lesssim1$. Between the two maximizers take $\lambda_*$ so that
\begin{equation}
 S_1-F_1(\lambda_*,x)+t\lambda_*=S_2-F_2(\lambda_*,x)+t\lambda_* .
\end{equation}
Indeed each side is nonnegative and vanishes at its own maximizer. Thus $\Delta F(\lambda_*,x)=S_2-S_1$. Since the two values of $M_i-t$ have opposite weak signs, we also have
\begin{align}
 |\Delta M(\lambda_*,x)|
 &=\sum_{i=1}^2\left|\int_{\Lambda_i}^{\lambda_*}V_i(s,x)\dd s\right|
 \gtrsim x^{-2}|\Lambda_2-\Lambda_1|\notag\\
 &\ge c|h(x)|-C x^{-2}.
\end{align}
For the second line we used $\Lambda_1=\e^{h(x)}\Lambda_2+O(1)$ by \eqref{eq:rough}, $\Lambda_2\asymp x^2$ and boundedness of $h$. Setting $k=\sqrt{2\lambda_*}\asymp x$ in \eqref{eq:actionder} now gives
\begin{equation}
 x|h(x)|\lesssim k|\Delta M|+1/x\lesssim |W(k,x)|+1/x .
\end{equation}

Put $L(x)=\sup_{a\le z\le x}z|h(z)|$. Fix $Y$ large and take $x=2^n b$ with $Y\le b<2Y$. On $[X,2X]$, $X=2^i b$, $0\le i<n$, we have $XH\le L(x)$. If $H\ge X^{-2}$ use \eqref{eq:action} with $p=2$, and otherwise use $XH+X^{-1}\le2X^{-1}$. Keeping $k$ fixed throughout the sum, we obtain
\begin{align}
 |W(k,x)|&\le |W(k,b)|+\sum_{i=0}^{n-1}\int_{2^ib}^{2^{i+1}b}|\mathcal D(k,z)|\dd z\notag\\
 &\le |W(k,b)|+C\sum_{i=0}^{n-1}
  \left(\frac{L(x)}{(\log Y+i\log2)^4}+\frac1{2^iY}\right)\notag\\
 &\le |W(k,b)|+C(\log Y)^{-3}L(x)+C/Y.
\end{align}
For fixed $Y$ the first term tends to zero, uniformly in $b\in[Y,2Y]$, by pointwise convergence and the bound $|\pa_b W|=|\mathcal D|\lesssim1$. Hence
\begin{equation}
 x|h(x)|\le C(\log Y)^{-3}L(x)+C/Y+o_{x\to\infty;Y}(1).
\end{equation}
Choose $Y$ so large that the coefficient of $L(x)$ is at most $1/2$. If $L$ were unbounded we could let $x$ tend to infinity through successive maxima with $x|h(x)|=L(x)$, a contradiction. Since $L$ is bounded, we may now let $x\to\infty$ and then $Y\to\infty$ to obtain \eqref{eq:critical}.

\subsubsection{Matching the two dates}
At a single time, \eqref{eq:actionder} involves the whole interval from $a$ to $x$. To remove the contribution near $a$, we evaluate $W$ at two positions with the same $k$. At each position its leading term will be a multiple of $h$. The multiplier is determined by the curvature at the saddle. Set
\begin{equation}
 B(k,x)=k\lambda V_1(\lambda,x)
       =\tfrac12(\pa_k-k\pa_k^2)F_1(k^2/2,x),\qquad \lambda=k^2/2 .
\end{equation}
For $k\asymp x$ we have $B\asymp x$. Fix $X$ and take $k=k_{t_1}(X)=k_{t_2}(Y)$, so $I=[X,Y]$ satisfies \eqref{eq:spacing}. Suppose $H=\sup_I|h|\ge X^{-p}$. We claim
\begin{equation}\label{eq:match}
 |B(k,Y)h(Y)-B(k,X)h(X)|\lesssim_p XH(\log X)^{-4}.
\end{equation}

Indeed at each endpoint $w$ with the corresponding date $t$ we have $\lambda=\Lambda_1(t,w)$. By \eqref{eq:annulus} and \eqref{eq:Dsmall},
\begin{equation}
 |S_2-S_1|+|\Lambda_1-\e^{h(w)}\Lambda_2|\lesssim_p X^{1/2}H,\qquad
 |A_2(\zeta_2)-A_1(\zeta_1)|\lesssim_p X^{1/4}H .
\end{equation}
Here we used $(\log X)^2\lesssim X^{1/4}$. For the second bound use $|P(\zeta_1,w/X)|\le E_t$ and move the center using the bounded derivative of $A_2$. Taylor expansion of $F_2$ and $M_2$ about $\Lambda_2$, where $M_2=t$, gives
\begin{align}
 \Delta F(\lambda,w)&=S_2-S_1+O(X^{-2}|\lambda-\Lambda_2|^2),\\
 \Delta M(\lambda,w)&=-V_2(\Lambda_2,w)(\lambda-\Lambda_2)
              +O(X^{-4}|\lambda-\Lambda_2|^2).
\end{align}
We have used $|\pa_\lambda V_2|\lesssim X^{-4}$, by Cauchy's estimate. To keep the errors relative to $H$, we first write
\begin{align}
 \frac{\lambda-\Lambda_2}{\lambda}
 &=1-\e^{-h(w)}+\e^{-h(w)}\frac{\Lambda_1-\e^{h(w)}\Lambda_2}{\lambda}
 =h(w)+O_p(H^2+X^{-3/2}H),\\
 \lambda\big(V_2(\Lambda_2,w)-V_1(\lambda,w)\big)
 &=\frac{\lambda}{X^2}\big(\e^{2h(w)}A_2(\zeta_2)-A_1(\zeta_1)\big)
 =O_p(X^{1/4}H).
\end{align}
In particular $|\lambda-\Lambda_2|\lesssim_p X^2 H$. Substituting these three bounds in the Taylor expansions, we obtain
\begin{align}
 |k\Delta M+B(k,w)h(w)|
 &\lesssim_p X(H^2+X^{-3/2}H)+X^{5/4}H^2+XH^2,\\
 |\Delta F|/k&\lesssim_p X^{-1/2}H+XH^2 .
\end{align}
Since $H=O(X^{-1})$ by \eqref{eq:critical}, both right-hand sides are $O_p(X^{1/2}H)$. Hence $W(k,w)=-B(k,w)h(w)+O_p(X^{1/2}H)$ by \eqref{eq:actionder}. Subtracting at the same $k$, we conclude by \eqref{eq:action} that
\begin{align}
 |B(k,Y)h(Y)-B(k,X)h(X)|
 &\le |W(k,Y)-W(k,X)|+O_p(X^{1/2}H)\notag\\
 &\le\int_X^Y|\mathcal D(k,z)|\dd z+O_p(X^{1/2}H)
 \lesssim_p XH(\log X)^{-4}.
\end{align}

\begin{proof}[Proof of Proposition~\ref{prop:allpowers}]
Write $u(x)=B(k_{t_1}(x),x)h(x)$. Then $u(x)\to0$. If the proposition fails, for some fixed $p>0$ we can find arbitrarily large $x_0$ with
\begin{equation}
 L:=|u(x_0)|=\sup_{x\ge x_0}|u(x)|\ge x_0^{-p}.
\end{equation}
Indeed, maximize $|u|$ to the right of a point violating the power bound, using $B(k_{t_1}(x),x)\asymp x$. Define $x_{i+1}$ successively by $k_i=k_{t_1}(x_i)=k_{t_2}(x_{i+1})$. We will show that $|u(x_i)|$ stays bounded below by a fixed positive multiple of $L$. Suppose for now that
\begin{equation}
 |u(x_i)|\ge L/\log x_0\qquad(0\le i\le j).
\end{equation}
Since $B(k_{t_1}(x),x)\asymp x$, for $I_i=[x_i,x_{i+1}]$ we have
\begin{equation}
 x_i^{-p-2}\le \frac{cL}{x_i\log x_0}
 \le |h(x_i)|\le\sup_{I_i}|h|\le \frac{CL}{x_i}
 \qquad(0\le i\le j)
\end{equation}
for $x_0$ sufficiently large. Thus we can use \eqref{eq:integrated} and \eqref{eq:match} with $p+2$ on all these intervals. We have used the lower bound only at their left endpoints. To apply \eqref{eq:integrated} on $I_s$ for $s\le i$, note that both $k_i$ and $k_{i+1}$ are bounded below by a fixed positive multiple of $x_s$, by \eqref{eq:saddles}--\eqref{eq:spacing}.

By \eqref{eq:match} at $k_i$, $B(k_i,x_{i+1})h(x_{i+1})=u(x_i)+O_p(L(\log x_i)^{-4})$. To express the left side in terms of $u(x_{i+1})$, we change the parameter from $k_i$ to $k_{i+1}$. This gives
\begin{equation}\label{eq:propagateB}
 u(x_{i+1})=a_i u(x_i)+O_p(L(\log x_i)^{-4}),\qquad
 a_i=\frac{B(k_{i+1},x_{i+1})}{B(k_i,x_{i+1})}\asymp1 .
\end{equation}
\step{The products}
The bounds on each individual factor do not suffice, since the number of factors is arbitrary. We compare both values of $B$ by integrating from the same point $x_0$. By \eqref{eq:slopeF} and \eqref{eq:integrated}, for $k=k_i,k_{i+1}$ we have
\begin{equation}
 2B(k,x_{i+1})=\int_{x_0}^{x_{i+1}}\sqrt{m_1(z)}\dd z
   +O_p\left(x_0+\sum_{s=0}^i \frac{x_s}{(\log x_s)^4}\right).
\end{equation}
For the initial term we use the estimate $V_1(k^2/2,a)=O(k^{-3})$ preceding \eqref{eq:saddles} and the slope bounds \eqref{eq:rsizes}. Indeed,
\begin{equation}
 2B(k,x_0)=k^3V_1(k^2/2,a)-k^3\int_a^{x_0}\pa_\lambda R_1(k^2/2,z)\dd z
 =O(1)+O(x_0),
\end{equation}
uniformly even for $k$ arbitrarily large compared to $x_0$. The leading integral is independent of $k$. Subtracting the two formulas and using $B(k_i,x_{i+1})\asymp x_{i+1}$ and $a_i\asymp1$, we obtain
\begin{align}
 \sum_{i=0}^j|\log a_i|
 &\lesssim_p\sum_{i=0}^j\frac{x_0}{x_{i+1}}
 +\sum_{i=0}^j\sum_{s=0}^i\frac{x_s}{x_{i+1}(\log x_s)^4}\notag\\
 &\lesssim_p 1+\sum_{s=0}^j\frac{1}{(\log x_s)^4}
                  \sum_{i=s}^j(1+\eta)^{-(i+1-s)}
 \lesssim_p 1 .
\end{align}
Indeed, \eqref{eq:spacing} gives $x_{i+1}\ge(1+\eta)x_i$. In particular,
\begin{equation}
 \sum_{s=0}^j(\log x_s)^{-4}
 \le\sum_{s=0}^\infty(\log x_0+s\log(1+\eta))^{-4}
 \lesssim(\log x_0)^{-3}
\end{equation}
by integral comparison. Consequently every consecutive product of the $a_i$ through index $j$ lies between $c_p>0$ and $C_p$, independently of $j$ and $x_0$.

\step{The errors}
Denote the error in \eqref{eq:propagateB} by $e_i$, so $|e_i|\lesssim_p L(\log x_i)^{-4}$. With empty products equal to one, we find
\begin{align}
 u(x_{j+1})&=\left(\prod_{i=0}^j a_i\right)u(x_0)
          +\sum_{s=0}^j\left(\prod_{i=s+1}^j a_i\right)e_s,\\
 |u(x_{j+1})|&\ge c_p L-C_p L(\log x_0)^{-3}
 \ge \tfrac12 c_p L>L/\log x_0
\end{align}
for $x_0$ sufficiently large, chosen once and for all. This proves the induction step. Since $x_i\to\infty$, the lower bound contradicts $u(x)\to0$.
\end{proof}

\subsection{Equality on a tail}\label{sec:flat}
By the decay just proved we can integrate the difference of the outgoing slopes all the way to infinity. Subtracting this integral from the logarithm of the resolvent ratio leaves a single holomorphic function which we can test at both dates.

\subsubsection{The part independent of position}
For $\re K>0$ put
\begin{equation}\label{eq:Z}
 T_x(K)=\int_x^\infty\Delta r(K^2/2,z)\dd z,\qquad
 Z(K)=-\Delta F(K^2/2,x)-T_x(K).
\end{equation}
Since $\pa_x\Delta F=\Delta r$ by \eqref{eq:slopeF}, the two derivatives on the right in the definition of $Z$ cancel. To see that the integral converges, write $\theta=\arg K$. Using $|m_2-m_1|=m_1|\e^h-1|\lesssim|h|$ in \eqref{eq:slopediff} and applying \eqref{eq:positivetrace} to both solutions, we obtain
\begin{align}
 \int_x^\infty |\Delta r(K^2/2,z)|\dd z
 &\lesssim \frac{|K|^2}{(\cos\theta)^3}
   \int_x^\infty |h(w)|\int_x^w\e^{-2\sqrt l\,(\re K)(w-z)}\dd z\dd w\notag\\
 &\le \frac{|K|^2}{2\sqrt l\,(\cos\theta)^3\re K}
   \int_x^\infty |h(w)|\dd w .
\end{align}
In particular,
\begin{equation}\label{eq:sector}
 |T_x(K)|\lesssim |K|(\cos\theta)^{-4}\int_x^\infty |h|.
\end{equation}
By Proposition~\ref{prop:allpowers} the last integral is finite and the tails tend to zero locally uniformly in $K$. Thus $Z$ is holomorphic and independent of $x\ge a$. Taking $x=a$ and using the bound on $F_i(K^2/2,a)$ after \eqref{eq:anchor} gives
\begin{equation}
 |Z(K)|\lesssim |K|(\cos\theta)^{-4}\qquad(|K|\ge1).
\end{equation}
In particular, $Z'$ has polynomial growth on each half-plane $\re K\ge k_0>0$ by Cauchy's estimate on disks of radius $k_0/2$.

For real $k\to\infty$ we have
\begin{equation}\label{eq:rapidZ}
 |Z(k)|+|Z'(k)|=O_n(k^{-n})\qquad(n>0).
\end{equation}
Indeed set $X=k$, $x=x_{t_1}(k)$, and choose a fixed compact interval $J\subset(0,\infty)$ containing all the $x/k$ for $k$ large. We first claim that $\sup_J N=O_n(k^{-n})$ for every $n>0$. Otherwise, for some $p>0$ we can apply Lemma~\ref{lem:poly} along a sequence. On an interval $I\subset J$ of \emph{fixed} sufficiently small length $d$, that lemma gives
\begin{equation}
 k^{-C_p\log(1/d)}\le S\lesssim_p d^{-1}(\log k)^2\sup_I|h(k\cdot)|.
\end{equation}
This contradicts Proposition~\ref{prop:allpowers} upon taking the power there larger than $C_p\log(1/d)$.

Since $E_{t_1}\le N$, \eqref{eq:Dsmall} and Proposition~\ref{prop:allpowers} now give, at $(t_1,x)$ and for every $n$,
\begin{align}
 |\Lambda_1-\Lambda_2|
 &\le k^2|\zeta_1-\zeta_2|+\Lambda_2|\e^{h(x)}-1|=O_n(k^{-n}),\\
 |S_2-S_1|&\le |S_2-S_1+h(x)|+|h(x)|=O_n(k^{-n}).
\end{align}
Writing $\lambda=\Lambda_1=k^2/2$, we have
\begin{align}
 \Delta M(\lambda,x)&=-\int_{\Lambda_2}^{\lambda}V_2(s,x)\dd s,\\
 \Delta F(\lambda,x)&=S_2-S_1-\int_{\Lambda_2}^{\lambda}(\lambda-s)V_2(s,x)\dd s .
\end{align}
Thus $|\Delta F|+k|\Delta M|=O_n(k^{-n})$ by \eqref{eq:saddles}. Finally we differentiate \eqref{eq:Z} with $x$ \emph{fixed}, so that $Z'(k)=-k\Delta M(\lambda,x)-T_x'(k)$. By Cauchy's estimate and \eqref{eq:sector},
\begin{equation}
 |T_x(k)|+k|T_x'(k)|
 \lesssim\sup_{|K-k|\le k/2}|T_x(K)|
 \lesssim k\int_x^\infty |h|=O_n(k^{-n}),
\end{equation}
since $x\asymp k$. This proves \eqref{eq:rapidZ}.

\subsubsection{Choosing the spectral parameter}
Suppose that $h$ does not vanish identically on any right half-line. Put, for $k\ge k_0$ sufficiently large,
\begin{equation}
 L(k)=\max\{|h(x_{t_1}(k))|,|Z'(k)|/k\},\qquad
 d=\liminf_{k\to\infty}(-\log L(k))/k\in[0,\infty],
\end{equation}
where $-\log0=+\infty$. We use the derivative because constants cancel when we compare the heat kernel with the call price.

\begin{lemma}\label{lem:selection}
There are $k,p\to\infty$ with $B=L(k)>0$ and
\begin{equation}\label{eq:futureB}
 L(u)\le B(k/u)^p\quad(u\ge k).
\end{equation}
If $d=\infty$ then $Z=0$. Otherwise $-\log B=dk+o(k)$ and for some $a_*\in[-1,1]$,
\begin{align}
 Z'(k+w)/(kB)&\longrightarrow a_*\e^{-dw} &&\text{locally uniformly on }\C,\label{eq:entire}\\
 |Z'(k+w)|/(kB)&\le\e^{o(1)|\im w|} &&(\re w\ge0,\ |w|\le k/4).\label{eq:segment}
\end{align}
\end{lemma}
\begin{proof}
For $0\le b<d$, also allowing $b=0$ when $d=0$, we have for fixed $C,N$ independent of $b$,
\begin{equation}\label{eq:vertical}
 |Z'(z)|\le C(1+|z|)^N\e^{-b(\re z-k_0)},\qquad \re z\ge k_0 .
\end{equation}
The point is to obtain the \emph{same} constant as $b$ increases. We use the Phragm\'en--Lindel\"of argument first in each quadrant and then in the half-plane, cf.\ the proof of Coulhon and Sikora \cite[Proposition~2.2]{CS} after inversion of the variable. Choose $N$ from the polynomial bound on $Z'$ and consider
\begin{equation}
 f_b(z)=\frac{\e^{b(z-k_0)}Z'(z)}{(1+z)^N}.
\end{equation}
Its modulus on $\re z=k_0$ is bounded by a constant $C$ independent of $b$. On the real ray it is bounded, possibly depending on $b$, since $|Z'(u)|\le uL(u)$ and we may use the definition of $d$ or, for $b=0$, \eqref{eq:rapidZ}.

In the quadrant $\re z\ge k_0$, $\im z\ge0$, we first apply the maximum principle to
\begin{equation}
 f_b(z)\exp\big(-\eps\e^{-3\pi\ii/8}(z-k_0)^{3/2}\big).
\end{equation}
Indeed, in this quadrant
\begin{equation}
 \re\big(\e^{-3\pi\ii/8}(z-k_0)^{3/2}\big)
 \ge\cos(3\pi/8)|z-k_0|^{3/2},
\end{equation}
so the product tends to zero at infinity for every $\eps>0$. Letting $\eps\downarrow0$ and reflecting, we find $|f_b|\le C_b$ on the half-plane. We can now dispense with the bound on the real ray. On the half-circle $|z-k_0|=R$ we have
\begin{equation}
 \left|\frac{f_b(z)}{1+\eps(z-k_0)}\right|\le\frac{C_b}{\eps R},
\end{equation}
while the quotient is bounded by $C$ on the vertical diameter. Taking $R\to\infty$ and then $\eps\downarrow0$ proves \eqref{eq:vertical}.

If $d=\infty$, we may send $b\to\infty$ at every interior point to get $Z'=0$, hence $Z=0$ by \eqref{eq:rapidZ}. For each sufficiently large integer $p$ the continuous function $u^pL(u)$ vanishes at infinity and is positive somewhere in $[p,\infty)$ by our assumption on $h$. A maximizer $k$ on this interval satisfies \eqref{eq:futureB}.

\step{Choosing $k$ when $d<\infty$}
Put $b=\max(0,d-n^{-2})$ and $D_n=\max(1,\sup_{u\ge k_0}\e^{bu}L(u))<\infty$. By the definition of the lower limit, we can take $v\ge n^3$ so large that
\begin{equation}
 \log D_n\le v/n^2,\qquad L(v)\ge\e^{-(d+n^{-2})v}.
\end{equation}
Take $p=\lfloor v/n\rfloor$ and let $k$ maximize $u^p\e^{bu}L(u)$ on $[k_0,\infty)$. The maximum exists since this function tends to zero, by $b<d$ if $d>0$ and by rapid decay otherwise. Thus $B=L(k)>0$ and
\begin{equation}
 L(u)\le B(k/u)^p\e^{-b(u-k)}\qquad(u\ge k_0),
\end{equation}
which implies \eqref{eq:futureB}. Taking $u=v$ and using $d-b\le n^{-2}$ gives
\begin{equation}
 \e^{-2v/n^2}(v/k)^p\le \e^{bv}L(v)(v/k)^p\le \e^{bk}B\le\e^{v/n^2}.
\end{equation}
In particular $\log(v/k)\le3v/(pn^2)=O(1/n)$, so $k\to\infty$ and $p/k\to0$. To control the other direction we need no upper bound on $k/v$. In fact,
\begin{align}
 -\frac{v}{kn^2}\le\frac{-\log B}{k}-b
 &\le \frac{2v}{kn^2}+\frac{p}{v}\frac{v}{k}\log(k/v)\notag\\
 &\le \frac{2v}{kn^2}+\frac{1}{\e n}=o(1),
\end{align}
where we used $\sup_{s>0}s\log(1/s)=1/\e$. This proves $-\log B=dk+o(k)$.

\step{Passing from the real axis to the inversion contour}
Consider the holomorphic function
\begin{equation}
 g(w)=(1+w/k)^{p-1}\e^{bw}\frac{Z'(k+w)}{kB},\qquad |w|\le k/2.
\end{equation}
For $w$ on the real diameter the estimate on $L(k+w)$ gives
\begin{equation}
 |g(w)|\le(1+w/k)^p\e^{bw}\frac{L(k+w)}B\le1.
\end{equation}
On the circle we obtain from \eqref{eq:vertical}
\begin{equation}
 \log|g(w)|\le (p-1)\log(3/2)+O(\log k)-b(k-k_0)-\log B=o(k).
\end{equation}
Here the uniformity in $b$ of \eqref{eq:vertical} is essential.

Let $\omega$ be harmonic in the upper half-disk with boundary values one on the arc and zero on the diameter. Its odd reflection across the diameter is bounded by one. The interior gradient estimate gives $|\nabla\omega|\lesssim1/k$ on $|w|\le k/4$, whence $\omega(w)\lesssim|\im w|/k$ there in the upper half-disk. Applying the maximum principle to $\log|g|$ in the two half-disks, we conclude that
\begin{equation}
 |g(w)|\le\exp(o(1)|\im w|)\qquad (|w|\le k/4).
\end{equation}
For $\re w\ge0$ the factors preceding $Z'(k+w)/(kB)$ have modulus at least one, proving \eqref{eq:segment}. On every fixed disk the functions $g$ are eventually uniformly bounded. Passing to a subsequence, we get an entire limit of modulus at most one, hence a constant $a_*\in[-1,1]$ by Liouville's theorem and reality on the diameter. Since $(p-1)\log(1+w/k)\to0$ locally uniformly and $b\to d$, we obtain \eqref{eq:entire}.
\end{proof}

\subsubsection{Comparing the price with its time derivative}
Take the sequence of Lemma~\ref{lem:selection}. At either $x=x_t(k)$,
\begin{equation}\label{eq:futureh}
 |h(x)|\le B,\qquad \int_x^\infty|h|\lesssim kB/(p-1),\qquad
 |h(x_{t_2}(k))|=o(B).
\end{equation}
Indeed $k_{t_1}(x)\ge k$ at both positions, so the first inequality follows from \eqref{eq:futureB}. Changing variables $u=k_{t_1}(y)$, we have, since $k_{t_1}'\asymp1$,
\begin{equation}
 \int_x^\infty|h(y)|\dd y
 \lesssim\int_k^\infty L(u)\dd u
 \le kB\int_1^\infty s^{-p}\dd s=\frac{kB}{p-1}.
\end{equation}
Moreover, by \eqref{eq:spacing},
\begin{equation}
 k_{t_1}(x_{t_2}(k))-k
 =\int_{x_{t_1}(k)}^{x_{t_2}(k)}k_{t_1}'(y)\dd y\gtrsim k .
\end{equation}
Consequently $|h(x_{t_2}(k))|\le B(1+c)^{-p}=o(B)$. By Proposition~\ref{prop:allpowers} and \eqref{eq:rapidZ}, $B=O_n(k^{-n})$ for every $n>0$. We must therefore keep track of this factor in all the errors below.

In the inversion formula~\eqref{eq:score} take $X=k$ and write $\langle\cdot\rangle$ for the brackets of the first model. Invert both prices on this same line, writing
\begin{equation}
 K=\sqrt{k^2+2\ii kv},\quad H=Z(K)-Z(k)+T_x(K)-T_x(k),\quad
 A=\e^{Z(k)+T_x(k)}=1+o(1)
\end{equation}
with $\re K>0$. The estimate on $A$ follows from \eqref{eq:rapidZ}, \eqref{eq:sector} and \eqref{eq:futureh}. By \eqref{eq:Z}, at $\lambda=K^2/2$ the ratio of the two transforms is $\e^{-\Delta F(\lambda,x)}=A\e^H$. The integrand for $q_i$ differs from that for $2C_i$ by the factor $\lambda=(k^2/2)(1+2\ii v/k)$. Hence equality of the prices and \eqref{eq:contrast} give
\begin{align}
 1&=\frac{C_2(t,x)}{C_1(t,x)}=A\langle\e^H\rangle,\\
 \e^{-h(x)}&=\frac{q_2(t,x)}{q_1(t,x)}
 =A\frac{\langle(1+2\ii v/k)\e^H\rangle}{\langle1+2\ii v/k\rangle}.
\end{align}
Subtracting the first identity from the second eliminates the part independent of $v$. Indeed,
\begin{align}
 \langle1+2\ii v/k\rangle(\e^{-h(x)}-1)
 &=\frac{2A}{k}\big(\langle\ii v\e^H\rangle-\langle\ii v\rangle\langle\e^H\rangle\big)\notag\\
 &=\frac{2A}{k}\operatorname{Cov}(\ii v,\e^H-1).
\end{align}
Dividing by $B$ and the mean on the left, we obtain
\begin{equation}\label{eq:subtractrows}
 \frac{\e^{-h(x)}-1}{B}
 =\frac{2A}{\langle1+2\ii v/k\rangle}
   \operatorname{Cov}\left(\ii v,\frac{\e^H-1}{kB}\right).
\end{equation}

\step{The normalized difference of the transforms}
Since $K^2=k^2+2\ii kv$, we have $\re K\ge k$ and $|K-k|=2k|v|/|K+k|\le|v|$. In particular $K-k=\ii v+O(v^2/k)$. We claim that, uniformly on bounded $v$-intervals,
\begin{equation}\label{eq:limitH}
 \frac{\e^H-1}{kB}=a_*\int_0^{\ii v}\e^{-dw}\dd w+o(1),
\end{equation}
where the main term is understood to be zero if $d=\infty$. For $|v|\le\delta k$, with $0<\delta<1/4$, Cauchy's estimate on disks of radius $k/4$ and \eqref{eq:sector} give
\begin{align}
 |T_x(K)-T_x(k)|
 &\le |v|\sup_{|z-k|\le k/4}|T_x'(z)|
 \lesssim \frac{|v|}k\sup_{|z-k|\le k/2}|T_x(z)|\notag\\
 &\lesssim |v|\int_x^\infty |h|\lesssim\frac{|v|kB}{p-1}.
\end{align}
For $d<\infty$ we also have
\begin{equation}
 \frac{Z(K)-Z(k)}{kB}
 =(K-k)\int_0^1\frac{Z'(k+s(K-k))}{kB}\dd s
 \longrightarrow a_*\int_0^{\ii v}\e^{-dw}\dd w
\end{equation}
by \eqref{eq:entire}. For $d=\infty$ we have $Z=0$. Thus $H=O(kB)$ on bounded $v$-intervals, and $(\e^H-1-H)/(kB)=O(kB)=o(1)$. This proves \eqref{eq:limitH}.

\step{Integrating the error}
In the covariance we must integrate the quotient in \eqref{eq:limitH} against both $W_1$ and $vW_1$. On $|v|\le\delta k$, \eqref{eq:segment} and the estimate on $T_x$ give
\begin{equation}
 \frac{|H|}{kB}\lesssim |v|\left(\e^{o(1)|v|}+\frac1{p-1}\right).
\end{equation}
To estimate the exponential of $H$ we use a different bound. By \eqref{eq:sector} and the bound on $Z$ following it,
\begin{equation}
 |H|\lesssim\frac{|v|}k\sup_{|z-k|\le k/2}(|Z(z)|+|T_x(z)|)\lesssim |v|.
\end{equation}
Consequently
\begin{equation}
 (1+|v|)|W_1(v)|\frac{|\e^H-1|}{kB}
 \lesssim (1+|v|)|v|\e^{-cv^2+C|v|},
\end{equation}
which is integrable independently of $k$.

For $|v|>\delta k$, we have $|\arg K|\le\pi/4$, $|K|\asymp_\delta\sqrt{k|v|}$, and $|W_1(v)|\le\e^{-c_\delta k|K|}$ by \eqref{eq:fourier}. If $d<\infty$ then $|H|\lesssim|K|$, whence
\begin{equation}
 |W_1(v)|\frac{|\e^H-1|}{kB}
 \le \frac2k\exp(-c_\delta k|K|+C|K|+dk+o(k)).
\end{equation}
When $d=\infty$ we have no lower bound on $B$. In this case $Z=0$, so by \eqref{eq:sector} and \eqref{eq:futureh},
\begin{align}
 |H|&\lesssim |K|\int_x^\infty|h|\lesssim |K|kB,\\
 |W_1(v)|\frac{|\e^H-1|}{kB}
 &\le |W_1(v)|\frac{|H|}{kB}\e^{|H|}
 \lesssim |K|\exp(-c_\delta k|K|+C|K|kB).
\end{align}
In either case, for $k$ sufficiently large we can bound the exponential by $\e^{-c_\delta k|K|/2}$. Thus, setting $s=\sqrt{k|v|}$, we obtain
\begin{equation}
 \int_{|v|>\delta k}(1+|v|)|W_1(v)|\frac{|\e^H-1|}{kB}\dd v
 \lesssim_\delta \int_{\sqrt\delta\,k}^{\infty}
 \left(1+\frac{s^2}k\right)s\,\e^{-c'_\delta ks}\frac{s}k\dd s=o(1).
\end{equation}

\step{Using the two observations}
Let $v$ now have a centered Gaussian law of variance $\Sigma^2=(k^2V_1(k^2/2,x))^{-1}\asymp1$. By the Gaussian approximation following \eqref{eq:shape}, $\langle\ii v\rangle=O(1/k)$. For finite $d$ we obtain
\begin{align}
 \operatorname{Cov}\left(\ii v,\frac{\e^H-1}{kB}\right)
 &=a_*\E\left[\ii v\int_0^{\ii v}\e^{-dw}\dd w\right]+o(1)\notag\\
 &=-a_*\Sigma^2\E[\e^{-\ii dv}]+o(1)
 =-a_*\Sigma^2\e^{-d^2\Sigma^2/2}+o(1).
\end{align}
In the first line we used \eqref{eq:limitH} on each fixed bounded interval, then the preceding integral estimates and the uniform Gaussian tails to let the interval increase to $\R$. No convergence of $\Sigma$ is required. The second line follows by Gaussian integration by parts since the derivative of the integral in $v$ is $\ii\e^{-\ii dv}$. For $d=\infty$ the same estimates give a covariance of size $o(1)$.

Since $|h(x)|\le B$, we have $(\e^{-h(x)}-1)/B=-h(x)/B+O(B)$. Substitution into \eqref{eq:subtractrows}, with $A=1+o(1)$, therefore gives
\begin{equation}
 \frac{h(x)}B=
 \begin{cases}
  2a_*\Sigma^2\e^{-d^2\Sigma^2/2}+o(1),&d<\infty,\\
  o(1),&d=\infty .
 \end{cases}
\end{equation}
At $x=x_{t_2}(k)$ the left side tends to zero by \eqref{eq:futureh}. For fixed finite $d$ the factor multiplying $a_*$ is bounded away from zero, so $a_*=0$. At $x=x_{t_1}(k)$ we now get $|h(x)|/B=o(1)$ in both cases. Also $|Z'(k)|/(kB)=o(1)$ by \eqref{eq:entire} at $w=0$ or by $Z=0$. Hence
\begin{equation}
 1=\frac{L(k)}B=\max\left\{\frac{|h(x_{t_1}(k))|}B,\frac{|Z'(k)|}{kB}\right\}=o(1),
\end{equation}
a contradiction. This proves equality of the speeds on a right half-line.

\subsection{How far does the equality extend?}\label{sec:extension}
Write $b=\min(b_1,b_2)$, let $T$ be the time corresponding to this cutoff, and take $y$ so large that the speeds agree in a neighborhood of $[y,\infty)$. On this neighborhood they have a common density $m$ bounded above and away from zero. Since $q_1(T,\cdot)m=q_2(T,\cdot)m$ there, the two columns agree pointwise by continuity. To pass from one time to all times on this neighborhood, we argue as in the proof of \cite[Theorem~9.3.1]{IPDE}. In fact, if $\pa_t^j(q_1-q_2)(T,\cdot)=0$ on this neighborhood, then by \eqref{eq:heatcolumn},
\begin{equation}
 2m\pa_t^{j+1}(q_1-q_2)(T,\cdot)
 =\pa_{xx}\pa_t^j(q_1-q_2)(T,\cdot)=0 .
\end{equation}
Continuity therefore gives the same assertion at order $j+1$. By analyticity the columns agree there at every positive time. In particular, both their values and their right slopes at $y$ agree as functions of time.

Put $J=(\max(b,0),\infty)$. Both open hulls contain $J$, and on $J$ the two columns satisfy \eqref{eq:eliminate} with the same measure $\mu$, the common restriction of the laws at $T$. Lemma~\ref{lem:propagate} on $J$ now gives $q_1(T,\cdot)=q_2(T,\cdot)$ there. Consequently
\begin{equation}
 m_1|_J=\frac{1}{q_1(T,\cdot)}\mu=\frac{1}{q_2(T,\cdot)}\mu=m_2|_J .
\end{equation}
This proves the assertion if $b>0$. Suppose henceforth that $b\le0$. We have recovered the speed on $(0,\infty)$, which leaves both the atom at zero and the speed to the left of zero to be determined.

\step{The atom at the starting point}
Fix $\lambda>0$ and write $u_i(z)=G_i(\lambda,0,z)$ with the convention of Section~\ref{sec:factor}. By Laplace transformation $u_1=u_2$ in a neighborhood of $[y,\infty)$. On $(0,\infty)$ both equations are $u_i''=2\lambda u_i m_1$. Integrating from $y$, we have, for $0\le z\le y$,
\begin{equation}
 u_i(z)=u_i(y)-(y-z)u_i'(y)+2\lambda\int_{(z,y)}(s-z)u_i(s)m_1(\dd s).
\end{equation}
Indeed the source at zero does not enter this formula, even at $z=0$. Subtracting and iterating $n$ times gives
\begin{equation}
 |u_1(z)-u_2(z)|
 \le \|u_1-u_2\|_{L^\infty([0,y])}
       \frac{(2\lambda y\,m_1((0,y)))^n}{n!}.
\end{equation}
As in Lemma~\ref{lem:propagate}, the integration variables are strictly ordered. Letting $n\to\infty$ we get a common value $u(0)>0$ and a common right derivative $u'(0+)$, even if $0$ is in a gap.

Write $\psi_i(\lambda)=u_i'(0-)/u(0)$. Since the right side of the Green function equation has the additional term $-2\delta_0$, we have
\begin{align}
 u'(0+)-u_i'(0-)&=2\lambda u(0)m_i\{0\}-2,\\
 \psi_i(\lambda)+2\lambda m_i\{0\}&=\frac{2+u'(0+)}{u(0)} .
\end{align}
To separate the two terms in the second line, we show that $\psi_i(\lambda)=o(\lambda)$.

Let $v_i(s)=u_i(-s)/u(0)$ and denote by $\nu_i$ the reflection of the restriction of $m_i$ to the open interval between the left barrier and zero. In particular $\nu_i\{0\}=0$. We have $v_i(0)=1$, $v_i'(0+)=-\psi_i(\lambda)$, and $v_i''=2\lambda v_i\nu_i$ in the reflected interval. The function $v_i$ is nonnegative and convex. It is nonincreasing, since a positive slope would contradict the zero boundary value at a finite barrier or finite energy at infinity. The zero trace in the former case follows by approximation in the form norm and the increment bound in \eqref{eq:trace}. For $d>0$ sufficiently small,
\begin{align}
 0\le v_i(d)
 &=1-d\psi_i(\lambda)+2\lambda\int_{(0,d)}(d-s)v_i(s)\nu_i(\dd s)\notag\\
 &\le 1-d\psi_i(\lambda)+2\lambda d\,m_i([-d,0)).
\end{align}
Thus
\begin{equation}
 0\le\frac{\psi_i(\lambda)}{\lambda}
 \le\frac1{\lambda d}+2m_i([-d,0)).
\end{equation}
Letting first $\lambda\to\infty$ and then $d\downarrow0$ proves the claim by local finiteness at zero. The jump identity now yields
\begin{equation}
 m_i\{0\}=\lim_{\lambda\to\infty}\frac{2+u'(0+)}{2\lambda u(0)},
 \qquad \psi_1(\lambda)=\psi_2(\lambda)\quad(\lambda>0).
\end{equation}

\step{The speed to the left of the starting point}
The common slope function is nonzero. Indeed, if $\psi_i(\lambda)=0$, convexity and monotonicity force $v_i\equiv1$. This contradicts the zero boundary condition at a finite end and, at an infinite end, the equation $v_i''=2\lambda v_i\nu_i$ since the speed on the left is nonzero. By Kre\u{\i}n's correspondence \cite[Theorem~3.1]{KM}, the function $\lambda\mapsto-v_i'(0+)$ determines the string $2\nu_i$, including the length of its interval. Hence the left barriers agree, as do the speeds on the open interval up to the barrier. Together with the equality at zero, on the right and the normalization at the barriers, this proves Theorem~\ref{thm:two}.

\step{Why the cutoff matters}
Finally let $b>0$. Take a smooth positive speed density $m_1$ equal to one outside $[0,b]$ and asymmetric about $b/2$. Set $m_2(x)=m_1(b-x)$. Reflection, followed by symmetry of the Green function relative to speed, gives
\begin{equation}
 G_2(\lambda,0,b)=G_1(\lambda,b,0)=G_1(\lambda,0,b).
\end{equation}
On $(b,\infty)$ the decaying solution of $u''=2\lambda u$ with given value at $b$ is unique, so
\begin{align}
 G_2(\lambda,0,x)
 &=G_2(\lambda,0,b)\e^{-\sqrt{2\lambda}(x-b)}\notag\\
 &=G_1(\lambda,0,b)\e^{-\sqrt{2\lambda}(x-b)}
 =G_1(\lambda,0,x).
\end{align}
Uniqueness of Laplace transforms and continuity in time give $q_1(t,x)=q_2(t,x)$ for $t>0$, $x>b$. As both speed densities are one there, all the corresponding laws agree on $(b,\infty)$, although the speeds differ on $(0,b)$.

\section{Uniqueness and stability from one observation}\label{sec:gauss}

Theorem~\ref{thm:gauss} imposes conditions on the law and gives uniqueness among all generalized martingale realizations. In Theorem~\ref{thm:bv} we restrict the class of volatilities in which we seek uniqueness.

\subsection{A single Gaussian marginal}
A continuous strong Markov martingale having the same one-dimensional marginals as Brownian motion is itself a Brownian motion, by a result of Lowther \cite[Theorem~1.3]{Low}. If one assumes only the Markov property in place of the strong Markov property, this conclusion can fail, as shown by Beiglb\"ock, Lowther, Pammer and Schachermayer \cite[Theorem~1.1]{BLPS}. In both statements the marginals are prescribed at \emph{all} positive times. Here we prescribe just one marginal and assume time homogeneity.

We begin with part~\textup{(i)} of Theorem~\ref{thm:gauss} and its following consequence.

\begin{corollary}\label{cor:weak}
Let $m_j$ be arbitrary generalized martingale realizations. If $C_{m_j}(T,K)$ converges at every strike $K$ to the call price of $\mathcal N(f,v)$, then $m_j$ converge locally vaguely to $(T/v)\dd x$ in the sense of Lemma~\ref{lem:localize}. In particular the cumulative masses on bounded intervals converge uniformly on compact sets of endpoints. Under common ellipticity bounds the convergence of the densities is also weak-$*$ in $L^\infty(\R)$.
\end{corollary}

By Theorem~\ref{thm:range}, since the Gaussian rearrangement is affine with positive slope, we can work with a uniformly elliptic diffusion. Replacing $X$ by $f+\sqrt{T/v}\,(X-f)$, we may suppose that $v=T$. Write
\begin{equation}
 a=\sigma^2,\qquad A=\|a\|_\infty,\qquad m=1/a,\qquad
 \tau_t=\langle X\rangle_t=\int_0^t a(X_s)\dd s .
\end{equation}
Thus $\tau_t$ is the Brownian time elapsed by physical time $t$. Write $p_t(f,x)=m(x)q(t,f,x)$ for the density relative to Lebesgue measure and $\phi_t(y)=(2\pi t)^{-1/2}\exp(-y^2/(2t))$.

Since $\E_f\tau_T=\E_f(X_T-f)^2=T$, we have $A\ge1$. If $A>1$, the continuous representative of $a$ attains its maximum, as it tends to one at both infinities by Proposition~\ref{prop:limit}. At a point $x_*$ of maximum we have $q(T,f,x_*)=A\phi_T(x_*-f)$. If $x_*=f$, the heat kernel bound below with zero drift already rules out this equality. If $x_*\ne f$, we will show that this equality forces the conditional expectation of $\tau_T$ given $X_T=x_*$ to exceed $T$. We will then bound the same conditional expectation from above by $T$ using the law at time $T$ and the bound $a\le A$.

\subsubsection{A sharp heat kernel estimate}
Define
\begin{equation}\label{eq:bridge}
 J_t(f,x)=\int_0^t\int_\R q(s,f,z)q(t-s,z,x)\dd z\dd s,\qquad
 b_t(f,x)=\frac{J_t(f,x)}{q(t,f,x)}.
\end{equation}
For a bounded measurable $\psi$, conditioning at time $s$ and using $a(z)m(z)=1$, we obtain
\begin{align}
 \E_f[\tau_t\psi(X_t)]
 &=\int_0^t\int_\R a(z)q(s,f,z)m(z)
       \int_\R q(t-s,z,x)\psi(x)m(x)\dd x\dd z\dd s\notag\\
 &=\int_\R J_t(f,x)\psi(x)m(x)\dd x .
\end{align}
Thus $b_t(f,x)$ is a version of $\E_f[\tau_t\mid X_t=x]$. By the semigroup property, the integral in $z$ in \eqref{eq:bridge} is bounded by $Aq(t,f,x)$, so $b_t\le At$. Moreover, for $0<s<t$ this integral is the $L^2(m)$ inner product of $a\,q(s,f,\cdot)$ and $q(t-s,x,\cdot)$. The rows depend continuously in $L^2(m)$ on both arguments, since the inner product of the rows at $(s,f)$ and $(s',f')$ is $q(s+s',f,f')$. Omitting time intervals of length $\eta<t/2$ at both ends therefore gives a continuous approximation to $b_t$ with error at most $2\eta A$. In particular we can estimate $b_T$ at the specific point $x_*$.

\begin{lemma}\label{lem:sharp}
For every $\alpha\in\R$ and all $t>0$, $f,x\in\R$,
\begin{align}
 q(t,f,x)\exp\left(\alpha(x-f)-\tfrac12\alpha^2 b_t(f,x)\right)
    &\le \sqrt{\frac A{2\pi t}},\label{eq:tiltdrift}\\
 q(t,f,x)&\le \sqrt{\frac A{2\pi t}}\exp\left(-\frac{(x-f)^2}{2At}\right).\label{eq:sharp}
\end{align}
\end{lemma}
\begin{proof}
Add a drift $\alpha$ to the Brownian motion in \eqref{eq:clock} and denote the resulting process by $X^\alpha$. We first show that for $x_1<x_2$,
\begin{equation}
 \Prob_f(x_1<X_t^\alpha\le x_2)
 \le\sqrt{\frac A{2\pi t}}\int_{x_1}^{x_2}m(x)\dd x .
\end{equation}
The important point is that the bound is independent of $\alpha$. To see this, we use Siegmund duality \cite{Siegmund} to express the left-hand side as a difference of probabilities for two diffusions with the \emph{same constant} drift.

Suppose first that $m$ is smooth with bounded derivatives. Set
\begin{equation}
 Z(x)=\int_f^x\sqrt{m(v)}\dd v,\qquad Y(x)=\int_f^x m(v)\dd v .
\end{equation}
In physical time $X^\alpha$ has volatility $1/\sqrt m$ and drift $\alpha/m$. Thus $Z$ is the Lamperti transformation, cf.\ \cite[Theorem~2]{MM}. By It\^o's formula, $Z(X^\alpha)$ has unit volatility and drift
\begin{equation}
 b(Z(x))=\frac{\alpha}{\sqrt{m(x)}}+\frac{m'(x)}{4m(x)^{3/2}} .
\end{equation}
For a fixed Brownian path $W$, let $\xi_s(u)=u+W_s+\int_0^s b(\xi_v(u))\dd v$. Since $b$ is Lipschitz, after subtracting $W$ we have an ordinary differential equation uniquely solvable both forwards and backwards. In particular $\xi_t$ is an increasing bijection. If $\xi_t(u)=w$, then
\begin{equation}
 \xi_{t-s}(u)=w+W_{t-s}-W_t-\int_0^s b(\xi_{t-v}(u))\dd v,\qquad 0\le s\le t .
\end{equation}
Since $(W_{t-s}-W_t)_{0\le s\le t}$ is a Brownian motion, $\xi_t^{-1}(w)$ has the law at time $t$ of the diffusion started at $w$ with unit volatility and drift $-b$.

Pass to the $Y$ coordinate in this last diffusion. Writing $H=Y\circ Z^{-1}$, we have
\begin{align}
 H'(Z(x))&=\sqrt{m(x)},\qquad H''(Z(x))=\frac{m'(x)}{2m(x)},\\
 \left(\tfrac12 H''-bH'\right)(Z(x))
 &=\frac{m'(x)}{4m(x)}
    -\left(\frac{\alpha}{\sqrt{m(x)}}+\frac{m'(x)}{4m(x)^{3/2}}\right)\sqrt{m(x)}
 =-\alpha .
\end{align}
Thus, if $V$ has volatility $\sqrt{m\circ Y^{-1}}$ and drift $-\alpha$, then, since $Z(f)=Y(f)=0$,
\begin{equation}
 \Prob_f(X_t^\alpha\le x)
 =\Prob(\xi_t(0)\le Z(x))
 =\Prob(\xi_t^{-1}(Z(x))\ge0)
 =\Prob_{Y(x)}(V_t\ge0).
\end{equation}

Couple two such diffusions $V^1,V^2$ starting at $Y(x_1),Y(x_2)$ by reflection \cite{LR}. Use opposite Brownian increments until the first meeting time $\theta$ and identical increments thereafter. The two driving processes are Brownian motions by L\'evy's characterization, so uniqueness and continuity give $V^1=V^2$ after $\theta$ and $V^1\le V^2$ at all times. Up to $\theta$, the difference $V^2-V^1$ is a continuous local martingale starting at $d=Y(x_2)-Y(x_1)$, with
\begin{equation}
 \frac{\dint}{\dint s}\langle V^2-V^1\rangle_s
 =\left(\sqrt{m(Y^{-1}(V_s^2))}+\sqrt{m(Y^{-1}(V_s^1))}\right)^2
 \ge\frac4A .
\end{equation}
On $\{\theta>t\}$ its Brownian time by $t$ is at least $4t/A$. Hence, by time change and the reflection principle, with $W$ a standard Brownian motion,
\begin{align}
 \Prob_f(x_1<X_t^\alpha\le x_2)
 &=\Prob(V_t^1<0\le V_t^2)\le\Prob(\theta>t)\notag\\
 &\le\Prob\left(\min_{0\le s\le4t/A}(d+W_s)>0\right)
 =2\Phi\left(\frac{d\sqrt A}{2\sqrt t}\right)-1
 \le d\sqrt{\frac A{2\pi t}},
\end{align}
where we used $\phi\le1/\sqrt{2\pi}$ in the last inequality.

For a general $m$, take mollifications $m_j$ preserving the two bounds. Use the same drifted Brownian motion in all the clocks. If $L_u^x$ is its local time, then
\begin{equation}
 \sup_{u\le At}|\Gamma_u^j-\Gamma_u|
 \le\int_\R \sup_{u\le At}L_u^x\,|m_j(x)-m(x)|\dd x\longrightarrow0
\end{equation}
almost surely by local $L^1$ convergence and continuity and compact spatial support of the local time. The inverse clocks at $t$ differ by at most $A$ times this supremum since the clocks increase at rate at least $1/A$. Thus the time-changed variables converge almost surely. The interval bound gives domination of each approximating law by $\sqrt{A/(2\pi t)}\,m_j(x)\dd x$. Testing against nonnegative continuous functions of compact support proves the same domination in the limit.

Finally, the drift is added in Brownian time. At the bounded stopping time $\tau_t\le At$, the exponential change of measure gives, for $\psi\ge0$ bounded and measurable,
\begin{align}
 \E_f\psi(X_t^\alpha)
 &=\E_f\left[\psi(X_t)\e^{\alpha(X_t-f)-\alpha^2\tau_t/2}\right]\notag\\
 &\ge\int_\R\psi(x)\e^{\alpha(x-f)-\alpha^2 b_t(f,x)/2}q(t,f,x)m(x)\dd x
\end{align}
by Jensen's inequality conditional on $X_t$. Comparing with the domination just proved yields \eqref{eq:tiltdrift} a.e., hence everywhere by continuity. Taking $\alpha=(x-f)/(At)$ and using $b_t\le At$ gives \eqref{eq:sharp}.
\end{proof}

We record a consequence of~\eqref{eq:sharp} for use here and in Section~\ref{sec:instability}. For $0<l\le m\le L$ and $q(s,y)=q_m(s,f,y)$, we have
\begin{equation}\label{eq:heat}
 q(s,y)+\sqrt s\,|q_y(s,y)|+s|q_s(s,y)|
 \le C s^{-1/2}\e^{-c|y-f|^2/s},
\end{equation}
with $c,C>0$ depending only on $l,L$. Indeed, writing $\mathcal A$ for the nonnegative operator of the form~\eqref{eq:energy} on the line, we obtain by the semigroup property and the spectral theorem
\begin{align}
 |q_{ss}(s,y)|
 &=|\langle q_m(s/4,f,\cdot),\mathcal A^2\e^{-s\mathcal A/2}q_m(s/4,y,\cdot)\rangle_{L^2(m)}|\notag\\
 &\le\sup_{\lambda\ge0}(\lambda^2\e^{-s\lambda/2})
 \sqrt{q_m(s/2,f,f)q_m(s/2,y,y)}\lesssim s^{-5/2}.
\end{align}
Here we differentiate the middle factor keeping the two outer times fixed. Put $d=|y-f|$ and take $c=l/8$, so that $q(s,y)\lesssim s^{-1/2}\e^{-4cd^2/s}$ by~\eqref{eq:sharp}. With $h=s\e^{-cd^2/s}\le s$, Taylor's formula gives
\begin{equation}
 |q_s(s,y)|\le\frac{q(s+h,y)+q(s,y)}h+C h s^{-5/2}
 \lesssim s^{-3/2}\e^{-cd^2/s}.
\end{equation}
By~\eqref{eq:heatcolumn}, $q_{yy}=2m q_s$ in distributions. Thus $q_y$ is locally Lipschitz and a difference quotient of length $\sqrt s$ directed away from $f$ gives
\begin{equation}
 |q_y(s,y)|\le Cs^{-1}\e^{-4cd^2/s}+
 L\sqrt{s}\sup_{|z-f|\ge d}|q_s(s,z)|\lesssim s^{-1}\e^{-cd^2/s}.
\end{equation}

\subsubsection{Bounding the conditional time from above}
The right side of~\eqref{eq:stein} divided by $p_t(f,x)$ is the Stein kernel of the law of $X_t$, cf.\ Saumard \cite{Saumard}. For a Gaussian law it is just the variance. Since $J_t(f,x)/p_t(f,x)=a(x)b_t(f,x)$, the following lemma will give the desired upper bound at a point of maximum of $a$.
\begin{lemma}\label{lem:stein}
If $a\le1$, then for every $t>0$,
\begin{equation}\label{eq:stein}
 J_t(f,x)\le \int_x^\infty (z-f)p_t(f,z)\dd z=:S_t(f,x).
\end{equation}
\end{lemma}
\begin{proof}
By the martingale property, $S_t(f,x)=\int_{-\infty}^x(f-z)p_t(f,z)\dd z$. Thus, reflecting about $f$ if necessary, we may assume $x\ge f$. Set $d=x-f$. Denote Laplace transforms in time by hats, write $G$ for the transform of $q$ at $\lambda>0$ and let $k=\sqrt{2\lambda}$. We will write $\wh S-\wh J$ as the transform of a nonnegative measure. An inequality between the transforms for positive $\lambda$ alone would not suffice.

Split the line at $f,x$ and parametrize the two exterior intervals by distance from the nearer endpoint. Write
\begin{equation}
 c_-=f,\quad c_+=x,\quad z_\pm(y)=c_\pm\pm y,\quad
 u_\pm(y)=\frac{G(c_\pm,z_\pm(y))}{G(c_\pm,c_\pm)},\quad r_\pm=-u_\pm'(0).
\end{equation}
Recall that if $z$ lies between $v$ and $w$, then by first hitting $z$,
\begin{equation}
 G(v,w)=\E_v[\e^{-\lambda H_z}]G(z,w)
       =\frac{G(v,z)G(z,w)}{G(z,z)},
\end{equation}
where $H_z$ denotes the hitting time. Indeed, the strong Markov property applied at $H_z$ to payoffs supported strictly beyond $z$ gives the first equality there. Continuity in $w$ extends it to $w=z$, giving $\E_v[\e^{-\lambda H_z}]=G(v,z)/G(z,z)$. In particular, by symmetry, $u_\pm(y)=\E_{z_\pm(y)}[\e^{-\lambda H_{c_\pm}}]$. Since $m\ge1$, the physical hitting time dominates the Brownian hitting time, giving $u_\pm(y)\le\e^{-ky}$. Moreover $u_\pm''=k^2 m(z_\pm)u_\pm$ on $(0,\infty)$. Hence $u_\pm'$ also decays exponentially, by integration from infinity and boundedness of $m$.

For $f\le z\le x$ the first hitting identity gives $G(f,z)G(z,x)/G(f,x)=G(z,z)$. For $z=z_+(y)$ we have $G(f,z)/G(f,x)=u_+(y)$, and for $z=z_-(y)$ we have $G(z,x)/G(f,x)=u_-(y)$. Thus, taking the transform of \eqref{eq:bridge}, we obtain
\begin{align}
 \frac{\wh J(f,x)}{G(f,x)}
 &=\int_\R\frac{G(f,z)G(z,x)}{G(f,x)}\dd z\notag\\
 &=\int_f^x G(z,z)\dd z+
   \sum_\pm\int_0^\infty u_\pm(y)G(c_\pm,z_\pm(y))\dd y .\label{eq:stein2}
\end{align}
On the other hand,
\begin{align}
 \frac{\wh S(f,x)}{G(f,x)}
 &=\int_0^\infty(d+y)m(x+y)u_+(y)\dd y\notag\\
 &=\frac1{k^2}\int_0^\infty(d+y)u_+''(y)\dd y
 =\frac{1+dr_+}{k^2}.
\end{align}

To compare with \eqref{eq:stein2}, we would like to replace each $G$ on the right-hand side there by the Brownian Green function. This gives $d/k$ for the interior interval, leaving $(1+d(r_+-k))/k^2$ to account for on the two rays. We therefore need test functions giving $\e^{-ky}/k$ in the interior of each ray and the terms $1/2$ and $1/2+d(r_+-k)$ at the endpoints. Take
\begin{equation}
 v_\pm(y)=(d_\pm+y/2)\e^{-ky},\qquad d_-=0,\quad d_+=d .
\end{equation}
Indeed, $v_\pm''=k^2v_\pm-k\e^{-ky}$, and integration by parts gives
\begin{align}
 \tfrac12+d_\pm(r_\pm-k)
 &=[u_\pm' v_\pm-u_\pm v_\pm']_0^\infty\notag\\
 &=\int_0^\infty(u_\pm''v_\pm-u_\pm v_\pm'')\dd y\notag\\
 &=k^2\int_0^\infty u_\pm(y)
       \left(\frac{\e^{-ky}}k+(m(z_\pm(y))-1)v_\pm(y)\right)\dd y .
\end{align}
Summing, dividing by $k^2$ and subtracting \eqref{eq:stein2}, we obtain
\begin{align}
 \frac{\wh S(f,x)-\wh J(f,x)}{G(f,x)}
 &=\int_f^x\left(\frac1k-G(z,z)\right)\dd z\notag\\
 &\quad+\sum_\pm\int_0^\infty u_\pm(y)
        \left(\frac{\e^{-ky}}k-G(c_\pm,z_\pm(y))\right)\dd y\notag\\
 &\quad+\sum_\pm\int_0^\infty u_\pm(y)(m(z_\pm(y))-1)v_\pm(y)\dd y .
\end{align}
The differences in the first two lines are transforms of $\phi_t(0)-q(t,z,z)$ and $\phi_t(y)-q(t,c_\pm,z_\pm(y))$, respectively, both nonnegative by \eqref{eq:sharp} since $A\le1$. In the last line $m\ge1$ and $\e^{-ky}$ is the transform of a Brownian hitting time. Recall also that the $u_\pm$ are hitting time transforms. Thus products correspond to convolutions of nonnegative measures, including the final multiplication by $G(f,x)$, and the spatial integrations are justified by Tonelli. Uniqueness of Laplace transforms gives $S_t(f,x)\ge J_t(f,x)$ for a.e. $t$. Both sides are continuous for $t>0$, the former by \eqref{eq:sharp} and boundedness of $m$, the latter by the argument following \eqref{eq:bridge}.
\end{proof}

\subsubsection{Proofs of Theorem~\ref{thm:gauss}\textup{(i)} and Corollary~\ref{cor:weak}}
Return to general $A$ and assume $p_T(f,x)=\phi_T(x-f)$. Take the continuous representative $a(x)=q(T,f,x)/\phi_T(x-f)$. The tail computation at the end of Section~\ref{sec:smooth} used only $p(x)\sim c\exp(-(x-b)^2/(2s^2))$ at the end in question. Here $b=f$ and $s^2=T$, so $x^2O(x)/p_T(f,x)\to T^2$ at both ends. By Proposition~\ref{prop:limit}, $m(x)\to T\sqrt{T^{-2}}=1$, hence $a(x)\to1$.

Suppose $A>1$ and choose $x_*$ such that $a(x_*)=A$. To apply Lemma~\ref{lem:stein}, set $\widetilde X_s=X_{s/A}$. Its variance coefficient is $a/A\le1$ and its speed density is $Am$. Consequently,
\begin{align}
 \widetilde q(s,f,x)&=A^{-1}q(s/A,f,x),\\
 \widetilde J_{AT}(f,x)
 &=\frac1{A^2}\int_0^{AT}\int_\R q(s/A,f,z)q(T-s/A,z,x)\dd z\dd s
 =\frac1A J_T(f,x).
\end{align}
Since $\widetilde X_{AT}=X_T$ and $q(T,f,x_*)=A\phi_T(x_*-f)$, it follows that
\begin{align}
 \phi_T(x_*-f)b_T(f,x_*)
 &=\widetilde J_{AT}(f,x_*)\le\int_{x_*}^\infty(z-f)\phi_T(z-f)\dd z\notag\\
 &=-T\int_{x_*}^\infty\phi_T'(z-f)\dd z=T\phi_T(x_*-f).
\end{align}
On the other hand, taking $\alpha=(x_*-f)/T$ in \eqref{eq:tiltdrift} for the original diffusion, we obtain
\begin{equation}
 \sqrt{\frac A{2\pi T}}
 \ge\frac A{\sqrt{2\pi T}}\exp\left(\tfrac12\alpha^2(T-b_T(f,x_*))\right)
 \ge\frac A{\sqrt{2\pi T}},
\end{equation}
a contradiction, including when $x_*=f$.

Thus $A=1$, and
\begin{equation}
 0=T-\E_f\tau_T=\int_0^T\int_\R(1-a(x))p_s(f,x)\dd x\dd s .
\end{equation}
Since $p_s(f,\cdot)>0$ a.e. for $s>0$, we conclude that $a=1$ a.e. Undoing the change of space gives $a=v/T$ and proves Theorem~\ref{thm:gauss}\textup{(i)}.

\begin{proof}[Proof of Corollary~\ref{cor:weak}]
Write $\mu_j$ for the law at $T$ and $\mu=\mathcal N(f,v)$. For later use, observe that the argument for convergence in $W_1$ below applies to any limiting law with a continuous strictly increasing distribution function and finite first moment. Since the calls are $1$-Lipschitz, convergence is locally uniform. For $\psi\in C_c^\infty(\R)$, this gives
\begin{equation}
 \int_\R\psi\dd\mu_j=\int_\R C_{m_j}(T,K)\psi''(K)\dd K
 \longrightarrow\int_\R\psi\dd\mu .
\end{equation}
Since $\mu$ is a probability measure, $\mu_j\to\mu$ weakly. Moreover, by equality of the means,
\begin{equation}
 \int_\R|x-f|\mu_j(\dd x)=2C_{m_j}(T,f)\longrightarrow\int_\R|x-f|\mu(\dd x).
\end{equation}
To see convergence in $W_1$, couple variables $Y_j,Y$ of laws $\mu_j,\mu$ by applying their quantile functions to the same uniform random variable. Since the limiting distribution function is continuous and strictly increasing, weak convergence gives $Y_j\to Y$ almost surely. Now
\begin{equation}
 0\le |Y_j-f|+|Y-f|-|Y_j-Y|\le2|Y-f|,
\end{equation}
so dominated convergence and the convergence of the first moments give $\E|Y_j-Y|\to0$. By Lemma~\ref{lem:localize} every subsequence of the speeds admits a further subsequence converging locally vaguely on $\R$ to a realization of $\mu$, necessarily $(T/v)\dd x$ by Theorem~\ref{thm:gauss}\textup{(i)}.

We prove uniform convergence of the interval masses for any locally bounded limiting density $m$. Partition a compact interval $J$ containing the endpoints into intervals of length at most $\eta$. Enclose each interval in question in a closed interval with partition endpoints and inscribe an open one, possibly empty. The outer and inner lengths differ by at most $4\eta$. The masses of these finitely many comparison intervals converge, since their boundaries have zero limiting mass. Thus the limsup of the uniform error is at most $4\eta\|m\|_{L^\infty(J)}$, here with $m=T/v$. Let $\eta\downarrow0$. Under common ellipticity bounds, the densities are uniformly bounded in $L^\infty$, so approximation of $L^1$ tests by continuous functions of compact support gives weak-$*$ convergence.
\end{proof}

\subsection{A neighborhood of each Gaussian law}\label{sec:near}
Recall that $R=\Phi^{-1}\circ F$ takes the observed law to the standard Gaussian.

We turn to Theorem~\ref{thm:gauss}\textup{(ii)}. Changing space by $x\mapsto(x-f)/\sqrt v$ and time by $t\mapsto t/T$ reduces us to $f=0$ and $T=v=1$. This replaces $\sigma(x)$ by $\sqrt{T/v}\,\sigma(f+\sqrt v\,x)$ and $R(x)$ by $R(f+\sqrt v\,x)$. For a log volatility $h$ write
\begin{equation}
 S(h)=\log R',\qquad
 B(h,x)=\log\frac{q(1,0,x)}{\phi(R(x))}.
\end{equation}
By \eqref{eq:heatcolumn} we have $\phi(R)R'=\e^{-2h}q(1,0,\cdot)$, whence
\begin{equation}\label{eq:nearidentity}
 S(h)=-2h+B(h,\cdot).
\end{equation}
Since $B(0,\cdot)=0$, a Lipschitz constant strictly less than two for $B$ on a ball about zero would allow us to solve \eqref{eq:nearidentity} there by contraction for small $S$. This would leave open the possibility of a second realization outside the ball. We first exclude this possibility.

\subsubsection{Reduction to a neighborhood of the constant coefficient}
Suppose $\|S_j\|_\infty\to0$ and take arbitrary realizations of the corresponding centered laws. Put $\delta_j=\e^{\|S_j\|_\infty}-1$. The inverse rearrangements $g_j=R_j^{-1}$ satisfy $(1+\delta_j)^{-1}\le g_j'\le1+\delta_j$ a.e., so by Theorem~\ref{thm:range} the speeds have common ellipticity bounds. For a standard Gaussian $Z$, $\E g_j(Z)=0$. Thus
\begin{equation}
 |g_j(0)|=|\E[g_j(0)+Z-g_j(Z)]|\le\delta_j\E|Z|,
 \qquad |g_j(z)-z|\le\delta_j(\E|Z|+|z|).
\end{equation}
It follows that $g_j(Z)\to Z$ in $L^1$ and that $R_j(x)\to x$ locally uniformly, by the common Lipschitz bound on the $R_j$. Hence $p_j=\phi(R_j)R_j'\to\phi$ locally in $L^\infty$. Also, the call prices converge at every strike, so Corollary~\ref{cor:weak} gives local vague convergence of $m_j(x)\dd x$ to Lebesgue measure.

We record a compactness argument used again in Section~\ref{sec:stable}. Suppose that $m_j$ have common ellipticity bounds, $m_j\dd x\to m\dd x$ locally vaguely and the laws at time one from zero converge weakly to that for $m$. By~\eqref{eq:heat}, $q_j(1,0,\cdot)$ are uniformly bounded and equicontinuous. For any locally uniform subsequential limit $Q$ and $\psi\in C_c(\R)$, along this subsequence
\begin{equation}
 \int_\R\psi Qm\dd x=\lim_j\int_\R\psi(x)q_j(1,0,x)m_j(x)\dd x
 =\int_\R\psi(x)q_m(1,0,x)m(x)\dd x.
\end{equation}
The first equality uses the common bound on the masses of $\supp\psi$, the second~\eqref{eq:heatcolumn}. Since $m$ is bounded below, continuity gives $Q=q_m(1,0,\cdot)$ everywhere. Thus the entire sequence converges locally uniformly.

Here $m=1$ and $Q=\phi$. Since $\phi$ is bounded away from zero on compact intervals, $m_j=p_j/q_j(1,0,\cdot)\to1$ locally in $L^\infty$.

For large $x$, division by the heat kernel would require a relative estimate. Instead, we use the joint limit proved in Proposition~\ref{prop:limit}. For $z\ge1$ with $g_j(z)>0$, we have by \eqref{eq:gauss-call}
\begin{align}
 \frac{z^2 O_j(g_j(z))}{\phi(z)}
 &=\int_0^\infty z\big(g_j(z+w/z)-g_j(z)\big)\e^{-w-w^2/(2z^2)}\dd w\notag\\
 &=1+O(\delta_j+z^{-2}).
\end{align}
Indeed, replacing the increment multiplied by $z$ by $w$ costs at most $\delta_j\int_0^\infty w\e^{-w}\dd w$, and dropping $\e^{-w^2/(2z^2)}$ then costs at most $(2z^2)^{-1}\int_0^\infty w^3\e^{-w}\dd w$. Since $g_j(z)/z=1+O(\delta_j)$ for $z\ge1$, we obtain
\begin{equation}
 \frac{p_j(g_j(z))}{g_j(z)^2O_j(g_j(z))}
 =\frac1{g_j'(z)}\left(\frac z{g_j(z)}\right)^2
       \frac{\phi(z)}{z^2O_j(g_j(z))}\longrightarrow1
\end{equation}
essentially as $j,z\to\infty$ jointly. The $g_j$ preserve null sets and $R_j(x)\to\infty$ uniformly in $j$ as $x\to\infty$. Thus Proposition~\ref{prop:limit} gives $m_j(x)\to1$ essentially as $j,x\to\infty$ jointly. Reflection gives the same conclusion on the left. Combining these two bounds with the compact convergence proves
\begin{equation}
 \|h_j\|_\infty=\tfrac12\|\log m_j\|_\infty\longrightarrow0 .
\end{equation}
Thus for each $\delta>0$, taking $\|S\|_\infty$ small enough ensures that \emph{all} realizations satisfy $\|h\|_\infty\le\delta$.

\subsubsection{A uniform analytic estimate}
The two logarithms in $B$ are separately unbounded even for $h=0$. We will invert the Laplace transforms of the heat kernel and of the tail probability on the same contour. The two integrals have the same exponential factor, which we can then cancel before taking a logarithm.

\begin{lemma}\label{lem:analyticB}
There is an absolute $\eta>0$ such that $B(h,x)$ extends to complex $\|h\|_\infty<\eta$, holomorphically on each finite-dimensional slice, with a bound independent of $x$ and of the slice.
\end{lemma}
\begin{proof}
By reflection it suffices to take $x\ge0$. Write $m=\e^{-2h}$, $k=\sqrt{2\lambda}$ with the principal square root, and $\|h\|_\infty<\eta$. All constants below are absolute unless otherwise indicated.

\step{The Laplace transforms}
We first construct the outgoing slope for $k\ne0$, $|\arg k|\le3\pi/8$. Substituting $r=k(1+w)$ in \eqref{eq:slopeF} gives
\begin{equation}
 \pa_z w-2kw=k(1-m+w^2).
\end{equation}
Multiplying by $\e^{-2kz}$ and integrating to infinity suggests solving
\begin{equation}
 w(z)=k\int_z^\infty \e^{-2k(y-z)}(m(y)-1-w(y)^2)\dd y .
\end{equation}
Denote the right-hand side by $\mathcal T w$. It is continuous in $z$ by continuity of translations of the kernel in $L^1$. Since $|k|/(2\re k)\le (2\cos(3\pi/8))^{-1}<2$ and $\|m-1\|_\infty\le3\eta$ for $\eta$ small, we obtain on the closed ball of radius $12\eta$ in the bounded continuous functions
\begin{align}
 \|\mathcal T w\|_\infty&\le 2(3\eta+144\eta^2)\le12\eta,\\
 \|\mathcal T w_1-\mathcal T w_2\|_\infty
 &\le2\|w_1+w_2\|_\infty\|w_1-w_2\|_\infty
 \le48\eta\|w_1-w_2\|_\infty .
\end{align}
Take $48\eta<1/2$. Iteration from zero thus converges uniformly in the parameters. The iterates are holomorphic in $k$ in the open sector and in $h$ on each finite-dimensional slice by local domination in the integral, and hence so is the limit. Differentiating the integral in $z$ gives the equation a.e. In particular,
\begin{equation}
 r=k(1+O(\eta)),\qquad
 \re r\ge(\cos(3\pi/8)-12\eta)|k|\gtrsim|k| .
\end{equation}
Consequently $\exp(-\int_0^z r(\lambda,y)\dd y)$ solves $u''=k^2mu$ and decays at $+\infty$. Reflect the construction to obtain $r_-$, the logarithmic derivative of the solution decaying at $-\infty$, positive for real $h$ and $k>0$.

In this proof and the next subsection write $U(t,x)=\Prob_0(X_t>x)$. For real $h$ and $\re\lambda>0$, let $G=G(\lambda,0,x)$ and $\widehat U=\widehat U(\lambda,x)$ be the Laplace transforms of $q(t,0,x)$ and $U(t,x)$. On each side of zero, $G$ is a multiple of the decaying solution. Indeed $G$ decays by \eqref{eq:sharp}. For any decaying solution $u$, $u''=k^2mu$ tends to zero essentially, so $u'$ tends to zero by comparison with a unit secant. Thus the constant Wronskian of any two such solutions vanishes. Since the jump of $\pa_x G$ there is $-2$, we have
\begin{equation}
 -(r(\lambda,0)+r_-(\lambda,0))G(\lambda,0,0)=-2 .
\end{equation}
Also, integrating the equation to the right of $x$ gives
\begin{equation}
 k^2\widehat U=k^2\int_x^\infty G(\lambda,0,y)m(y)\dd y
 =-\pa_x^+G(\lambda,0,x)=r(\lambda,x)G .
\end{equation}
Thus, writing
\begin{equation}
 D=\frac{2k}{r(\lambda,0)+r_-(\lambda,0)},\qquad
 \rho=\frac{r(\lambda,x)}k,\qquad |D-1|+|\rho-1|\lesssim\eta ,
\end{equation}
we obtain
\begin{equation}\label{eq:neartrans}
 G=\frac Dk\exp\left(-\int_0^x r(\lambda,z)\dd z\right),\qquad
 \widehat U=\frac{r(\lambda,x)}{k^2}G.
\end{equation}
The formulas give holomorphic continuations for complex $h$ as above and $|\arg\lambda|<3\pi/4$, satisfying
\begin{equation}
 |kG|+|k^2\widehat U|\lesssim\e^{-c|k|x}.
\end{equation}

\step{Inversion on a bounded interval}
For $x>0$ the last estimate gives absolute convergence of the inversion integrals on $\re\lambda=1$. For real $h$, Fourier inversion in time applies since both functions are continuous for $t>0$ and integrable against $\e^{-t}\dd t$, by \eqref{eq:sharp}. Deform the line to the rays $\Gamma$ given by $\lambda=1+s\e^{\pm3\pi\ii/4}$, traversing the lower ray towards $1$ and the upper ray away from $1$. Indeed on the connecting arcs of radius $N$ about $1$, $\re\lambda\le1$, $|k|\asymp\sqrt N$, and the two integrals over the arcs are $O(\sqrt N\e^{-cx\sqrt N})$. Thus at time one,
\begin{equation}
 (q,U):=(q(1,0,x),U(1,x))
 =\frac1{2\pi\ii}\int_\Gamma\e^\lambda(G,\widehat U)\dd\lambda .
\end{equation}
On the rays $|k|\asymp\sqrt{1+s}$ and $|\e^\lambda|=\e^{1-s/\sqrt2}$. Hence the integrals extend continuously to $x=0$, where they give the same equality by continuity from the right. They are holomorphic on the indicated slices. At $h=0$ they equal $(\phi(x),1-\Phi(x))$. In fact,
\begin{equation}
 \left|\exp\left(-\int_0^x r(\lambda,z)\dd z\right)-\e^{-kx}\right|
 \lesssim\eta |k|x\e^{-c|k|x}
\end{equation}
by integrating along the segment joining the two exponents. Together with the estimates on $D,\rho$, this gives
\begin{equation}
 |q-\phi(x)|+|U-(1-\Phi(x))|
 \lesssim\eta\int_0^\infty(1+|k|x)\e^{-c|k|x}\e^{-s/\sqrt2}\dd s\lesssim\eta .
\end{equation}
For $0\le x\le L$, take $r_L>0$ so small that, by Taylor's formula, for $|z-x|\le r_L$,
\begin{equation}
 |\Phi(z)-\Phi(x)-\phi(x)(z-x)|\le\tfrac12\phi(L)|z-x|.
\end{equation}
Choose $\eta$ small enough that $|1-U-\Phi(x)|<\phi(L)r_L/2$. Comparing $\Phi(z)-(1-U)$ with $\phi(x)(z-x)$ on the circle $|z-x|=r_L$, Rouch\'e's theorem gives a unique simple root $R$ in the disk, with $|R-x|\le2|1-U-\Phi(x)|/\phi(L)$. The root is holomorphic in the parameters and is real for real $h$ by conjugation. Thus $q/\phi(R)=1+O_L(\eta)$, and the principal logarithm gives the desired extension on this interval.

\step{The common exponential factor for large $x$}
The preceding absolute error estimate is of little use when $\phi(x)$ is small. Put $\lambda=x^2\zeta$ and
\begin{equation}
 P(\zeta)=\zeta-\frac1{x^2}\int_0^x r(x^2\zeta,z)\dd z,\qquad
 P_0(\zeta)=\zeta-\sqrt{2\zeta} .
\end{equation}
Then $\e^\lambda G=(D/k)\e^{x^2P(\zeta)}$ and
\begin{equation}
 |P(\zeta)-P_0(\zeta)|
 \lesssim\frac1{x^2}\int_0^x\eta x|\zeta|^{1/2}\dd z
 =\eta|\zeta|^{1/2}.
\end{equation}
In a fixed small disk about $1/2$ the derivatives through order three differ by $O(\eta)$ by Cauchy's estimate. Since $P_0'(\zeta)=1-(2\zeta)^{-1/2}$ has a simple zero at $1/2$ with $P_0''(1/2)=1$, Rouch\'e's theorem gives a unique simple zero $\zeta_*$ of $P'$ in this disk. It is holomorphic in the parameters, and $|\zeta_*-1/2|\lesssim |P_0'(\zeta_*)|\lesssim\eta$. In particular
\begin{equation}
 P_*:=P(\zeta_*)=-\tfrac12+O(\eta),\qquad P''(\zeta_*)=1+O(\eta).
\end{equation}

Use the vertical line $\zeta=\zeta_*+\ii s$, $s\in\R$. We can return from $\Gamma$ to $\re\lambda=1$ by the same arc bound for complex $h$. On the horizontal segments joining $\re\lambda=1$ to $\re\lambda=x^2\re\zeta_*$ at heights $\pm Nx^2$, we have $|k|\asymp x\sqrt N$ and $\re(\lambda-x^2P_*)\lesssim x^2$ for $x\ge1$ and $N\ge1$. Hence
\begin{equation}
 \int_{\text{segments}}
  |\e^{\lambda-x^2P_*}|\big(|G|+x|\widehat U|\big)|\dd\lambda|
 \lesssim\frac{x}{\sqrt N}\e^{x^2(C-c\sqrt N)}\longrightarrow0
\end{equation}
uniformly for $x\ge1$. We can therefore shift the line of inversion. For $|s|\le s_0$,
\begin{equation}
 P(\zeta)-P_*=-\tfrac12s^2+O(\eta s^2+|s|^3).
\end{equation}
Fix $s_0$ sufficiently small and then $\eta$ small so that the real part is at most $-s^2/4$. For $|s|\ge s_0$, the estimate for $P-P_0$ and boundedness of $P_0'$ in $\re\zeta\ge1/4$ give
\begin{align}
 \re(P(\zeta)-P_*)
 &\le 1-\re\sqrt{1+2\ii s}+C\eta(1+\sqrt{|s|})\notag\\
 &=1-\sqrt{\frac{1+\sqrt{1+4s^2}}2}+C\eta(1+\sqrt{|s|})
 \le-c_{s_0}\sqrt{|s|}.
\end{align}
Indeed, the difference of the outer square root and one, divided by $\sqrt{|s|}$, is positive and continuous on this range and tends to one at infinity. Decrease $\eta$ depending on $s_0$ to absorb the error.

Since $\dd\lambda=\ii x^2\dd s$ and $k=x\sqrt{2\zeta}$, \eqref{eq:neartrans} gives
\begin{equation}
 \e^{-x^2P_*}(q,xU)=\frac{x}{2\pi}\int_\R\e^{x^2(P(\zeta)-P_*)}
    \left(\frac{D}{\sqrt{2\zeta}},\frac{D\rho}{2\zeta}\right)\dd s .
\end{equation}
The two amplitudes are bounded on the line, so the contribution of $|s|\ge s_0$ for $x\ge1$ is bounded by
\begin{equation}
 Cx\int_{s_0}^\infty\e^{-cx^2\sqrt s}\dd s
 =2Cx\int_{\sqrt{s_0}}^\infty u\e^{-cx^2u}\dd u\lesssim\e^{-c'x^2}.
\end{equation}
For $|s|\le s_0$ set $v=xs$. Each amplitude differs from one by $O(\eta+|v|/x)$. The real parts of $x^2(P(\zeta)-P_*)$ and $-v^2/2$ are both at most $-v^2/4$. Interpolating between these exponents, we obtain
\begin{equation}
 \left|\e^{x^2(P(\zeta)-P_*)}-\e^{-v^2/2}\right|
 \lesssim(\eta v^2+|v|^3/x)\e^{-v^2/4}.
\end{equation}
Combining the two ranges and extending the Gaussian integral to all of $\R$ gives
\begin{align}
 \left|\e^{-x^2P_*}(q,xU)-\frac{(1,1)}{\sqrt{2\pi}}\right|
 &\lesssim\e^{-c'x^2}
   +\int_\R\left(\eta(1+v^2)+\frac{|v|+|v|^3}{x}\right)\e^{-v^2/4}\dd v\notag\\
 &\lesssim\eta+x^{-1}.
\end{align}
These bounds also justify holomorphic dependence under the integral on the moving line.

\step{Inverting the Gaussian tail}
We still have to compare $\phi(R)$ with $xU$. Write $b=xU\e^{-x^2P_*}$ and
\begin{equation}
 M(z)=\int_0^\infty\e^{-zt-t^2/2}\dd t,\qquad 1-\Phi(z)=\phi(z)M(z).
\end{equation}
The identity follows by translation for real $z$ and then by analyticity. Write $R=xw$. On $|w-1|\le1/4$, changing variables $u=xt$ gives
\begin{align}
 \left|xM(xw)-\frac1w\right|
 &\le\int_0^\infty\e^{-3u/4}\left(1-\e^{-u^2/(2x^2)}\right)\dd u
 \le\frac1{2x^2}\int_0^\infty u^2\e^{-3u/4}\dd u .
\end{align}
Since $|1/w-1|\le1/3$ there and $\sqrt{2\pi}\,b=1+O(\eta+x^{-1})$, by taking $x$ large enough and $\eta$ small we obtain
\begin{equation}
 \left|\frac{xM(xw)}{\sqrt{2\pi}\,b}-1\right|\le\frac12 .
\end{equation}
Consequently we can use the bounded principal logarithm and solve
\begin{equation}
 \frac{w^2}2+P_*-\frac1{x^2}\log\frac{xM(xw)}{\sqrt{2\pi}\,b}=0 .
\end{equation}
Indeed the left side differs from $(w^2-1)/2$ by $O(\eta+x^{-2})$, whereas $|(w^2-1)/2|\ge7/32$ on $|w-1|=1/4$. Rouch\'e's theorem again gives a unique simple root in the disk, holomorphic in the parameters. For real $h$, conjugation fixes $\zeta_*$ by uniqueness, so $P_*$ is real and the same argument gives $w$ real. Exponentiating yields
\begin{equation}
 1-\Phi(xw)=\phi(xw)M(xw)=\frac b x\e^{x^2P_*}=U.
\end{equation}
Thus $R=xw$ for real $h$, and the desired extension is
\begin{equation}
 B(h,x)=\log\left(\frac{q}{xU}\,xM(xw)\right).
\end{equation}
Here $q/(xU)=1+O(\eta+x^{-1})$ by cancellation of the common exponential factor. The argument of the logarithm therefore remains within $1/2$ of one after increasing the absolute lower threshold for $x$ and decreasing $\eta$. Fix this threshold and choose $\eta$ small enough to cover the remaining bounded interval as well.
\end{proof}

\subsubsection{The derivative at the Gaussian law}
In linearizing the price about a constant volatility, Bouchouev, Isakov and Valdivia \cite[Lemma~2.1 and Corollary~2.2]{BIV} obtain a kernel depending on $|y|+|x-y|$ and differentiate twice in the space variable to get a Fredholm equation. The same sum of distances arises here from the product of two Brownian resolvents. The variation of the rearrangement cancels the contribution from the interval between $0$ and $x$, leaving a probability kernel in~\eqref{eq:average}.

Let $g$ be real and bounded, and denote by a dot the derivative at $h=0$ in direction $g$. For $x\ge0$, write $L=|y|+|x-y|$. Differentiating the Green function equation in distributions gives
\begin{equation}
 \left(-\tfrac12\pa_{xx}+\lambda\right)\dot G(\lambda,0,\cdot)
 =2\lambda g\,G_0(\lambda,0,\cdot),
 \qquad G_0(\lambda,y,x)=\frac{\e^{-k|x-y|}}k .
\end{equation}
Indeed, the derivative of $\lambda\e^{-2h}$ is $-2\lambda g$, and the pole is fixed. Differentiation is justified by \eqref{eq:neartrans} on the right and its reflection on the left, which by Cauchy's estimate also give exponential decay of $\dot G$ at either infinity. Inverting the free operator and using $2\lambda=k^2$, we obtain
\begin{align}
 \dot G(\lambda,0,x)
 &=2\lambda\int_\R\frac{\e^{-k|y|}}k\,g(y)
                \frac{\e^{-k|x-y|}}k\dd y=\int_\R\e^{-kL}g(y)\dd y,\\
 \dot{\widehat U}(\lambda,x)
 &=-\frac1{k^2}\pa_x\dot G(\lambda,0,x)
 =\int_\R\sgn(x-y)\frac{\e^{-kL}}k g(y)\dd y .
\end{align}
Here $\dot G$ has no derivative jump at zero. The formulas hold on the rays $\Gamma$ of Lemma~\ref{lem:analyticB} by continuation. We may differentiate the ray integrals by the uniform bounds in that proof. Also,
\begin{equation}
 \int_\R\e^{-c|k|L}\dd y
 \le\int_\R\e^{-c|k||y|}\dd y=\frac2{c|k|},
\end{equation}
so the factor $\e^{\re\lambda}$ on $\Gamma$ allows us to invert inside the $y$ integrals. At time one the inverse transforms of $\e^{-kL}/k$ and $\e^{-kL}$ are $\phi(L)$ and $-\phi'(L)=L\phi(L)$ for $L>0$, by differentiation in $L$. The exceptional set $L=0$ is null in $y$. Since $\Phi(R)=1-U$ and $R=x$ at $h=0$, it follows that
\begin{align}
 \dot B(0,x)
 &=\frac{\dot q}{\phi(x)}-\frac{\phi'(x)}{\phi(x)}\dot R
 =\frac{\dot q-x\dot U}{\phi(x)}\notag\\
 &=\frac1{\phi(x)}\left(\int_\R L\phi(L)g(y)\dd y
            -x\int_\R\sgn(x-y)\phi(L)g(y)\dd y\right).
\end{align}
In particular,
\begin{equation}\label{eq:average}
 \dot B(0,x)=\int_\R
 \big(L-x\sgn(x-y)\big)\frac{\phi(L)}{\phi(x)}g(y)\dd y .
\end{equation}
On $0<y<x$ we have $L=x$, so the two terms cancel. On $y<0$ we have $L=x-2y$, and on $y>x$ we have $L=2y-x$. Thus the remaining kernel is nonnegative, of integral
\begin{equation}
 \frac1{2\phi(x)}\left(\int_x^\infty(L-x)\phi(L)\dd L+
                \int_x^\infty(L+x)\phi(L)\dd L\right)
 =\frac1{\phi(x)}\int_x^\infty L\phi(L)\dd L=1.
\end{equation}
Reflection handles $x<0$. Hence $\sup_x|\dot B(0,x)|\le\|g\|_\infty$, also for complex $g$ by complex linearity and positivity of the kernel.

Let $\eta$ be as in Lemma~\ref{lem:analyticB}. If $\|h\|_\infty\le\eta/4$ and $u,v$ have norm one, apply Cauchy's formula to $B(h+zu+wv,x)$ on $|z|=|w|=\eta/4$. We obtain
\begin{equation}
 |\pa_u\pa_v B(h,x)|\le\frac{16}{\eta^2}
    \sup_{\|\widetilde h\|_\infty<\eta,\,y\in\R}|B(\widetilde h,y)|=:C .
\end{equation}
Integrating from $0$ to $h$ gives
\begin{align}
 |\pa_g B(h,x)-\pa_g B(0,x)|
 &\le\int_0^1|\pa_h\pa_g B(th,x)|\dd t
 \le C\|h\|_\infty\|g\|_\infty .
\end{align}
Consequently, if $\|h_i\|_\infty\le\delta\le\eta/4$, integrating on the segment between them gives
\begin{equation}
 \|B(h_1,\cdot)-B(h_2,\cdot)\|_\infty
 \le(1+C\delta)\|h_1-h_2\|_\infty .
\end{equation}
By \eqref{eq:nearidentity} we conclude for real $h_i$ that
\begin{align}
 (1-C\delta)\|h_1-h_2\|_\infty
 &\le 2\|h_1-h_2\|_\infty-\|B(h_1,\cdot)-B(h_2,\cdot)\|_\infty\nonumber\\
 &\le\|S(h_1)-S(h_2)\|_\infty
 \le(3+C\delta)\|h_1-h_2\|_\infty .\label{eq:forwardnear}
\end{align}
Fix $\delta>0$ with $\delta\le\eta/4$ and $C\delta\le\eps/(1+\eps)$. By the reduction at the beginning of the proof there is $r_0>0$ such that $\|S\|_\infty\le r_0$ implies $\|h\|_\infty\le\delta$ for every realization. Existence follows from Section~\ref{sec:existence}, and the lower bound now gives uniqueness and \eqref{eq:neargoal} since $(1-C\delta)^{-1}\le1+\eps$. For constant $h$, $R(x)=\e^{-h}x$ and $S(h)=-h$. Taking two distinct constants arbitrarily close to zero proves optimality.

\subsubsection{Reconstruction and analytic dependence}
First observe that every real $S\in L^\infty$ prescribes a unique centered law in the bi-Lipschitz class. Indeed put $R_0(x)=\int_0^x\e^{S(y)}\dd y$. The possible rearrangements are $R_0+c$ and the corresponding laws are those of $R_0^{-1}(Z-c)$. If $c_2>c_1$, the bounds on the derivative of $R_0^{-1}$ give
\begin{equation}
 \e^{-\|S\|_\infty}(c_2-c_1)
 \le \E R_0^{-1}(Z-c_1)-\E R_0^{-1}(Z-c_2)
 \le \e^{\|S\|_\infty}(c_2-c_1).
\end{equation}
Hence the mean is continuous and strictly decreasing from $+\infty$ to $-\infty$ as $c$ increases, proving the assertion.

For $S$ real or complex, set
\begin{equation}
 \mathcal T_S h=\tfrac12(B(h,\cdot)-S),\qquad
 \kappa=\frac{1+C\delta}2<1,\qquad r=\min\{r_0,(1-C\delta)\delta\}.
\end{equation}
Since $B(0,\cdot)=0$, for $\|S\|_\infty\le r$ and $\|h_i\|_\infty\le\delta$ we have
\begin{align}
 \|\mathcal T_S h_1\|_\infty
 &\le\kappa\delta+\tfrac12(1-C\delta)\delta=\delta,\\
 \|\mathcal T_S h_1-\mathcal T_S h_2\|_\infty
 &\le\kappa\|h_1-h_2\|_\infty .
\end{align}
Thus the iterates defined by $h_0=0$, $h_{n+1}=\mathcal T_S h_n$ converge uniformly in the data to the unique fixed point in this ball. Indeed, for $l\ge1$,
\begin{equation}
 \|h_{n+l}-h_n\|_\infty
 \le\sum_{j=n}^{n+l-1}\kappa^j\|h_1-h_0\|_\infty
 \le\frac{\kappa^n}{2(1-\kappa)}\|S\|_\infty .
\end{equation}
For real $S$ this fixed point is real and by \eqref{eq:nearidentity} its diffusion has the prescribed logarithmic derivative. The mean condition therefore identifies its law.

To see analyticity, we first pass from Lemma~\ref{lem:analyticB} to holomorphy of $h\mapsto B(h,\cdot)$ with values in complex $L^\infty$. Fix $h_*$ and $s>0$ with $\|h_*\|_\infty+s<\eta$. Denote by $P_n(g,x)$ the coefficient of $z^n$ in $B(h_*+zg,x)$. For fixed $h$, the integral formulas in the lemma depend continuously on $x$ on each of the intervals used there. The simple roots also depend continuously on $x$ by uniqueness and Rouch\'e's theorem. Hence $B(h,\cdot)$ is measurable. For $g\ne0$, Cauchy's formula on $|z|=s/\|g\|_\infty$ gives measurability of the coefficients and the bound
\begin{equation}
 \|P_n(g,\cdot)\|_\infty\le C_0(\|g\|_\infty/s)^n,\qquad
 C_0=\sup_{\|h\|_\infty<\eta,\,x\in\R}|B(h,x)|.
\end{equation}
On each finite-dimensional subspace $P_n$ is a homogeneous polynomial of degree $n$ by the Taylor expansion there. For $n\ge1$ its polarization
\begin{equation}
 \frac1{2^n n!}\sum_{\epsilon_j=\pm1}
       \left(\prod_{j=1}^n\epsilon_j\right)
       P_n\left(\sum_{j=1}^n\epsilon_j g_j,\cdot\right)
\end{equation}
is therefore multilinear on the whole space, since any finite set of directions lies in such a subspace. On unit vectors its norm is at most $C_0 n^n/(n!s^n)$. Hence $P_n$ is a continuous polynomial, and the coefficient bound gives convergence of $\sum_n P_n(g,\cdot)$ to $B(h_*+g,\cdot)$ in $L^\infty$ for $\|g\|_\infty<s$.

Each iterate is now holomorphic in $S$ on $\|S\|_\infty<r$. The uniform convergence allows passage to the limit in the Cauchy formula on every finite-dimensional slice, and the same power series argument gives holomorphy of the limit. Restricting to real data and taking the radius in Theorem~\ref{thm:gauss}\textup{(ii)} to be $r/2$ gives analyticity also at the boundary of the stated neighborhood. Finally, undoing the normalization adds constants and composes the two logarithms with the same affine change of variable. This preserves the norms of differences and real analyticity.

\subsection{Small total variation of the log volatility}\label{sec:stable}
Theorem~\ref{thm:gauss}\textup{(ii)} requires no variation bound on the volatility. Under a variation bound we obtain an explicit constant without assuming that the two laws are close to the same Gaussian. As in Section~\ref{sec:near}, $R_i=\Phi^{-1}\circ F_i$ takes the law at time $T$ to a standard Gaussian.
\begin{theorem}\label{thm:bv}
Let $\sigma_1,\sigma_2$ be uniformly elliptic and suppose $\TV_\R(\log\sigma_i)\le1/5$ for $i=1,2$. Then
\begin{equation}\label{eq:bvgoal}
 \|\log\sigma_2-\log\sigma_1\|_{L^\infty}
 \le 5\|\log R_2'-\log R_1'\|_{L^\infty}.
\end{equation}
\end{theorem}
The variation is the total mass of the absolute value of the distributional derivative. In particular, the coefficients can have jumps. The hypothesis is on each volatility individually and does not require either a known value or closeness to a specified constant. We make no claim of optimality for the numerical constants.

We prove Theorem~\ref{thm:bv}. Translating by $-f$ and replacing $\sigma(x)$ by $\sqrt T\,\sigma(f+x)$, we may assume that $f=0$ and $T=1$. Indeed, the additive constant $\log\sqrt T$ cancels in the difference of the log volatilities and $R_i$ is simply translated in its argument. We write $k=\log\sigma$, $R=\Phi^{-1}\circ F$ and $S=\log R'$. By~\eqref{eq:nearidentity},
\begin{equation}
 S(x)+2k(x)=\log q(1,0,x)-\log\phi(R(x)).
\end{equation}
We will show that
\begin{equation}\label{eq:almost}
 \|2(k_2-k_1)+S_2-S_1\|_\infty\le\frac95\|k_2-k_1\|_\infty.
\end{equation}
Here we need the constant on the right to be strictly less than two. Even for constant volatilities, the derivatives with respect to $k$ of the two logarithms grow quadratically in $x$. Indeed, in this case $R(x)=\e^{-k}x$ and $q(1,0,x)=\e^k\phi(R(x))$, so
\begin{equation}
 \pa_k\log q(1,0,x)=1+\e^{-2k}x^2,\qquad
 \pa_k\log\phi(R(x))=\e^{-2k}x^2 .
\end{equation}
We will obtain a formula for the derivative of their difference in which we can still exploit this cancellation when $k$ has small variation.

\subsubsection{An expansion of the transition density}
We first assume that $k$ is smooth and bounded with bounded derivatives. We again use the Lamperti transformation. Let
\begin{equation}
 z=z(x)=\int_0^x\frac{\dd w}{\sigma(w)},\qquad x=x(z),\qquad
 \beta(z)=-\tfrac12\sigma'(x(z)).
\end{equation}
Since $z'\sigma=1$ and $z''\sigma^2=-\sigma'$, It\^o's formula gives $\dint z(X_t)=\dint W_t+\beta(z(X_t))\dd t$. The advantage of this change of variables is that
\begin{equation}
 \int_\R|\beta(z)|\dd z
 =\frac12\int_\R\frac{|\sigma'(x)|}{\sigma(x)}\dd x
 =\frac12\TV_\R(k)\le r,\qquad r=\frac1{10}.
\end{equation}
We will expand the transition density of $z(X_t)$ in powers of the drift. Each additional factor of $\beta$ will be integrated in its own variable, giving a factor of at most $r$.

Consider a path $u_0=a,u_1,\ldots,u_j,u_{j+1}=b$ of length $A$, and denote by $e_i$ the sign of its $i$th increment, starting with $i=0$. Thus
\begin{equation}
 A=\sum_{i=0}^j|u_{i+1}-u_i|,\qquad e_i=\sgn(u_{i+1}-u_i),\qquad e=e_j .
\end{equation}
We integrate the interior positions over $\R^j$ with the signed weight
\begin{equation}
 \dint W=\prod_{i=1}^j e_i\beta(u_i)\dd u_i .
\end{equation}
In particular, the sign at each interior vertex is that of the \emph{outgoing} increment. The sum below is over $j\ge0$, with weight one for the direct path. We claim that the transition density in the $z$ coordinate is
\begin{equation}\label{eq:turn}
 Q_t(a,b)=\sum\int\phi_t(A)\dd W .
\end{equation}
Equivalently, since $m(x(b))x'(b)=1/\sigma(x(b))$, we have
\begin{equation}\label{eq:physical}
 q(t,x(a),x(b))=\sigma(x(b))\,Q_t(a,b).
\end{equation}

To prove~\eqref{eq:turn}, let $\kappa=\sqrt{2\lambda}$. The free resolvent $R_0=(\lambda-\pa^2/2)^{-1}$ has kernel $\e^{-\kappa|a-b|}/\kappa$. Differentiating off the diagonal, or weakly on the line, gives
\begin{equation}
 \pa_a R_0(a,b)=\sgn(b-a)\e^{-\kappa|a-b|},\qquad
 \|\beta\pa R_0\|_{\infty\to\infty}\le\frac{2\|\beta\|_\infty}{\kappa}.
\end{equation}
For $\lambda$ sufficiently large the last bound is less than one. Given $v\in C_c(\R)$, we therefore have
\begin{equation}
 (\lambda-\pa^2/2-\beta\pa)R_0\sum_{j\ge0}(\beta\pa R_0)^jv
 =(\Id-\beta\pa R_0)\sum_{j\ge0}(\beta\pa R_0)^jv=v .
\end{equation}
The series to which we apply $R_0$ converges uniformly to a bounded continuous function. Hence the solution is bounded and $C^2$ with bounded derivatives. Applying It\^o's formula to this solution along the diffusion with drift $\beta$, with discount $\e^{-\lambda t}$, identifies it with the resolvent applied to $v$.

At order $j$, the kernel of this expansion is
\begin{align}
 [R_0(\beta\pa R_0)^j](a,b)
 &=\int_{\R^j}\frac{\e^{-\kappa|a-u_1|}}\kappa
       \prod_{i=1}^j e_i\beta(u_i)\e^{-\kappa|u_{i+1}-u_i|}\dd u_i\notag\\
 &=\int_{\R^j}\frac{\e^{-\kappa A}}\kappa\dd W
 =\int_0^\infty \e^{-\lambda t}\int_{\R^j}\phi_t(A)\dd W\dd t .
\end{align}
In the last equality we used the free resolvent formula. Since $A\ge|b-a|$,
\begin{equation}
 \int_{\R^j}\phi_t(A)|\dint W|
 \le\phi_t(b-a)\|\beta\|_1^j\le\phi_t(b-a)r^j .
\end{equation}
This bound justifies the exchanges of integrals and sums, also after integration against $v(b)\dd b$. By dominated convergence the series is continuous in $(t,a,b)$ for $t>0$, as coincidences of an interior vertex with an endpoint form a null set. Uniqueness of Laplace transforms, first against $v$ and then using continuity of the densities, proves~\eqref{eq:turn}.

\subsubsection{A formula for the tail}
Write $\phi=\phi_1$, $I(u)=1-\Phi(u)$, $M(u)=I(u)/\phi(u)$, $H(u)=uM(u)$ and $G(z)=R(x(z))$. We take $z>0$. Indeed, replacing $\sigma(x)$ by $\sigma(-x)$ replaces $R(x)$ by $-R(-x)$ and $S(x)$ by $S(-x)$. For paths from $0$ to $z$, put
\begin{equation}
 \dint w=\frac{\phi(A)}{\phi(z)}\dd W,\qquad
 E=\sum\int\dd w,\qquad E_1=\sum\int e\dd w,\qquad
 P=\sum\int e M(A)\dd w .
\end{equation}
The direct path contributes one to $E$, $E_1$ and $P/M(z)$. Since $A\ge z$ and $M(u)=\int_0^\infty\e^{-us-s^2/2}\dd s$ is decreasing, the other terms give
\begin{equation}\label{eq:eps}
 |E-1|,\ |E_1-1|,\ |P/M(z)-1|\le\sum_{j\ge1}r^j=\frac r{1-r}=:\eps=\frac19 .
\end{equation}
We claim that
\begin{equation}\label{eq:both}
 \phi(G)G'=\phi(z)E,\qquad I(G)=\phi(z)P .
\end{equation}
Indeed, $\Phi(G(z))=F(x(z))$ is the distribution function of $z(X_1)$, so its derivative is $Q_1(0,z)=\phi(z)E$ by~\eqref{eq:turn}. For the second identity we have
\begin{equation}
 \pa_z(\phi(z)P)
 =\pa_z\sum\int eI(A)\dd W
 =-\sum\int e^2\phi(A)\dd W
 =-\phi(z)E .
\end{equation}
Indeed, for $j\ge1$ the only factor of $e\dd W$ involving $z$ is $\sgn(z-u_j)^2$, which equals one a.e. For $j=0$ we have $e=1$. Thus the derivative acts only on $I(A)$, with $\pa_z A=e$ a.e. This computation holds in distributions since $I(A)$ is Lipschitz in $z$ and the absolute integrals of the derivatives are bounded by $\phi(z)r^j$ at order $j$. Both $\phi(z)P$ and $I(G)$ tend to zero as $z\to\infty$, the former by~\eqref{eq:eps}. This proves~\eqref{eq:both}.

In particular, writing $q_*=GG'$ and $U=P/M(z)$, we obtain
\begin{equation}\label{eq:logtail}
 q_*=\frac{GM(G)E}{P}=\frac{H(G)E}{P},\qquad
 \frac{I(G)}{I(z)}=U,\qquad |\log U|\le-\log(1-\eps)<1/8 .
\end{equation}
Indeed, $G'=\phi(z)E/\phi(G)=M(G)E/P$ and $-\log(1-\eps)=\log(1+1/8)$.

\subsubsection{Differentiation with respect to the coefficient}
Let $g$ be smooth and bounded with bounded derivatives and finite total variation. A dot denotes the derivative along $k+ug$ at $u=0$, taken at \emph{fixed physical position} $x$. Differentiating the drift in~\eqref{eq:turn} would introduce a derivative of $g$, whereas we want an estimate in terms of $\|g\|_\infty$ alone. We differentiate the equation for the call price before changing coordinates.

To state the resulting formula, we insert one additional vertex $y$ in any of the $j+1$ slots of a path from $0$ to $z$. We call $y$ the marked vertex and integrate it against Lebesgue measure. It contributes no factor to $\dint W$. Each unmarked interior vertex still contributes $\beta(u_i)$ times the sign of its outgoing increment, now in the enlarged path. Both $A$ and the final sign $e$ refer to this enlarged path. With $\sum^*$ denoting the sum over $j$ and the slots, we claim that
\begin{equation}\label{eq:marked}
 \dot S(x)+2g(x)=\frac1E\sum\nolimits^*\int
   g(x(y))(A-q_*e)\frac{\phi(A)}{\phi(z)}\dd y\dd W .
\end{equation}

Let $C_u$ and $\cP_t^{(u)}$ denote the call price and semigroup for the log volatility $k+ug$. By~\eqref{eq:heatcolumn} and~\eqref{eq:occupation}, $\sigma^2\pa_x^2 C=2\pa_t C=q(t,0,x)$. Subtracting the equations for $C_u$ and $C$ gives
\begin{equation}
 \left(\pa_t-\frac{\sigma^2\e^{2ug}}2\pa_x^2\right)\frac{C_u-C}u
 =\frac{\e^{2ug}-1}{2u}\,q(t,0,\cdot).
\end{equation}
As the initial payoffs agree, Duhamel's formula yields
\begin{equation}
 \frac{C_u(t,x)-C(t,x)}u
 =\int_0^t\cP_{t-s}^{(u)}\left(\frac{\e^{2ug}-1}{2u}\,q(s,0,\cdot)\right)(x)\dd s .
\end{equation}
Indeed, we first apply It\^o's formula to the difference quotient at remaining time $t-v$ along the perturbed diffusion started from $x$, up to $v=t-\tau$. For fixed $u\ne0$ the spatial derivative is bounded by $2/|u|$ since each call is Lipschitz in the strike with constant one. By~\eqref{eq:occupation} and~\eqref{eq:sharp} the term at $v=t-\tau$ tends to zero uniformly in the strike, since
\begin{equation}
 \frac{\|C_u(\tau,\cdot)-C(\tau,\cdot)\|_\infty}{|u|}
 \le\frac1{2|u|}\int_0^\tau
     \big(\|q_u(s,0,\cdot)\|_\infty+\|q(s,0,\cdot)\|_\infty\big)\dd s
 \lesssim\frac{\sqrt{\tau}}{|u|} .
\end{equation}
Here $q_u$ is the heat kernel relative to the perturbed speed. The same heat kernel bound gives an integrable majorant $Cs^{-1/2}$ for the integrand in Duhamel's formula, uniformly for $|u|\le1$. For fixed $s>0$ the function inside the semigroup converges uniformly to the bounded continuous function $gq(s,0,\cdot)$. The speeds converge uniformly as $u\to0$ and have a common positive lower bound, so on the same Brownian path in~\eqref{eq:clock} the clocks and their inverses converge locally uniformly. Dominated convergence therefore gives the first equality in
\begin{align}
 \dot C(t,x)
 &=\int_0^t\int_\R q(t-s,x,w)q(s,0,w)g(w)m(w)\dd w\dd s\notag\\
 &=\sigma(x)\sum\nolimits^*\int
       g(x(y)) I(A/\sqrt t)\dd y\dd W .\label{eq:duhamel}
\end{align}

For the second equality, we set $w=x(y)$ and use the symmetry of $q$ to orient the two paths from $0$ to $y$ and from $y$ to $z$. By~\eqref{eq:physical},
\begin{align}
 q(t-s,x,w)q(s,0,w)m(w)\dd w
 &=\sigma(x)Q_{t-s}(y,z)\,\sigma(w)Q_s(0,y)\frac{\dd y}{\sigma(w)}\notag\\
 &=\sigma(x)Q_s(0,y)Q_{t-s}(y,z)\dd y .
\end{align}
A path from $0$ to $y$ followed by one from $y$ to $z$ gives precisely a marked path, with slot determined by the number of interior vertices of the first path. If their lengths are $A_1,A_2$, then
\begin{equation}
 \int_0^t\phi_s(A_1)\phi_{t-s}(A_2)\dd s
 =\int_{A_1+A_2}^\infty\phi_t(v)\dd v
 =I\left(\frac{A_1+A_2}{\sqrt t}\right).
\end{equation}
Indeed, the Laplace transforms of the first two expressions are respectively
\begin{equation}
 \frac{\e^{-\kappa A_1}}\kappa\frac{\e^{-\kappa A_2}}\kappa
 =\int_{A_1+A_2}^\infty\frac{\e^{-\kappa v}}\kappa\dd v .
\end{equation}
Both expressions are continuous for $t>0$, as is seen for the first by rescaling $s$ by $t$. Since $A=A_1+A_2\ge |y|+|z-y|$, the absolute integrals at order $j$ after removing $\sigma(x)$ sum to at most
\begin{equation}
 (j+1)r^j\|g\|_\infty\int_\R I(|y|/\sqrt t)\dd y
 =2\sqrt t\,(j+1)r^j\|g\|_\infty\int_0^\infty v\phi(v)\dd v .
\end{equation}
This justifies the expansion and the integrations in~\eqref{eq:duhamel}.

To differentiate~\eqref{eq:duhamel} in space, let us denote the sum after the factor $\sigma(x)$ by $J(t,z)$. Thus
\begin{equation}
 \dot C(t,x(z))=\sigma(x(z))J(t,z),\qquad
 J(t,z)=\sum\nolimits^*\int g(x(y))I(A/\sqrt t)\dd y\dd W .
\end{equation}
The dot still denotes variation at fixed $x$. Since $2\pa_t I(A/\sqrt t)=At^{-3/2}\phi(A/\sqrt t)$, we have
\begin{equation}
 2\pa_t\dot C(1,x(z))
 =\sigma(x(z))\sum\nolimits^*\int g(x(y))A\phi(A)\dd y\dd W .
\end{equation}

For the space derivative, recall that $\pa_z A=e$ a.e. There is a second contribution if the last interior vertex $u_j$ is unmarked. The factor $\sgn(z-u_j)$ in the weight then has distributional derivative $2\delta_{u_j}$ in $z$. Integrating in $u_j$ sets $u_j=z$ and gives $2\beta(z)$. Deleting this last vertex leaves the length unchanged and gives precisely the weight of the shorter marked path. Conversely, appending that vertex recovers each such term once. If the last vertex is marked there is no final sign in the weight. Consequently,
\begin{equation}
 \pa_z J(1,z)
 =-\sum\nolimits^*\int g(x(y))e\phi(A)\dd y\dd W+2\beta(z)J(1,z).
\end{equation}
As $x'(z)=\sigma(x(z))$ and $\sigma'(x(z))=-2\beta(z)$, we conclude that
\begin{align}
 \pa_x\dot C(1,x(z))
 &=\frac1{\sigma(x(z))}\pa_z\big(\sigma(x(z))J(1,z)\big)\notag\\
 &=-2\beta(z)J(1,z)+2\beta(z)J(1,z)
     -\sum\nolimits^*\int g(x(y))e\phi(A)\dd y\dd W\notag\\
 &=-\sum\nolimits^*\int g(x(y))e\phi(A)\dd y\dd W .
\end{align}

We justify these differentiations, including the interchange of the coefficient derivative with the two derivatives of $C$. At time one, the absolute contribution to $\pa_z J$ at order $j$ from differentiating $I(A)$ is bounded by
\begin{equation}
 (j+1)r^j\|g\|_\infty\int_\R\phi(|y|+|z-y|)\dd y
 \le (j+1)r^j\|g\|_\infty .
\end{equation}
There are $j$ slots in which the last interior vertex is unmarked. For these, the contribution from differentiating the sign is bounded for $j\ge1$ by
\begin{equation}
 2|\beta(z)|j r^{j-1}\|g\|_\infty\int_\R I(|y|)\dd y
 =4|\beta(z)|j r^{j-1}\|g\|_\infty\int_0^\infty v\phi(v)\dd v .
\end{equation}
Both bounds are summable. On a compact time interval in $(0,\infty)$, the factors $I(A/\sqrt t)$, $t^{-1/2}\phi(A/\sqrt t)$ and $At^{-3/2}\phi(A/\sqrt t)$ are bounded by $C\e^{-cA^2}\le C\e^{-cy^2}$. Thus we have the same summability locally uniformly in $t$, also for the time derivative.

Along $k+ug$, the $L^1$ norm of the drift is bounded by $r+|u|\TV_\R(g)/2$. We restrict $u$ to a neighborhood of zero on which this is at most some $\rho<1$. The bounds for $J$ and its derivatives hold with $r$ replaced by $\rho$, and the drifts are uniformly bounded there. At each fixed order the integrals are continuous in $(u,t,x)$ by dominated convergence. Indeed, the change of coordinates and its inverse depend continuously on $u$ by uniform ellipticity, the signs are locally constant away from coincident vertices and $A$ dominates the largest absolute value of the vertices, also after deletion. Thus the Gaussian bound is integrable in all the remaining variables at that order. It follows that the distributional derivatives computed above are continuous. Writing $\dot C_v$ for the variation at $k+vg$, we may therefore differentiate
\begin{equation}
 C_u(t,x)-C(t,x)=\int_0^u\dot C_v(t,x)\dd v
\end{equation}
in $t$ or $x$ under the integral. Dividing by $u$ and letting $u\to0$ proves the asserted interchange.

Finally, $F(x)=1+\pa_x C(1,x)$ gives $\phi(R)\dot R=\pa_x\dot C(1,x)$. By~\eqref{eq:turn}, \eqref{eq:physical} and~\eqref{eq:both}, $q(1,0,x)=\sigma(x)\phi(z)E$ and $\phi(G)G'=\phi(z)E$. Recalling that $G(z)=R(x(z))$, we obtain
\begin{align}
 \dot S(x)+2g(x)
 &=\frac{2\pa_t\dot C(1,x)}{q(1,0,x)}
     +\frac{G(z)}{\phi(G(z))}\pa_x\dot C(1,x)\notag\\
 &=\frac1{\phi(z)E}\sum\nolimits^*\int
      g(x(y))\big(A-G(z)G'(z)e\big)\phi(A)\dd y\dd W ,
\end{align}
which is~\eqref{eq:marked}.

\subsubsection{An estimate uniform in the observation point}
Suppose that $\|g\|_\infty\le1$. When $k$ is constant, the only path before insertion is the direct path and $q_*=z$. Thus for $0<y<z$ the factor $A-q_*e$ in~\eqref{eq:marked} vanishes. Estimating the two summands separately would give a bound of $2z^2$ on this interval alone. When the drift is nonzero, every path still crosses each point of $(0,z)$ at least once. We first sum the contribution of one such crossing over all paths, keeping the signs of the weights.

If $y$ lies between its neighbors, deleting $y$ preserves the length, all the signs in the weight and the final sign. For a fixed path without $y$, the number of such insertions is
\begin{equation}
 n(y)=\sum_{i=0}^j\1_{(\min\{u_i,u_{i+1}\},\max\{u_i,u_{i+1}\})}(y).
\end{equation}
Since the path goes from $0$ to $z$, $n(y)\ge\1_{(0,z)}(y)$ for a.e. $y$ and
\begin{equation}
 \int_\R\big(n(y)-\1_{(0,z)}(y)\big)\dd y
 =\sum_{i=0}^j|u_{i+1}-u_i|-z=A-z.
\end{equation}
Thus the contribution from insertions between neighbors is
\begin{equation}
 \frac1E\sum\int (A-q_*e)\left(\int_\R g(x(y))n(y)\dd y\right)\dd w .
\end{equation}
Replacing $n$ by $\1_{(0,z)}$ gives $B\int_0^z g(x(y))\dd y$, where, by~\eqref{eq:logtail},
\begin{align}
 B&=\frac{\sum\int A\dd w}{E}-\frac{q_*E_1}{E}\notag\\
 &=\frac{\sum\int(A-z)\dd w}{E}+z-\frac{E_1H(G)}P\notag\\
 &=\frac{\sum\int(A-z)\dd w}{E}
   +z\frac{P-E_1M(z)}P+\frac{E_1(H(z)-H(G))}P.\label{eq:compulsory}
\end{align}
This is the cancellation we need. In the first two terms the direct path now contributes zero to the numerators. In the last we will use the comparison of $I(G)$ with $I(z)$ in~\eqref{eq:logtail}.

We first estimate $z|B|$. For each path put $h=A-z$ and $t=(A^2-z^2)/2=zh+h^2/2$, so that $\dint w=\e^{-t}\dd W$. Since $zh\e^{-t}\le t\e^{-t}\le1/\e$, we have by~\eqref{eq:eps}
\begin{equation}
 \frac zE\left|\sum\int(A-z)\dd w\right|
 \le \frac1{1-\eps}\sum_{j\ge1}\int_{\R^j}zh\e^{-t}|\dint W|
 \le\frac{\eps}{\e(1-\eps)} .
\end{equation}
For the second term we use
\begin{align}
 N(z):=-M'(z)&=\int_0^\infty s\e^{-zs-s^2/2}\dd s=1-H(z),\\
 H'(z)&=M(z)-zN(z)=\int_0^\infty s^2\e^{-zs-s^2/2}\dd s>0 .
\end{align}
Here the first line follows by integrating the derivative of $\e^{-zs-s^2/2}$ in $s$, and the second by differentiating $H=1-N$. Thus $N$ is decreasing, $|M(A)-M(z)|\le hN(z)$ and $zN(z)\le M(z)$. Consequently,
\begin{align}
 \frac{z^2}P|P-E_1M(z)|
 &=\frac{z^2}P\left|\sum\int e\big(M(A)-M(z)\big)\dd w\right|\notag\\
 &\le\frac{zN(z)}{(1-\eps)M(z)}
      \sum_{j\ge1}\int_{\R^j}zh\e^{-t}|\dint W|
 \le\frac{\eps}{\e(1-\eps)} .
\end{align}
To estimate the remaining terms, put
\begin{equation}
 D=\frac{z|H(G)-H(z)|}{M(z)},\qquad \Delta=(|H(G)|-H(z))_+ .
\end{equation}
The last term of~\eqref{eq:compulsory} multiplied by $z$ is bounded in absolute value by $|E_1|D/U$. Hence
\begin{equation}
 z|B|\le \frac1{1-\eps}\left(\frac{2\eps}{\e}+(1+\eps)D\right).
\end{equation}

For the other contributions to~\eqref{eq:marked} we will use
\begin{equation}
 \frac1E\le\frac1{1-\eps},\qquad
 \frac{|q_*|}{E}=\frac{|H(G)|}{UM(z)}
 \le\frac1{1-\eps}\left(z+\frac{\Delta}{M(z)}\right).
\end{equation}
We give the estimates for each path before integrating in the unmarked vertices against $|\dint W|$. These absolute weights are unchanged by insertion, even if the sign of an increment changes.
\begin{enumerate}
\item For the extra traversals, we have
\begin{align}
 \frac{|A-q_*e|}E\e^{-t}\int_\R\big(n(y)-\1_{(0,z)}(y)\big)\dd y
 &\le\frac1{1-\eps}\left(h(A+z)+\frac{h\Delta}{M(z)}\right)\e^{-t}\notag\\
 &\le\frac1{1-\eps}\left(\frac2{\e}+\Delta\right).
\end{align}
Indeed, $h(A+z)=2t$, and by monotonicity of the integrand,
\begin{equation}
 h\e^{-t}=h\e^{-zh-h^2/2}\le\int_0^h\e^{-zs-s^2/2}\dd s\le M(z).
\end{equation}
The direct path has no extra traversals, so here the absolute weights sum to at most $\sum_{j\ge1}r^j=\eps$.

\item Suppose that $y$ is outside the interval between its neighbors. If the path before insertion has length $A_0$, then on each of the two rays the new length $A$ equals $A_0$ plus twice the distance to the interval. Thus each ray gives the measure $\dd A/2$ on $[A_0,\infty)$. For the last slot the two rays give opposite final signs. Pairing the contributions at equal length and using $\|g\|_\infty\le1$ gives the bound
\begin{align}
 &\int_{A_0}^\infty\frac{|A-q_*|+|A+q_*|}{2E}\e^{-(A^2-z^2)/2}\dd A\\
 &\qquad=\int_{A_0}^\infty\frac{\max\{A,|q_*|\}}E\e^{-(A^2-z^2)/2}\dd A\\
 &\qquad\le\frac1{1-\eps}\int_z^\infty
      \max\{A,z+\Delta/M(z)\}\e^{-(A^2-z^2)/2}\dd A\\
 &\qquad\le\frac1{1-\eps}\left(1+\frac{\Delta^2}{2M(z)^2}\right).
\end{align}
Indeed, the integral of $A\e^{-(A^2-z^2)/2}$ from $z$ to infinity is one. The excess over this integral is bounded by
\begin{equation}
 \int_z^{z+\Delta/M(z)}\left(z+\frac{\Delta}{M(z)}-A\right)\dd A
 =\frac{\Delta^2}{2M(z)^2} .
\end{equation}
There is one last slot even for the direct path. The sum of the absolute weights is at most $\sum_{j\ge0}r^j=1/(1-r)$.

\item In any earlier slot, both rays give the same final sign. By the same change of variables, their contribution is bounded by
\begin{align}
 \int_{A_0}^\infty\frac{|A-q_*e|}E\e^{-(A^2-z^2)/2}\dd A
 &\le\frac1{1-\eps}\int_z^\infty
   \left(A+z+\frac{\Delta}{M(z)}\right)\e^{-(A^2-z^2)/2}\dd A\notag\\
 &=\frac1{1-\eps}\big(1+H(z)+\Delta\big),
\end{align}
since $\int_z^\infty\e^{-(A^2-z^2)/2}\dd A=M(z)$. There are $j$ such slots at order $j$, so the sum of the absolute weights, counted with multiplicity, is at most $\sum_{j\ge1}jr^j=r/(1-r)^2$.
\end{enumerate}

Combining the bound for $z|B|$ with (i), (ii) and (iii), in that order, we obtain
\begin{align}
 |\dot S(x)+2g(x)|
 &\le\frac1{1-\eps}\left(\frac{2\eps}{\e}+(1+\eps)D
              +\eps\left(\frac2{\e}+\Delta\right)\right)\notag\\
 &\quad+\frac1{1-\eps}\left(\frac1{1-r}\left(1+\frac{\Delta^2}{2M(z)^2}\right)
            +\frac r{(1-r)^2}\big(1+H(z)+\Delta\big)\right)\notag\\
 &=\frac1{2\e}+\frac54 D+\frac18\Delta
    +\frac54\left(1+\frac{\Delta^2}{2M(z)^2}\right)
    +\frac5{36}\big(1+H(z)+\Delta\big).
\end{align}
Here we have used $r=1/10$ and $\eps=1/9$. Collecting the constant terms and the coefficients of $\Delta$, we arrive at
\begin{equation}\label{eq:row}
 |\dot S(x)+2g(x)|\le
 \frac{25}{18}+\frac1{2\e}+\frac5{36}H(z)+\frac{19}{72}\Delta
 +\frac58\frac{\Delta^2}{M(z)^2}+\frac54 D .
\end{equation}

\subsubsection{Evaluation of the constants}
To absorb both terms involving $\Delta$ into a multiple of $1-H(z)$, we need to control $\Delta$ also relative to $M(z)^2$. We will show that
\begin{equation}\label{eq:mills}
 \Delta\le \tfrac14\min\{1-H(z),M(z)^2\},\qquad
 D\le\frac{10}{81}\left(\frac1\e+\frac\pi{18}\right).
\end{equation}
For $u\ge0$, the integral representations of $M$ and $H'$ give
\begin{align}
 M(u)^2
 &=2\int_0^\infty\e^{-ut-t^2/2}\int_0^t\e^{-us-s^2/2}\dd s\dd t\notag\\
 &\le2\int_0^\infty t\e^{-ut-t^2/2}\dd t=2(1-H(u)),\\
 uH'(u)
 &=\int_0^\infty(ut\e^{-ut})t\e^{-t^2/2}\dd t
 \le\frac1\e\int_0^\infty t\e^{-t^2/2}\dd t=\frac1\e .
\end{align}
Recall also that $H'$ is decreasing and $0<H'(u)=M(u)-uN(u)\le M(u)$ for $u\ge0$. Since $-(\log I)'=1/M$, by~\eqref{eq:logtail} we have
\begin{equation}
 \log U=\int_G^z\frac{\dd u}{M(u)} .
\end{equation}

Suppose first that $G\ge z$. By monotonicity of $M$,
\begin{equation}
 \frac{G-z}{M(z)}\le-\log U\le\frac18.
\end{equation}
Consequently,
\begin{align}
 \Delta&=H(G)-H(z)\le(G-z)H'(z)
 \le\frac{M(z)^2}{8}\le\frac{1-H(z)}4,\\
 D&\le\frac{z(G-z)}{M(z)}H'(z)\le\frac{zH'(z)}8\le\frac1{8\e}.
\end{align}

If $G<z$, then
\begin{equation}
 \frac{z-G}{M(G)}\le\log U\le U-1\le\frac19 .
\end{equation}
When $0\le G<z$, we have $\Delta=0$ and $M(G)/M(z)=U\phi(z)/\phi(G)\le10/9$. Hence
\begin{align}
 D&\le\frac{z(z-G)H'(G)}{M(z)}
 \le\frac19\frac{M(G)}{M(z)}\left(G+\frac{M(G)}9\right)H'(G)\notag\\
 &\le\frac{10}{81}\left(\frac1\e+\frac{M(0)H'(0)}9\right)
 =\frac{10}{81}\left(\frac1\e+\frac\pi{18}\right),
\end{align}
where we used $M(0)=H'(0)=\sqrt{\pi/2}$.

It remains to consider $G<0$. Since $z>0$,
\begin{equation}
 I(G)=UI(z)\le\frac59,\qquad
 I(-1/6)=\frac12+\int_0^{1/6}\phi(v)\dd v
 \ge\frac12+\frac16\phi(1/6)>\frac59 .
\end{equation}
Here $\phi(1/6)\ge(1-1/72)/\sqrt{2\pi}>10/27$. Thus $G>-1/6$, whence
\begin{equation}
 M(G)\le\frac{5/9}{\phi(1/6)}<\frac32,\qquad
 z\le z-G\le\frac{M(G)}9\le\frac16 .
\end{equation}
On $[0,z]$ we have $-M'=1-H\le1$, so $M(z)\ge M(0)-z>1$. As $|H(G)|=|G|M(G)\le1/4$, we obtain
\begin{equation}
 \Delta\le\left(\frac14-H(z)\right)_+
 \le\frac14(1-H(z))\le\frac14M(z)^2 .
\end{equation}
For the estimate of $D$, monotonicity of $M$ gives
\begin{align}
 H(z)-H(G)&=(z-G)M(G)+z\big(M(z)-M(G)\big)\le(z-G)M(G),\\
 D&\le\frac{z(z-G)M(G)}{M(z)}\le\frac16\cdot\frac16\cdot\frac32=\frac1{24}.
\end{align}
Since $1/24<1/(8\e)<(10/81)(1/\e+\pi/18)$, this completes the proof of~\eqref{eq:mills}.

Returning to~\eqref{eq:row}, we use first $\Delta/M(z)^2\le1/4$ and then $\Delta\le(1-H(z))/4$ to obtain
\begin{align}
 \frac5{36}H(z)+\frac{19}{72}\Delta+\frac58\frac{\Delta^2}{M(z)^2}
 &\le\frac5{36}H(z)+\left(\frac{19}{72}+\frac5{32}\right)\Delta\notag\\
 &\le\frac5{36}H(z)+\frac{121}{1152}(1-H(z))
 \le\frac5{36}.
\end{align}
Inserting also the estimate for $D$ into~\eqref{eq:row} yields
\begin{align}
 |\dot S(x)+2g(x)|
 &\le\frac{25}{18}+\frac1{2\e}+\frac5{36}
   +\frac{25}{162}\left(\frac1\e+\frac\pi{18}\right)\notag\\
 &<\frac{55}{36}+\frac5{27}+\frac{25}{162}\cdot\frac59
 =\frac{5245}{2916}<\frac95 ,
\end{align}
where $\e>27/10$ and $\pi<22/7$ give $1/\e+\pi/18<10/27+11/63<5/9$.

\subsubsection{Passage to coefficients of bounded variation}
By homogeneity in $g$ and reflection, $|\dot S(x)+2g(x)|\le(9/5)\|g\|_\infty$ for $x\ne0$. For smooth $k_1,k_2$, let $g=k_2-k_1$ and denote by $S^{(u)}$ the function $S$ associated to $k_1+ug$. Since
\begin{equation}
 \TV_\R(k_1+ug)\le(1-u)\TV_\R(k_1)+u\TV_\R(k_2)\le1/5,\qquad 0\le u\le1,
\end{equation}
we obtain at each fixed $x\ne0$
\begin{equation}
 |2g(x)+S_2(x)-S_1(x)|
 =\left|\int_0^1\big(2g(x)+\pa_u S^{(u)}(x)\big)\dd u\right|
 \le\frac95\|g\|_\infty .
\end{equation}
Here the coordinate $z$ changes with $u$, but the bound is uniform in $z$. This proves~\eqref{eq:almost} for the smooth profiles.

For general $k_i$, we convolve both with the same mollifier $\rho_n(x)=n\rho(nx)$, where $0\le\rho\in C_c^\infty(\R)$ has mass one. Writing $k_{i,n}=\rho_n*k_i$, we have
\begin{align}
 \TV_\R(k_{i,n})&=\|\rho_n*\pa_x k_i\|_{L^1}\le\TV_\R(k_i),\\
 \|k_{2,n}-k_{1,n}\|_\infty&\le\|k_2-k_1\|_\infty .
\end{align}
Fix either profile, omitting its index. The speeds $m_n=\e^{-2k_n}$ converge a.e.\ and in $L^1_{\rm loc}$ to $m$, with common ellipticity bounds. The time change argument in the proof of Lemma~\ref{lem:sharp}, with zero drift, gives a.s.\ convergence at time one. Hence $F_n\to F$ everywhere since the limit has a density. The compactness argument in Section~\ref{sec:near} now gives locally uniform convergence of $q_n(1,0,\cdot)$ to $q(1,0,\cdot)$. Consequently, for a.e.\ $x$,
\begin{align}
 S_n(x)
 &=\log\big(q_n(1,0,x)m_n(x)\big)-\log\phi\big(\Phi^{-1}(F_n(x))\big)\notag\\
 &\longrightarrow\log\big(q(1,0,x)m(x)\big)-\log\phi\big(\Phi^{-1}(F(x))\big)=S(x).
\end{align}
Since $k_{i,n}\to k_i$ a.e., the pointwise estimate for smooth profiles gives for a.e. $x$
\begin{align}
 |2(k_2-k_1)+S_2-S_1|(x)
 &=\lim_{n\to\infty}|2(k_{2,n}-k_{1,n})+S_{2,n}-S_{1,n}|(x)\notag\\
 &\le\frac95\limsup_{n\to\infty}\|k_{2,n}-k_{1,n}\|_\infty
 \le\frac95\|k_2-k_1\|_\infty .
\end{align}
This proves~\eqref{eq:almost}. Finally, by the triangle inequality,
\begin{equation}
 2\|k_2-k_1\|_\infty\le\frac95\|k_2-k_1\|_\infty+\|S_2-S_1\|_\infty ,
\end{equation}
which gives~\eqref{eq:bvgoal}.

\section{Stability and instability from prices and marginal laws}\label{sec:instability}

The choice of norm on the data matters here. For example, in the Black--Scholes model, Bellassoued, Brummelhuis, Cristofol and Soccorsi \cite[Theorem~1.1]{BBCS} estimate the $L^2$ distance between two volatilities agreeing outside a bounded interval by the $H^2$ distance between the prices at one maturity on a larger interval. See also \cite[Theorem~1.1]{BBCS20} for a regime-switching model. In Theorem~\ref{thm:inst}\textup{(ii)} we observe the prices over an interval of maturities but measure the error without differentiating in the strike. For the reconstruction of a local volatility surface by Tikhonov regularization, we refer to Egger and Engl \cite{EE}.

We first examine stability for the two observations of Theorem~\ref{thm:two}. We then prove Theorem~\ref{thm:inst}, beginning with the upper bounds in part~\textup{(ii)}. The same examples will prove part~\textup{(i)} and the optimality of the exponents in part~\textup{(ii)}.

\subsection{Two maturities}
\begin{remark}\label{rem:twostability}
Let $m$ be uniformly elliptic and let $m_j$ be arbitrary generalized martingale realizations with the same starting point. Suppose $C_{m_j}(T,K)\to C_m(T,K)$ for every $K\in\R$ and $C_{m_j}(S,K)\to C_m(S,K)$ for every $K$ in a right half-line, where $S>0$ and $S\ne T$. Then the convergence conclusions of Corollary~\ref{cor:weak} hold with limiting speed $m$.

Write $X^j$ and $X$ for the corresponding diffusions. Since $X_T$ has a strictly positive density, the proof of Corollary~\ref{cor:weak} gives convergence in $W_1$ at $T$. From any subsequence, Lemma~\ref{lem:localize} gives a further subsequence converging locally vaguely to a speed $\widehat m$ realizing this law. By Theorem~\ref{thm:range}, $\widehat m$ is uniformly elliptic.

Construct the diffusion $\widehat X$ of speed $\widehat m$ and all the $X^j$ with the same Brownian motion in~\eqref{eq:clock}. We claim that $X_S^j\to\widehat X_S$ a.s. along this subsequence. Indeed, a.s. for every rational $u>0$,
\begin{equation}
 \Gamma^j_u=\int_\R L_u^x m_j(\dd x)
 \longrightarrow \int_\R L_u^x\widehat m(\dd x)=\widehat\Gamma_u,
\end{equation}
since $L_u^\cdot$ is continuous and compactly supported. The limiting clock is continuous, strictly increasing and unbounded. For rational $u<\widehat A_S<v$ with $u>0$, we therefore have
\begin{equation}
 \widehat\Gamma_u<S<\widehat\Gamma_v,\qquad
 \Gamma^j_u<S<\Gamma^j_v\quad\text{for all sufficiently large }j.
\end{equation}
Thus $u\le A^j_S\le v$ eventually. Letting $u,v$ tend to $\widehat A_S$ gives the desired convergence by continuity of $B$.

We only need to identify the law of $\widehat X_S$ on the observed half-line, say $(b,\infty)$. For $\psi\in C_c^\infty((b,\infty))$, the preceding convergence and the locally uniform convergence of the calls on this half-line give
\begin{align}
 \E\psi(\widehat X_S)
 &=\lim_{j\to\infty}\E\psi(X^j_S)
 =\lim_{j\to\infty}\int_b^\infty C_{m_j}(S,K)\psi''(K)\dd K\notag\\
 &=\int_b^\infty C_m(S,K)\psi''(K)\dd K=\E\psi(X_S).
\end{align}
Applying Theorem~\ref{thm:two} with cutoffs $f$ at $T$ and $b$ at $S$, we conclude that $\widehat m=m$. This identifies every subsequential limit. As in Corollary~\ref{cor:weak}, we obtain uniform convergence of the cumulative masses on compact sets of endpoints and, under common ellipticity bounds, weak-$*$ convergence of the densities in $L^\infty(\R)$.

There is also a uniform statement on bounded classes. Fix $0<l<L$, two different times $T,S>0$, a cutoff $b\in\R$ and $R>0$. For a pair of speeds in $[l,L]$ put
\begin{equation}
 \varepsilon=\sup_{K>f}|C_{m_1}(T,K)-C_{m_2}(T,K)|
     +\sup_{K>b}|C_{m_1}(S,K)-C_{m_2}(S,K)|.
\end{equation}
There is a nondecreasing function $\omega_R(\varepsilon)\to0$ as $\varepsilon\downarrow0$, depending only on these parameters and $f$, such that
\begin{equation}\label{eq:weakmod}
 \sup_{|x-f|\le R}\left|\int_f^x(m_1-m_2)(z)\dd z\right|\le\omega_R(\varepsilon).
\end{equation}
Take $\omega_R(r)$ to be the supremum of the left-hand side of~\eqref{eq:weakmod} over pairs with $\varepsilon\le r$. This is finite and nondecreasing. If it does not tend to zero, there are pairs $m_{1,j},m_{2,j}$ with $\varepsilon_j\to0$ for which the left-hand side stays bounded below by a positive constant. Passing to a subsequence, we may assume $m_{i,j}\to m_i$ weak-$*$ in $L^\infty(\R)$ for $i=1,2$, with $l\le m_i\le L$. By the preceding argument the positions $X^{i,j}_t$ converge a.s. at both times for each $i$. Here we can pass to the limit in the calls themselves, since the inverse clocks are bounded by $t/l$ and thus
\begin{equation}
 |X^{i,j}_t|\le \sup_{0\le u\le\max(T,S)/l}|B_u|,\qquad t=T,S,
\end{equation}
with an integrable right-hand side. Thus the limiting calls agree at $T$ above $f$ and at $S$ above $b$. Taking two derivatives in the strike on the respective half-lines and applying Theorem~\ref{thm:two} gives $m_1=m_2$. But then
\begin{equation}
 \int_f^x(m_{1,j}-m_{2,j})(z)\dd z
 \longrightarrow \int_f^x(m_1-m_2)(z)\dd z=0
\end{equation}
for every $x$ by weak-$*$ convergence, hence uniformly for $|x-f|\le R$ by the common Lipschitz bound. This is a contradiction.

A bound $\TV_J(\log\sigma_i)\le V$ on $J=[a_1,a_2]\subset[f-R,f+R]$ now gives a modulus for the densities themselves. Indeed, put $w=m_1-m_2$ and $D(x)=\int_{a_1}^x w(y)\dd y$. We have $\|D\|_\infty\le2\omega_R(\eps)$ by~\eqref{eq:weakmod} and $\TV_J(w)\le4LV$ since $m_i=\exp(-2\log\sigma_i)$. Integration by parts gives
\begin{equation}
 \int_J w^2\dd x
 =D(a_2)w(a_2-)-\int_{(a_1,a_2)}D\dd w
 \le2\omega_R(\eps)(L+4LV).
\end{equation}
This gives convergence in every finite $L^p(J)$ by H\"older's inequality for $1\le p\le2$ and $|w|^p\le L^{p-2}w^2$ for $p>2$. The same conclusion holds for the volatilities by the mean value theorem.
\end{remark}

In Theorem~\ref{thm:two} it suffices to assume uniform ellipticity on a tail. Can one likewise impose the bounds in Remark~\ref{rem:twostability} only on a tail if one seeks to recover the speed there? The answer is negative. By slowing down the diffusion on an intervening interval, we can make the probability of reaching the tail before a given time arbitrarily small.

\begin{proposition}\label{prop:tailinstability}
Let $f=0$. There exist real analytic speed densities $m_n,\widetilde m_n$, $n\ge1$, tending to one at both infinities, with
\begin{equation}
 1\le m_n,\widetilde m_n\le n+1\quad\text{on }\R,\qquad
 1\le m_n,\widetilde m_n\le 2\quad\text{on }[3,\infty),
\end{equation}
such that $\widetilde m_n-m_n$ converges uniformly on $\R$ to a nonzero, nonnegative function $\eta\in C_c^\infty((3,4))$. Yet for every $T>0$,
\begin{equation}
 \sup_{0\le t\le T,\,K\in\R}|C_{m_n}(t,K)-C_{\widetilde m_n}(t,K)|
 \le 2\sqrt T\left(\e^{-(n+1)/(2T)}+\e^{-n^2}\right).
\end{equation}
The same bound holds for the $W_1$ distance between the two laws at any $t\in[0,T]$.
\end{proposition}
\begin{proof}
We first construct two smooth speeds which agree outside $(3,4)$ and are large on $[1,2]$. Choose $0\le\chi\le1$ in $C_c^\infty((1/2,5/2))$ equal to one on $[1,2]$, and a nonzero $0\le\eta\le1/2$ in $C_c^\infty((3,4))$. Set
\begin{equation}
 m=1+n\chi,\qquad \widetilde m=m+\eta.
\end{equation}
Since the supports of $\chi$ and $\eta$ are disjoint, both speeds lie in $[1,n+1]$. Use the same Brownian motion in~\eqref{eq:clock}. Up to the first time $B$ hits $2$ the clocks agree. In particular, the two diffusions have the same first hitting time $H$ of $2$ in physical time.

We estimate the probability of crossing $[1,2]$ by time $T$. On this interval the speed is $n+1$. To obtain a function which is constant to the left of $1$ and has continuous derivative at $1$, take
\begin{equation}
 u(x)=\cosh(\alpha(x-1)_+),\qquad \lambda=\frac{\alpha^2}{2(n+1)},\qquad \alpha>0.
\end{equation}
Then $u''/(2m)-\lambda u$ vanishes on $(1,2)$ and equals $-\lambda$ on $(-\infty,1)$. Since $u'$ is continuous at $1$, there is no local time term there in It\^o's formula~\cite[Chs.~IV, VI]{RY}. Moreover the diffusion spends zero time at $1$ by the occupation formula and the lower bound on its volatility. Applying the formula to the diffusion of speed $m$ and using boundedness of the stochastic integrand up to $H$, we obtain
\begin{align}
 \e^{-\lambda T}\cosh(\alpha)\Prob(H\le T)
 &\le \E\big[\e^{-\lambda(T\wedge H)}u(X_{T\wedge H})\big]\notag\\
 &=1-\lambda\E\int_0^{T\wedge H}\e^{-\lambda s}\1_{\{X_s<1\}}\dd s\le1.
\end{align}
Using $\cosh(\alpha)\ge\e^\alpha/2$ and choosing $\alpha=(n+1)/T$ gives
\begin{equation}
 \Prob(H\le T)\le 2\exp\left(\frac{\alpha^2T}{2(n+1)}-\alpha\right)
 =2\e^{-(n+1)/(2T)}.
\end{equation}

For $0\le t\le T$, the two inverse clocks are stopping times bounded by $t$ and agree on $\{H>t\}$. By the It\^o isometry applied between the smaller and the larger stopping time,
\begin{equation}
 \E|B_{A_t}-B_{\widetilde A_t}|^2=\E|A_t-\widetilde A_t|
 \le t\Prob(H\le t).
\end{equation}
The difference of the positions also vanishes on $\{H>t\}$. Thus by Cauchy--Schwarz,
\begin{align}
 \E|X_t-\widetilde X_t|
 &\le\Prob(H\le t)^{1/2}\big(\E|B_{A_t}-B_{\widetilde A_t}|^2\big)^{1/2}\notag\\
 &\le\sqrt t\,\Prob(H\le t)\le2\sqrt T\,\e^{-(n+1)/(2T)}.
\end{align}

It remains to make the speeds analytic. For each $n$, convolve $m,\widetilde m$ with the same centered Gaussian of variance sufficiently small that the resulting speeds $m_n,\widetilde m_n$ satisfy
\begin{equation}
 \max\big\{\|m_n-m\|_\infty,\|\widetilde m_n-\widetilde m\|_\infty\big\}\le\e^{-2n^2}.
\end{equation}
This is possible by uniform continuity. Since $m-1,\widetilde m-1$ are compactly supported, their Gaussian convolutions extend to entire functions and vanish at both ends of the real line. Averaging preserves the global bounds, and on $[3,\infty)$ both new speeds are bounded above by $3/2+\e^{-2n^2}<2$. Also $\|\widetilde m_n-m_n-\eta\|_\infty\le2\e^{-2n^2}$.

Write $\bar\Gamma,\bar A$ for the clocks of $m_n$. As $\Gamma_s=\int_0^s m(B_v)\dd v$ increases at rate at least one and $\bar A_t\le t$,
\begin{align}
 |A_t-\bar A_t|
 &\le|\Gamma_{A_t}-\Gamma_{\bar A_t}|
 =|\bar\Gamma_{\bar A_t}-\Gamma_{\bar A_t}|\notag\\
 &\le\int_0^{\bar A_t}|m_n(B_s)-m(B_s)|\dd s\le t\e^{-2n^2}.
\end{align}
By the isometry again, $\E|B_{A_t}-B_{\bar A_t}|\le(\E|A_t-\bar A_t|)^{1/2}\le\sqrt T\,\e^{-n^2}$. The same argument applies to $\widetilde m,\widetilde m_n$. Hence by the triangle inequality the expected distance between the two diffusions of speeds $m_n,\widetilde m_n$ at time $t$ is at most
\begin{equation}
 \sqrt T\,\e^{-n^2}+2\sqrt T\,\e^{-(n+1)/(2T)}+\sqrt T\,\e^{-n^2}.
\end{equation}
This bounds both the $W_1$ distance and, since $x\mapsto(x-K)_+$ is $1$-Lipschitz for every $K$, the absolute difference of the prices.
\end{proof}

In particular,
\begin{equation}
 \int_3^4(\widetilde m_n-m_n)(x)\dd x\longrightarrow\int_3^4\eta(x)\dd x>0.
\end{equation}
The left-hand side is bounded by twice the supremum in \eqref{eq:weakmod} with $R=4$. Thus even the speed mass of a fixed interval in the tail admits no uniform modulus of continuity in the prices on a bounded time interval.

\subsection{Upper bounds for an interval of maturities}
We use the notation of Theorem~\ref{thm:inst}\textup{(ii)}. Since $(x-K)_+$ is $1$-Lipschitz in $x$, taking the infimum over couplings gives $\eps_C\le\eps_W$. Also $s\mapsto s^{-1/2}$ is bi-Lipschitz on $[l,L]$, so it suffices to estimate the speed densities.

\subsubsection{Errors in the prices}
Put $\varepsilon=\eps_C$. Dupire's formula~\eqref{eq:dupire} involves a derivative in time and two derivatives in the strike. Since the speed is independent of time, we can eliminate the time derivative by integrating the equation before taking the difference of the two prices. Write $C_i=C_{m_i}$ and set
\begin{equation}
 P_i=\int_{t_0}^{t_1}C_i(t,\cdot)\dd t,\qquad
 Q_i=2\big(C_i(t_1,\cdot)-C_i(t_0,\cdot)\big).
\end{equation}
By~\eqref{eq:heatcolumn} and~\eqref{eq:occupation}, in the sense of distributions in the strike,
\begin{equation}
 P_i''=\int_{t_0}^{t_1}m_i q_{m_i}(t,f,\cdot)\dd t=m_i Q_i.
\end{equation}
Since the mean is fixed, $Q_i(x)$ is the increment of $\E_f|X_t-x|$ between $t_0$ and $t_1$ for the $i$th diffusion. Also, $P_i''$ is the time integral of the marginal density. In this form the identity appears in \cite[p.~43, (5.5)--(5.8)]{New}, where New proposes an iteration for the squared volatility. Here we estimate the difference of the speeds using only the integrated price and the two endpoint prices.

We first obtain uniform upper and lower bounds for $Q_i$ on $J$. By~\eqref{eq:sharp} and the Lipschitz property of the call payoff,
\begin{equation}
 Q_i\le\int_{t_0}^{t_1}(2\pi lt)^{-1/2}\dd t,\qquad \Lip(Q_i)\le4.
\end{equation}
For the lower bound, fix a bounded open interval $I$ containing $J$ and $f$. If the lower bound failed, there would be speeds $l\le m_j\le L$ and points $x_j\in J$ such that $\int_{t_0}^{t_1}q_{m_j}(t,f,x_j)\dd t\to0$. Passing to a subsequence, we may assume $x_j\to x\in J$ and $m_j\dd x\to m\dd x$ weakly on $\overline I$, with $l\le m\le L$. By comparison with the kernels killed on leaving $I$, Fatou's lemma and Lemma~\ref{lem:kernel},
\begin{align}
 \liminf_{j\to\infty}\int_{t_0}^{t_1}q_{m_j}(t,f,x_j)\dd t
 &\ge\int_{t_0}^{t_1}\liminf_{j\to\infty}q^I_{m_j}(t,f,x_j)\dd t\notag\\
 &=\int_{t_0}^{t_1}q^I_m(t,f,x)\dd t>0,
\end{align}
a contradiction. Consequently both $1/Q_i$ and its first derivative are bounded on $J$ by constants depending only on the indicated parameters.

Put $P=P_1-P_2$. Subtracting the identities for $P_i''$ and solving for $m_1-m_2$, we obtain
\begin{equation}\label{eq:pricedifference}
 m_1-m_2=P''/Q_1+m_2(Q_2-Q_1)/Q_1 .
\end{equation}
Taking norms on $J$, we have
\begin{align}
 \|P\|_\infty&\le(t_1-t_0)\varepsilon,\qquad
 \|Q_1-Q_2\|_\infty\le4\varepsilon,\\
 \|P''\|_\infty&\le L(\|Q_1\|_\infty+\|Q_2\|_\infty)\lesssim1.
\end{align}
For $\varepsilon=0$,~\eqref{eq:pricedifference} gives equality of the speeds a.e. on $J$. It suffices to consider $0<\sqrt\varepsilon\le\min(1,|J|/2)$, since the speeds are bounded. For each $x\in J$ choose $h=\pm\sqrt\varepsilon$ so that $x+h\in J$. Since $P'$ is Lipschitz, Taylor's formula gives
\begin{equation}
 |P'(x)|\le\frac{|P(x+h)-P(x)|}{|h|}
             +\frac{|h|}2\|P''\|_\infty\lesssim\sqrt\varepsilon .
\end{equation}
Integrating~\eqref{eq:pricedifference} by parts, we conclude that for $x\le y$ in $J$,
\begin{align}
 \left|\int_x^y(m_1-m_2)(z)\dd z\right|
 &\le\left|\left[\frac{P'}{Q_1}\right]_x^y\right|
 +\int_x^y\left(|P'|\left|\left(\frac1{Q_1}\right)'\right|
                  +m_2\frac{|Q_2-Q_1|}{Q_1}\right)\dd z\notag\\
 &\lesssim\|P'\|_\infty+\|Q_1-Q_2\|_\infty\lesssim\sqrt\varepsilon,
\end{align}
as claimed in~\eqref{eq:primitive}.

Now suppose $\TV_J(\log\sigma_i)\le V$. Since $m_i=\exp(-2\log\sigma_i)$, we have $\TV_J(m_i)\le2LV$. In particular,
\begin{align}
 \TV_J(P'')&\le\sum_{i=1}^2\big(\|Q_i\|_\infty\TV_J(m_i)
                        +\|m_i\|_\infty\TV_J(Q_i)\big)\notag\\
 &\le\sum_{i=1}^2\big(2LV\|Q_i\|_\infty+4L|J|\big)\lesssim1.
\end{align}
To estimate $P''$ itself, we use a version of the Gagliardo--Nirenberg inequality on a bounded interval for functions whose third derivative is a finite measure, cf.\ \cite{Gag} and \cite[Lecture~II, (2.2)]{Nir}. We give the short proof, choosing the length of the difference quotient separately on each interval of monotonicity of $P'$. We claim that
\begin{equation}\label{eq:interp}
 \int_J|P''|^{3/2}\lesssim\sqrt{\|P\|_\infty}
       \big(\TV_J(P'')+\|P''\|_\infty\big).
\end{equation}

First suppose that $P$ is smooth. On a component $I$ of $\{P''\ne0\}$ in $J$, put $M=\sup_I|P''|$ and $d=(\|P\|_\infty/M)^{1/2}$. If $|I|\le d$, then $\int_I|P''|\le Md$. Otherwise, writing $\alpha,\beta$ for the endpoints of $I$, use the difference quotients of length $d$ directed into $I$ to obtain
\begin{equation}
 \max\{|P'(\alpha)|,|P'(\beta)|\}
 \le\frac{2\|P\|_\infty}{d}+\frac{Md}2=\frac52 Md .
\end{equation}
The constant sign of $P''$ on $I$ then gives $\int_I|P''|=|P'(\beta)-P'(\alpha)|\le5Md$. In either case,
\begin{equation}
 \int_I|P''|^{3/2}\le\sqrt M\int_I|P''|
 \le 5 M^{3/2}d=5M\sqrt{\|P\|_\infty}.
\end{equation}
We have chosen the exponent $3/2$ precisely so that the last bound is linear in $M$. If $I\ne J$, then $P''$ vanishes at some endpoint of $I$, so $M\le\TV_{\overline I}(P'')$. The sum of these variations is at most $\TV_J(P'')$ by disjointness of the interiors. The term $\|P''\|_\infty$ in~\eqref{eq:interp} takes care of $I=J$.

For general $P$, fix a closed interval $J'$ in the interior of $J$ and convolve with a nonnegative smooth mollifier $\rho_\eta$ supported in $[-\eta,\eta]$, where $\eta<\dist(J',\pa J)$. The two supremum norms on $J'$ after convolution are bounded by the corresponding norms on $J$, and
\begin{equation}
 \TV_{J'}(\rho_\eta*P'')\le\int\rho_\eta(z)\TV_{J'-z}(P'')\dd z\le\TV_J(P'').
\end{equation}
Applying the smooth estimate on $J'$, letting $\eta\downarrow0$ by a.e. convergence and Fatou's lemma, and then exhausting the interior of $J$ proves~\eqref{eq:interp}.

It follows that $\int_J|P''|^{3/2}\lesssim\sqrt\varepsilon$. For $1\le p\le3/2$, H\"older's inequality gives
\begin{equation}
 \|P''\|_p\le |J|^{1/p-2/3}\left(\int_J|P''|^{3/2}\right)^{2/3}
 \lesssim_p\varepsilon^{1/3}.
\end{equation}
For $p>3/2$, we use the uniform bound on $P''$ to obtain
\begin{equation}
 \|P''\|_p^p\le\|P''\|_\infty^{p-3/2}\int_J|P''|^{3/2}
 \lesssim_p\sqrt\varepsilon.
\end{equation}
Substituting both estimates into~\eqref{eq:pricedifference} gives
\begin{equation}
 \|m_1-m_2\|_p\lesssim_p\|P''\|_p+\varepsilon
 \lesssim_p\varepsilon^{\min(1/3,1/(2p))},
\end{equation}
which gives the bound in terms of $\eps_C$ in~\eqref{eq:variationlp}.

\subsubsection{Errors in the marginal laws}
We now have control of one more derivative in the strike, at the expense of estimating it in $L^1$. Indeed, for any coupling $(X,Y)$ of the two laws at time $t$,
\begin{align}
 \int_\R|\pa_K(C_1-C_2)(t,K)|\dd K
 &\le\E\int_\R|\1_{\{X>K\}}-\1_{\{Y>K\}}|\dd K=\E|X-Y|.
\end{align}
Taking the infimum over couplings and integrating in time gives $\|P'\|_1\le(t_1-t_0)\eps_W$.

Write $J=[a,b]$ and take $0<r\le|J|/2$. Subtracting the forward difference quotient of $P'$ from $P''$ gives
\begin{align}
 \int_a^{b-r}|P''(x)|\dd x
 &\le\frac{2\|P'\|_1}{r}+
 \frac1r\int_0^r\int_a^{b-r}|P''(x+u)-P''(x)|\dd x\dd u\notag\\
 &\le\frac{2\|P'\|_1}{r}+\frac r2\TV_J(P'').
\end{align}
Indeed, integrating the variation measure over $(x,x+u]$ counts each point for a set of $x$ of length at most $u$. A backward difference gives the same bound on $[a+r,b]$. Since these intervals cover $J$ and $\TV_J(P'')\lesssim1$ as shown above, taking $r=\sqrt{\eps_W}$ in the small error case gives
\begin{align}
 \|m_1-m_2\|_{L^1(J)}
 &\le\|1/Q_1\|_\infty\big(\|P''\|_{L^1(J)}+4L|J|\eps_W\big)\notag\\
 &\lesssim \eps_W/r+r+\eps_W\lesssim\sqrt{\eps_W}
\end{align}
by~\eqref{eq:pricedifference}. For $\eps_W=0$ or $\sqrt{\eps_W}>\min(1,|J|/2)$ the conclusion follows from the price estimate or the uniform bound on the speeds, respectively. Since $|m_1-m_2|^p\le L^{p-1}|m_1-m_2|$, this proves~\eqref{eq:variationlp}.

\subsection{Sharpness and instability}
For regular diffusions on natural scale on the line, weak convergence of the laws on path space from every starting point implies vague convergence of the speed measures, cf.\ Brooks and Chacon \cite{BC} and Criens \cite{Cri}. In the examples below, the speeds converge vaguely to Lebesgue measure. The issue in Theorem~\ref{thm:inst}\textup{(i)} is convergence of their densities.

The two examples will be perturbations of the constant speed one. We need to estimate their effect on the law uniformly in time, including times tending to zero with the size of the perturbation. For Lipschitz payoffs we will use one primitive of $m-1$, and for calls we will use two.

\subsubsection{Comparison with Brownian motion}
Let $m=1+G'$ with $G$ a Schwartz function and $1/2\le m\le2$. For the moment fix the starting point $f$. We claim that
\begin{equation}
 \sup_{t>0}W_1(\mu^m_{t,f},\mathcal N(f,t))\le C B_f,\qquad
 B_f=\min\left\{\|G\|_\infty,\int_\R\frac{|G(y)|}{|y-f|}\dd y\right\}.
 \label{eq:wcompare}
\end{equation}
Here $C$ is absolute. The bound by $C\|G\|_\infty$ is uniform in $f$. The other bound, which may be infinite, will be useful for a perturbation concentrated away from $f$.

Write $q(s,y)=q_m(s,f,y)$ and $d=|y-f|$. By~\eqref{eq:heat},
\begin{equation}
 \int_\R |G|\big(q+\sqrt s\,|q_y|+s|q_s|\big)\dd y\lesssim B_f.
 \label{eq:weightedkernel}
\end{equation}
Indeed, the Gaussian majorant $Cs^{-1/2}\e^{-cd^2/s}$ has bounded integral and is at most $C'/d$ for $d>0$.

\step{Lipschitz payoffs}
Let $g$ be $1$-Lipschitz and $u(r,\cdot)=\phi_{r+\delta}*g$ for $\delta>0$, where $\phi_r$ is the centered Gaussian density of variance $r$. By convolution with $g'$,
$\|\pa_y^j u(r)\|_\infty\le\|\pa_y^{j-1}\phi_{r+\delta}\|_1\lesssim r^{-(j-1)/2}$ for $j=1,2,3$.
Apply It\^o's formula \cite[Ch.~IV]{RY} to $u(t-s,X_s)$, where $X$ has speed $m$. Its stochastic integral has mean zero since $\sigma$ and $u_y$ are bounded. Writing $u$ at $(t-s,y)$ and $q$ at $(s,y)$, we obtain
\begin{align}
 2\big(\E_f u(0,X_t)-u(t,f)\big)
 &=\int_0^t\int_\R q(1-m)u_{yy}\dd y\dd s\notag\\
 &=\int_0^t\int_\R G(q_y u_{yy}+q u_{yyy})\dd y\dd s.
\end{align}
Here we used $2u_r=u_{yy}$, the density $mq$ of $X_s$ and $1-m=-G'$. The boundary terms vanish by rapid decay of $G$. By~\eqref{eq:weightedkernel} the first term is bounded by $CB_f\int_0^t(s(t-s))^{-1/2}\dd s=C\pi B_f$. The second up to $t/2$ is bounded by $CB_f\int_0^{t/2}(t-s)^{-1}\dd s=CB_f\log 2$. For the rest use $u_{yyy}=-2\pa_s[u_y(t-s,y)]$ to get
\begin{equation}
 -2\left[\int_\R Gq u_y\dd y\right]_{s=t/2}^{s=t}
 +2\int_{t/2}^t\int_\R Gq_s u_y\dd y\dd s.
\end{equation}
By~\eqref{eq:weightedkernel} and $\|u_y\|_\infty\le1$, its absolute value is at most $CB_f(1+\int_{t/2}^t\dd s/s)$. Adding the three bounds and using $\|\phi_\delta*g-g\|_\infty\le\sqrt{2\delta/\pi}$ at both endpoints, we conclude that
\begin{equation}
 \left|\E_f g(X_t)-\int_\R g(y)\phi_t(y-f)\dd y\right|\le CB_f+2\sqrt{2\delta/\pi}.
\end{equation}
Letting $\delta\downarrow0$ and taking the supremum over $g$ gives~\eqref{eq:wcompare} by Kantorovich--Rubinstein duality \cite[Particular Case~5.16]{Villani}.

\step{Call prices}
Suppose $G=H'$ with $H$ a Schwartz function and $|H(y)|\le B|y-f|$. Take $g(y)=(y-K)_+$, so $u_{yy}=\phi_{t-s+\delta}(y-K)$ and $\|u_{yyy}\|_1\lesssim(t-s)^{-1/2}$. Integrate once more in space, then use $q_{yy}=2mq_s$ and $u_{yyyy}=-2\pa_s[u_{yy}(t-s,y)]$. For $D_\delta=\E_f u(0,X_t)-u(t,f)$ this gives
\begin{align}
 2D_\delta&=-\int_0^t\int_\R H(q_{yy}u_{yy}+2q_yu_{yyy}+q u_{yyyy})\dd y\dd s,\\
 D_\delta&=\left[\int_\R H q u_{yy}\dd y\right]_{0}^{t}
 -\int_0^t\int_\R H\big((m+1)q_s u_{yy}+q_yu_{yyy}\big)\dd y\dd s.
\end{align}
The integration by parts in time may first be made over $[\eta,t]$ with $\eta>0$. To pass to the limit, observe that~\eqref{eq:heat} gives $\|Hq\|_\infty\lesssim B$ and
\begin{equation}
 \|Hq_s\|_1+\|Hq_y\|_\infty
 \lesssim B\left(\int_\R d\,s^{-3/2}\e^{-cd^2/s}\dd y+
 \sup_{d\ge0}d\,s^{-1}\e^{-cd^2/s}\right)\lesssim B/\sqrt s.
\end{equation}
The boundary term at zero vanishes since $\|Hq\|_1\lesssim B\sqrt s$ and $\delta>0$. The boundary term at $t$ is $O(B)$ since $\|u_{yy}\|_1=1$. Hence
\begin{equation}
 |D_\delta|\lesssim B+B\int_0^t s^{-1/2}(t-s)^{-1/2}\dd s\lesssim B.
\end{equation}
Letting $\delta\downarrow0$ and taking the supremum gives
\begin{equation}\label{eq:comparecalls}
 \sup_{t>0,\,K\in\R}|C_m(t,K)-C_1(t,K)|\lesssim B .
\end{equation}

\subsubsection{Examples attaining the exponents}
Fix $0<\delta<1/2$ and $x_0\in\operatorname{int}J$ different from $f$. In both examples we take $m_h=1+H_h''$ with $H_h$ a real analytic Schwartz function satisfying $H_h(f)=H_h'(f)=0$. Provided $\|H_h''\|_\infty\le1/2$, the volatility $\sigma_h=m_h^{-1/2}$ is real analytic, tends to one at both infinities and satisfies
\begin{equation}
 \|\sigma_h-1\|_\infty\lesssim\|H_h''\|_\infty,\qquad
 \TV_\R(\log\sigma_h)=\frac12\int_\R\frac{|H_h'''|}{1+H_h''}\dd x
 \le\|H_h'''\|_1 .
\end{equation}
We apply~\eqref{eq:wcompare} with $G=H_h'$ and~\eqref{eq:comparecalls} with $H=H_h$. In taking the supremum over starting points $x$ we keep the point $f$ in $H_h$ fixed.

\step{Concentration}
We concentrate the perturbation near $x_0$ by taking
\begin{equation}
 H_h(x)=a h^2(x-f)^2\e^{-(x-x_0)^2/h^2},\qquad 0<h\le1,
\end{equation}
with $a>0$ independent of $h$. Put $z=(x-x_0)/h$ and $b_h(z)=(x_0-f+hz)^2\e^{-z^2}$. Then
\begin{align}
 H_h'(x)&=ahb_h'(z)=2ah^2(x-f)\e^{-z^2}-2ahz(x-f)^2\e^{-z^2},\\
 H_h''(x)&=ab_h''(z),\qquad H_h^{(3)}(x)=\frac ah b_h^{(3)}(z).
\end{align}
Each derivative of $b_h$ through order three is $\e^{-z^2}$ times a polynomial of degree at most five with coefficients bounded uniformly in $h$. Thus
\begin{equation}
 h^{-1}\|H_h'\|_\infty+\|H_h''\|_\infty+\|H_h^{(3)}\|_1
 =a\big(\|b_h'\|_\infty+\|b_h''\|_\infty+\|b_h^{(3)}\|_1\big)\lesssim a .
\end{equation}
Choose $a$ small enough that $\|H_h''\|_\infty\le1/2$ and $\|\sigma_h-1\|_\infty+\TV_\R(\log\sigma_h)\le\delta$. By~\eqref{eq:wcompare},
\begin{equation}
 \sup_{t>0,\,x\in\R}W_1(\mu^{m_h}_{t,x},\mathcal N(x,t))\lesssim ah .
\end{equation}
At the specified starting point $f$ we gain another factor of $h$. Substituting $x=x_0+hz$ in the integral in~\eqref{eq:wcompare}, we obtain
\begin{align}
 \int_\R\frac{|H_h'(x)|}{|x-f|}\dd x
 &\le 2ah^2\int_\R\big(h+|z|(|x_0-f|+h|z|)\big)\e^{-z^2}\dd z
 \lesssim ah^2.
\end{align}
Consequently,
\begin{equation}
 \sup_{t>0,\,K\in\R}|C_{m_h}(t,K)-C_1(t,K)|
 \le\sup_{t>0} W_1(\mu^{m_h}_{t,f},\mathcal N(f,t))\lesssim ah^2.
\end{equation}

On compact sets, $b_h$ converges with its first two derivatives to $(x_0-f)^2\e^{-z^2}$. The second derivative of this limit at zero is $-2(x_0-f)^2<0$. Thus there are $c,r>0$ such that, for all sufficiently small $h$,
\begin{equation}
 m_h(x)-1=ab_h''((x-x_0)/h)\le-ca
 \qquad\text{on }[x_0-rh,x_0+rh]\subset J .
\end{equation}
It follows that
\begin{align}
 \left|\int_{x_0-rh}^{x_0+rh}(m_h-1)(x)\dd x\right|&\ge2crah,\\
 \|m_h-1\|_{L^p(J)}&\ge ca(2rh)^{1/p},\qquad 1\le p\le\infty.
\end{align}
The case $p=\infty$ gives the second example in Theorem~\ref{thm:inst}\textup{(i)}, apart from the uniqueness assertion proved below. For fixed $a$, an exponent $\alpha$ in~\eqref{eq:primitive} would require $h\lesssim h^{2\alpha}$ as $h\downarrow0$, and an exponent $\beta$ in~\eqref{eq:variationlp} would require $h^{1/p}\lesssim h^{2\beta}$. Hence $\alpha\le1/2$ and $\beta\le1/(2p)$ for either error. This proves optimality for $W_1$ and leaves only the price estimate for $1\le p<3/2$.

\step{Oscillation}
We now make the speed oscillate on a fixed subinterval of $J$. Put $b(x)=(x-f)^2\e^{-(x-x_0)^2}$ and take
\begin{equation}
 H_h(x)=ah^2 b(x)\cos((x-x_0)/h).
\end{equation}
Again $|H_h(x)|\lesssim ah^2|x-f|$. Writing $\theta=(x-x_0)/h$, we compute
\begin{align}
 H_h'&=ah^2b'\cos\theta-ahb\sin\theta,\\
 H_h''&=-ab\cos\theta-2ahb'\sin\theta+ah^2b''\cos\theta,\\
 H_h'''&=\frac ah b\sin\theta-3ab'\cos\theta-3ahb''\sin\theta+ah^2b'''\cos\theta .
\end{align}
In particular,
\begin{equation}
 \|H_h''+ab\cos\theta\|_\infty\lesssim ah,\qquad
 \|H_h''\|_\infty\lesssim a,\qquad \|H_h'''\|_1\lesssim a/h.
\end{equation}
Fix a closed subinterval $I\subset J$ of positive length with $f\notin I$, so that $b\ge c>0$ on $I$. On each period of length $2\pi h$, $|\cos\theta|\ge1/2$ on two thirds of the period. The full periods in $I$ cover length at least $|I|-4\pi h$, so for all sufficiently small $h$ we have $|\cos\theta|\ge1/2$ on a subset of $I$ of measure at least $|I|/3$. On this subset
\begin{equation}
 |m_h-1|\ge ab|\cos\theta|-Cah\ge ca/4.
\end{equation}
Taking $a>0$ small and fixed makes $\|H_h''\|_\infty\le1/2$ and $\|\sigma_h-1\|_\infty\le\delta$. Since $\|H_h'\|_\infty\lesssim ah$, we have
\begin{equation}
 \|m_h-1\|_{L^1(J)}\ge ca|I|/12,\qquad
 \sup_{t>0,\,x\in\R}W_1(\mu^{m_h}_{t,x},\mathcal N(x,t))\lesssim ah
\end{equation}
by~\eqref{eq:wcompare}. This gives the first example in Theorem~\ref{thm:inst}\textup{(i)} upon taking a sequence $h\downarrow0$, since $s\mapsto s^{-1/2}$ is bi-Lipschitz on $[1/2,2]$.

To impose the variation bound we replace $a$ by $ah$. This compensates for the factor $1/h$ in $H_h'''$, giving $\|H_h''\|_\infty+\|H_h'''\|_1\lesssim a$. Thus, decreasing $a>0$ if necessary, we again have $\|\sigma_h-1\|_\infty+\TV_\R(\log\sigma_h)\le\delta$. The preceding lower bound on the same subset of $I$ and~\eqref{eq:comparecalls} now give
\begin{equation}
 \|m_h-1\|_{L^p(J)}\ge\frac{cah}4(|I|/3)^{1/p},\qquad
 \sup_{t>0,\,K\in\R}|C_{m_h}(t,K)-C_1(t,K)|\lesssim ah^3 .
\end{equation}
Hence $ah\lesssim_p(ah^3)^\alpha$ would be necessary for an exponent $\alpha$ in~\eqref{eq:variationlp}. This forces $\alpha\le1/3$ and proves the remaining sharpness assertion.

To obtain any prescribed ellipticity bounds $0<l<L$, fix $d\in(l,L)$ and decrease $a$ so that $l\le dm_h\le L$. Multiplying both speeds by $d$ replaces $t$ by $t/d$ in both laws by~\eqref{eq:clock}. Thus neither error over all positive times changes, while the differences of the speed densities and their primitives are multiplied by $d$. The volatilities are multiplied by $d^{-1/2}$, leaving the variations of their logarithms unchanged.

\step{Uniqueness from a single marginal}
Return to $d=1$. In both examples $\|\log\sigma_h\|_\infty\lesssim a$ since $|m_h-1|\lesssim a$ and $m_h\ge1/2$. Fix any $x\in\R$ and $t>0$. If $X$ starts at $x$, the process $(X_{ts}-x)/\sqrt t$ has log volatility $k(z)=\log\sigma_h(x+\sqrt t\,z)$. If $R$ takes the law of $X_t$ increasingly to the standard Gaussian, the corresponding rearrangement for the rescaled process at time one is $z\mapsto R(x+\sqrt t\,z)$. It is bi-Lipschitz by Theorem~\ref{thm:range}. Applying~\eqref{eq:forwardnear} to $k$ and $0$, we obtain for all sufficiently small $a$,
\begin{equation}
 \tfrac12\|\log\sigma_h\|_\infty
 \le\|\log(\sqrt t\, R')\|_\infty
 \le4\|\log\sigma_h\|_\infty\lesssim a.
\end{equation}
We may therefore choose $a$ independently of $x,t,h$ so that Theorem~\ref{thm:gauss}\textup{(ii)} applies with variance $v=t$. This proves the remaining assertion of Theorem~\ref{thm:inst}. The lower bound also explains why neither example contradicts~\eqref{eq:neargoal}. For fixed $a$ the lower bounds on $|m_h-1|$ give $\|\log\sigma_h\|_\infty\gtrsim a$. Thus the log derivatives stay a positive distance from the Gaussian log derivative as $h\downarrow0$.

\section{Some open questions}\label{sec:open}

\subsection{Do two observations always suffice?}
Suppose two time-homogeneous generalized martingale diffusions with the same starting point have the same marginals at two distinct positive times. Must their normalized speed measures be equal? Even the case of an arbitrary finite state space would be interesting. The proof of Theorem~\ref{thm:two} makes essential use of a half-line along which the saddle point escapes to infinity. There is no such half-line in the finite problem. On a bounded interval, the question already arises for ordinary diffusions absorbed at the two endpoints, with the two absorption probabilities included in the observed law.

If two observations do not suffice, is there a universal integer $N$ such that observation at any $N$ distinct positive times suffices? Here universality would include independence of the number of sites in the finite problem. To see why the dependence on the grid matters, consider two different vectors of speed masses on the same grid with $n$ transient sites as in Section~\ref{sec:finite-map}. By~\eqref{eq:gridmap}, the two vectors of transient probabilities satisfy
\begin{equation}
 p_i'(t)=-KD_i p_i(t),\qquad p_i(0)=r,\qquad i=1,2,
\end{equation}
where $D_i$ is the diagonal matrix of inverse speed masses. The initial vector $r$ depends only on the grid and $f$. If $p_1=p_2=p$ for all $t$, subtraction and invertibility of $K$ give $(D_1-D_2)p(t)=0$. Since $r\ge0$ is nonzero and the chains are irreducible before absorption, every entry of $p(t)$ is positive for $t>0$. This forces $D_1=D_2$.

Choose a component of $p_1-p_2$ which does not vanish identically. Using the same conjugation as in~\eqref{eq:actual}, we have
\begin{equation}
 p_i(t)=D_i^{-1/2}\exp\big(-tD_i^{1/2}KD_i^{1/2}\big)D_i^{1/2}r.
\end{equation}
By the spectral theorem for the symmetric matrices $D_i^{1/2}KD_i^{1/2}$, each component of $p_i$ is a sum of at most $n$ real exponentials. Combining equal exponents and discarding zero coefficients, we may therefore write the chosen component of $p_1-p_2$ as
\begin{equation}
 F(t)=\sum_{j=1}^k a_j\e^{-\lambda_jt},\qquad
 1\le k\le 2n,\qquad \lambda_1<\cdots<\lambda_k,\qquad a_j\ne0.
\end{equation}
Such a function has at most $k-1$ distinct zeros on $[0,\infty)$. Indeed, the assertion holds for $k=1$. For $k\ge2$,
\begin{equation}
 \frac{\dint}{\dint t}\big(\e^{\lambda_1t}F(t)\big)
 =-\sum_{j=2}^k(\lambda_j-\lambda_1)a_j\e^{-(\lambda_j-\lambda_1)t}
\end{equation}
has at most $k-2$ distinct zeros by induction, whereas $k$ distinct zeros of $F$ would give at least $k-1$ by Rolle's theorem. Since $F(0)=0$, there are at most $2n-2$ distinct positive times at which the two laws can agree. Thus $2n-1$ observations suffice on this grid, a bound which grows with $n$.

\subsection{How many realizations can a single law have?}
In Theorem~\ref{thm:many} the law depends on the prescribed lower bound for the number of realizations. Is there one law with infinitely many distinct uniformly elliptic realizations? Theorem~\ref{thm:range} shows that for a fixed law the ellipticity bounds would automatically be uniform. Another question is whether the number of realizations in Theorem~\ref{thm:many} can be made arbitrarily large with fixed upper and lower bounds on the volatility, allowing the law to vary.

\subsection{Quantitative stability with two observations}
Assume common ellipticity bounds on the whole line, in view of Proposition~\ref{prop:tailinstability}. Remark~\ref{rem:twostability} gives a modulus of continuity for the speed masses and, under a variation bound, for the densities in every finite $L^p$. Does the square-root bound~\eqref{eq:primitive} hold for the two sets of strikes in that remark? If we know both laws up to error $\eps$ in $W_1$, does the $L^1$ estimate of order $\sqrt\eps$ under a variation bound still hold? The examples in Section~\ref{sec:instability} preclude better exponents even given all positive times from $f$.

\end{document}